\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[type1]{newpxtext}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{newpxmath}
\usepackage[letterpaper,textwidth=5.4in,textheight=8.75in,left=0.8in,marginparsep=0.2in,marginparwidth=1.37in]{geometry}
\PassOptionsToPackage{noadjust}{marginnote}\usepackage{xcolor,marginnote,microtype,graphicx,caption,booktabs,tabularx,xltabular,needspace,array,enumitem,tikz}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={On sequential ideal measurements in the exceptional Jordan algebra},pdfauthor={Robert R. MacGregor}}
 \newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\numberwithin{equation}{section}

\usepackage{leannote}
\usepackage[titles]{tocloft}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Ha}{\mathbb{H}}
\newcommand{\Oct}{\mathbb{O}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\J}{J}                       
\newcommand{\HC}{H_3(\C)}
\newcommand{\HH}{H_3(\Ha)}
\newcommand{\HO}{H_3(\Oct)}
\newcommand{\OP}{\Oct P^2}
\newcommand{\tr}{\operatorname{tr}}      \newcommand{\Tr}{\operatorname{Tr}}      \newcommand{\Jord}{\operatorname{Jord}}  \newcommand{\jp}{\circ}                  \newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\Spin}{\operatorname{Spin}}
\newcommand{\Ffour}{F_4}

\newcommand{\spn}{\operatorname{span}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\Acal}{\mathcal{A}}          \newcommand{\Dtet}{\mathcal{D}}          
\newcommand{\Hil}{\mathcal{H}}
\newcommand{\sa}{\mathrm{sa}}

\newcommand{\id}{\mathrm{id}}

\newcommand{\leanrepo}{\href{https://github.com/macgregor-sudo/albert-sequential-measurements}{\nolinkurl{github.com/macgregor-sudo/albert-sequential-measurements}}}
\newcommand{\coverhead}[1]{{\normalfont\bfseries\scshape #1}\par\vspace{-0.25\baselineskip}}
\usepackage{etoolbox}\usepackage{multicol}
\makeatletter
\newcommand{\numberedbibliography}{%
  \renewcommand{\bibsection}{}%
  \let\originalbibitem\bibitem
  \def\bibitem##1{\def\currentbibkey{##1}\@ifnextchar[\printbibitem\printbibitem}%
  \long\def\printbibitem##1\par{%
    \expandafter\originalbibitem\expandafter{\currentbibkey}##1\unskip.\par}}
\AtBeginEnvironment{thebibliography}{\numberedbibliography}
\makeatother
\usepackage{accsupp}
\ExplSyntaxOn
\tl_const:Nn \c_pf_symbols_tl {
  \alpha{03B1}\beta{03B2}\gamma{03B3}\delta{03B4}\epsilon{03F5}\varepsilon{03B5}\zeta{03B6}\eta{03B7}
  \theta{03B8}\iota{03B9}\kappa{03BA}\lambda{03BB}\mu{03BC}\nu{03BD}\xi{03BE}\pi{03C0}\rho{03C1}\sigma{03C3}
  \tau{03C4}\phi{03D5}\varphi{03C6}\chi{03C7}\psi{03C8}\omega{03C9}\Gamma{0393}\Delta{0394}\Theta{0398}
  \Lambda{039B}\Xi{039E}\Pi{03A0}\Sigma{03A3}\Phi{03A6}\Psi{03A8}\Omega{03A9}\ell{2113}\imath{0131}\jmath{0237}
  \times{00D7}\cdot{00B7}\cap{2229}\circ{2218}\odot{2299}\top{22A4}\dagger{2020}\sharp{266F}\pm{00B1}\prime{2032}\bullet{2022}
  \infty{221E}\cup{222A}\otimes{2297}\oplus{2295}\wedge{2227}\ast{2217}\to{2192}\mapsto{21A6} }
\str_new:N \g_pf_text_str
\cs_generate_variant:Nn \str_gset_convert:Nnnn { NV }
\NewCommandCopy \pf_bar:n \bar
\NewCommandCopy \pf_overline:n \overline
\cs_new:Npn \pf_script:nn #1#2 { #1 \tl_if_single:nTF {#2} {#2} { \c_left_brace_str #2 \c_right_brace_str } }
\cs_new:Npn \pf_script_letter:n #1 {
  \codepoint_str_generate:n { \str_case:nnF {#1}
    { {B}{"212C} {E}{"2130} {F}{"2131} {H}{"210B} {I}{"2110} {L}{"2112} {M}{"2133} {R}{"211B} } { "1D49C + `#1 - `A } } }
\cs_new_protected:Npn \pf_text_meanings: {
  \tl_map_inline:nn { \mathsf\mathrm\mathfrak\mathbb\mathbf\boldsymbol\operatorname\text }
    { \cs_set:Npn ##1 ####1 {####1} }
  \tl_map_inline:nn { \bigl\bigr\Bigl\Bigr\left\right\!\,\;\: } { \cs_set:Npn ##1 {} }
  \cs_set_eq:NN \mathcal \pf_script_letter:n
  \cs_set:Npn \# {\c_hash_str}
  \cs_set:Npn \bar ##1 { ##1 \codepoint_str_generate:n {"0304} }
  \cs_set:Npn \hat ##1 { ##1 \codepoint_str_generate:n {"0302} }
  \cs_set:Npn \overline ##1 { overline \c_left_brace_str ##1 \c_right_brace_str }
  \cs_set:Npn \frac ##1##2 { (##1)/(##2) }
  \exp_after:wN \pf_symbols:Nn \c_pf_symbols_tl \q_stop \q_stop }
\cs_new_protected:Npn \pf_symbols:Nn #1#2 {
  \token_if_eq_meaning:NNF #1 \q_stop
    { \cs_set:Npn #1 { \codepoint_str_generate:n {"#2} } \pf_symbols:Nn } }
\cs_new_protected:Npn \pf_mark:nnn #1#2#3 {
  \group_begin:
    \pf_text_meanings:
    \str_gset:Ne \g_pf_text_str {#1#2}
  \group_end:
  \str_gset_convert:NVnn \g_pf_text_str \g_pf_text_str { utf8 } { utf16be/hex }
  \mathord { \exp_args:Ne \BeginAccSupp { method=hex,unicode,ActualText=\g_pf_text_str } }
  \group_begin:
    \cs_set_eq:NN \bar \pf_bar:n
    \cs_set_eq:NN \overline \pf_overline:n
    #1#3
  \group_end:
  \EndAccSupp{} }
\cs_new_protected:Npn \pf_scan:nnn #1#2#3 {
  \peek_catcode_ignore_spaces:NTF \c_math_subscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
    { \peek_catcode_ignore_spaces:NTF \c_math_superscript_token { \pf_take:nnnNn {#1}{#2}{#3} }
      { \peek_meaning_ignore_spaces:NTF ' { \pf_prime:nnnN {#1}{#2}{#3} } { \pf_mark:nnn {#1}{#2}{#3} } } } }
\cs_new_protected:Npn \pf_take:nnnNn #1#2#3#4#5 { \pf_scan:nnn {#1} { #2 \pf_script:nn {#4}{#5} } { #3 #4{#5} } }
\cs_new_protected:Npn \pf_prime:nnnN #1#2#3#4 { \pf_scan:nnn {#1} {#2'} {#3'} }
\cs_set_protected:Npn \bar #1 { \pf_scan:nnn { \bar{#1} } {} {} }
\cs_set_protected:Npn \overline #1 { \pf_scan:nnn { \overline{#1} } {} {} }
\ExplSyntaxOff
\begin{document}
\newgeometry{hmargin={1.55in,1.55in},top=1.1in,bottom=1.0in}
\pagenumbering{roman}
\thispagestyle{empty}
\begingroup
\raggedright
\setlength{\parindent}{0pt}
\setlength{\parskip}{0.55\baselineskip}
{\sffamily\footnotesize AI proof note\hfill v4\enspace$\cdot$\enspace 24 December 2026}\par
\vspace{0.9in}

{\Large On sequential ideal measurements\\[0.25ex] in the exceptional Jordan algebra\par}
\vspace{0.12in}
{\large Robert R. MacGregor\par}

\vspace{0.5in}
\coverhead{Abstract}
A sealed box has four buttons and a light that comes on for ``yes''. The buttons perform ideal tests of pure states $p_1,\ldots,p_4$ in the Albert algebra $J=H_3(\mathbb O)$. Each run starts in the same state. Can an ordinary quantum system match every joint distribution of answers, whatever the order of the presses? It may have any dimension over $\mathbb R$, $\mathbb C$ or $\mathbb H$, with one fixed projection per button and L\"uders' rule for both answers. For any three buttons $\mathbb C^3$ suffices. All four admit a match exactly when the $p_i$ and the unit $e$ generate a proper Jordan subalgebra of $J$. Suppose they generate $J$. From the maximally mixed state $e/3$, a random choice between two models on $\mathbb H^3$, made once per run, matches every probability through six presses. For each fixed sequence of seven presses a model on $\mathbb C^{12}$ still matches all $2^7$ answer probabilities, but no single model works for every sequence.

\vspace{0.3in}
\coverhead{AI Statement}
The text, mathematics and original Lean~4 code were prepared with Claude (Fable~5.2, Opus~5.5), GPT (Astra~6.2, Sol~6.2) and Gemini~4 (Carbon, Hydrogen). Appendix~\ref{app:lean-plan} describes the Lean coverage of the numbered statements and credits the sources of adapted code and geometric results.
\emph{Except for this sentence, all content herein was generated by AI and has not been
understood without AI interpretation.}

\vfill
{\sffamily\footnotesize Text CC BY 4.0\quad Lean code Apache-2.0\\
Lean repository: \leanrepo\\
ORCID: \href{https://orcid.org/0009-0003-1734-8054}{0009-0003-1734-8054}\par}
\endgroup
\clearpage
\restoregeometry
\pagenumbering{arabic}
\section{Introduction}\label{sec:intro}
\leannoteexplain{Margin notes give the Lean declarations related to the adjacent statement and describe their scope; the conventions and algebraic models are in Appendix~\ref{app:lean-plan}. Fifteen statements are \emph{compared}: a program checks that the statement proved is the one in a separate file of statements.}The observables of a finite quantum system are Hermitian matrices. The matrix product of two of
them need not be Hermitian, but the symmetrized product $x\jp y=\frac12(xy+yx)$ always is. Jordan,
von Neumann and Wigner~\cite{JordanvNWigner1934} classified the finite-dimensional real algebras
that share the formal properties of this product, the formally real (also called Euclidean) Jordan
algebras. Every such algebra is a direct sum of simple algebras. The simple ones are the real,
complex and quaternionic quantum systems $H_n(\R)$, $H_n(\C)$, $H_n(\Ha)$, the spin factors, and a
single further algebra, the $27$-dimensional Albert algebra $\J=\HO$ of Hermitian $3\times3$
matrices over the octonions $\Oct$, also called the octonionic
qutrit~\cite{Baez2002,BaezSchwahn2026}.\label{sec:intro:exception}

The Albert algebra is \emph{exceptional}: no associative algebra, with the symmetrized product,
contains a copy of it. Albert proved this in 1934 for algebras of finite real
matrices~\cite[\S6, Thm.~5, pp.~70--73]{Albert1934} and in 1950 for every associative
algebra~\cite[pp.~372--374]{Albert1950}, so $\J$ cannot be realized by self-adjoint operators on a
Hilbert space. The difference can be written as one equation, Glennie's
identity~\cite[\S2, pp.~56--57, Eq.~(9)]{Glennie1966}, which has degree eight, holds in every Jordan algebra of operators
and fails in $\J$. Baez writes it in terms of the Jordan triple product~\cite[Week~192, p.~341]{BaezFindsIV}. Several reconstructions of quantum theory from postulates about a single
system nevertheless admit $\J$ (Section~\ref{sec:intro:known}). This paper uses $\J$ as a mathematical
comparison without proposing it as a physical theory.

M\"uller and Garner's embedding theorem~\cite[Thm.~2]{MullerGarner2023} rules out an exact
linear embedding of the whole state and effect spaces of $\J$ into finite-dimensional quantum
theory. A single experiment may use only a few of those effects. This paper asks which finite
families of ideal yes--no tests on one system can distinguish $\J$ from every real, complex or
quaternionic quantum system, of any dimension, by the probabilities of successive answers.

\label{sec:intro:box}The setting is a sealed box with four buttons, $A$, $B$, $C$ and $D$, and one
light. Pressing a button either turns the light on, read as ``yes'', or leaves it off, read as
``no''. A \emph{run} resets the box, presses a chosen sequence of buttons, and records after each
press whether the light came on. The record of a run is a \emph{word}, and the probabilities of
all words form the \emph{table} of the box (Section~\ref{sec:set:seq}). Nothing but the table can
be learned from outside.

Each button performs an \emph{ideal test} (Definition~\ref{def:ideal}). A press leaves the
inside of the box unchanged whenever its answer was certain beforehand. The test must also be
sharp. If a yes--no question can be answered ``yes'' with certainty in some state, it
must have a positive chance of ``yes'' in at least one state where the button's answer is certain.

Together these conditions determine how a press changes the state. In quantum theory over
$\R$, $\C$ or $\Ha$ the test is a projection $P$ with the L\"uders update. Thus a density matrix $\rho$ becomes $P\rho P$ after
``yes'' and $(1-P)\rho(1-P)$ after ``no'', up to normalization. In a Euclidean Jordan algebra it
is an idempotent $p$ with the quadratic maps $U_p$ and $U_{e-p}$, where $e$ is the unit and
$U_ax=axa$ in $H_n(\C)$ (Theorem~\ref{thm:ideal}, a variant of known characterizations).

Two kinds of box are compared. An \emph{ordinary} box holds a real, complex or quaternionic
quantum system of any dimension, reset to the same state before each run, and each button measures
one projection, of any rank, with the L\"uders update on both answers. From Section~\ref{sec:set}
on, an ordinary box with a given table is called a \emph{sequential projective representation} of
that table (class~(I), Definition~\ref{def:idealmodel}). The term is adapted from the sequential
projective quantum representations of Budroni, Moroder, Kleinmann and
G\"uhne~\cite[p.~3, Eq.~(7)]{BMKG2013}. An ordinary box \emph{reproduces}, or \emph{matches}, a word if it gives the
word its probability. The \emph{exceptional} box holds $\J$, reset to the maximally mixed state $e/3$, and
each button tests an \emph{atom} of $\J$, a pure state and the counterpart of a rank-one
projection.

For any finite family of atom tests and any starting state of $\J$, an ordinary box can
reproduce the whole table exactly when the atoms together with the unit generate a proper
subalgebra of $\J$ (Theorem~\ref{thm:bridgeJ}). An ordinary box that reproduces every word satisfies
enough relations among its projections to build a unital Jordan homomorphism of the generated
algebra into operators (Proposition~\ref{prop:bri:eta}). When that algebra is $\J$, Albert's
theorem rules out such a map. The question then becomes how many presses it takes to rule out
every ordinary box.\label{sec:intro:results}

Any three atoms lie in a common complex subalgebra isomorphic to $\HC$, so three buttons
always fit a qutrit (Proposition~\ref{prop:three}). That some four atoms generate $\J$ was
known (Section~\ref{sec:prior:generation}). Their traces decide which four do.
For four atoms with transition probabilities $o_{ij}=\tr(p_i\jp p_j)$, the
four-point invariant $\Acal\ge0$ is a polynomial in the thirteen traces of their Jordan products listed in Definition~\ref{def:traces}.
It vanishes exactly when the atoms lie in a quaternionic subalgebra, one isomorphic to $\HH$, and
is positive exactly when they generate $\J$. When no two of the atoms coincide or are orthogonal,
a normal form writes $\Acal$ as a nonnegative factor times the squared norm of an octonion associator
$(xy)z-x(yz)$, the measure of the failure of associativity (Theorem~\ref{thm:fourpoint}).

Picture the four atoms as the vertices of a tetrahedron, with their pairs as edges. When
the six $o_{ij}$ are positive, the probabilities of words of length at most four from $e/3$
determine the tetrahedron statistic $\Dtet$, with $\Dtet\prod_{i<j}o_{ij}=\Acal$
(Proposition~\ref{prop:Dacal}). To force $\Dtet=0$ in an ordinary box the proof assumes
that the box reproduces \emph{all} words from $e/3$ (Theorem~\ref{thm:tetra} with
Lemma~\ref{lem:fp:access} and Corollary~\ref{cor:fp:noideal}). The same computation, run in
an arbitrary associative algebra, proves Albert's theorem (Corollary~\ref{thm:tet:albert}).
Version~2 of this paper~\cite[Thm.~F.6]{MacGregorSeq2026v2} shows that the polarized
Glennie identity at the four elements $2p_a-e$ also detects $\Acal$.

Even six presses cannot tell the two boxes apart. For any four generating atoms, one
ordinary box on $\C^{12}$ reproduces every word of length at most six from $e/3$. A hidden,
possibly biased coin picks at each reset one of two quaternionic systems, which answers the whole run
(Proposition~\ref{prop:cer:universalsix}). The two systems share with $\J$ the ten traces that
involve at most three of the atoms, and the coin averages the other three to their values in
$\J$. That is enough as long as a word probability is affine in those three traces, and a count shows
that it is through six presses. A word probability from $e/3$ expands into products of traces.
A rank-one update splits a term into factors sharing the atom at that press. Each factor
involving all four atoms needs at least four positions. Two such factors share at most the
press where the split occurs, so together they need at least $4+4-1=7$
(Appendix~\ref{app:cert:universalsix}).

Runs of seven presses can tell them apart. Let $r$ be the probability of ``yes, no, no, yes'' on
the presses $A$, $C$, $B$, $D$. The round trip that continues back through $B$, $C$, $A$ with ``no,
no, yes'' has probability $3r^2$ in $\J$. Each quaternionic system uses its own four-press
probability in the same formula, because a ``yes'' on an atom leaves a multiple of that atom.\leannoteexplain{\emph{Why the coin fails on a round trip.}
Each system starts in its maximally mixed state. Write $r$ for the exceptional probability of
yes, no, no, yes on $A,C,B,D$, and $r_+,r_-$ for the probabilities in the coin's systems.
Continuing with no, no, yes on $B,C,A$ gives probabilities $3r^2$, $3r_+^2$, $3r_-^2$,
respectively.
On four presses the coin matches the exceptional box, so $r$ is the average of $r_+$ and $r_-$
with the coin's weights. On the round trip the coin gives the weighted average of $3r_+^2$ and
$3r_-^2$, the exceptional box $3r^2$. The average of squares minus the square of the average is the variance, so
the coin's excess is three times the weighted variance of $r_+$ and $r_-$
(Section~\ref{sec:cer}, after Proposition~\ref{prop:cer:universalsix}).} The difference between the coin's
round-trip probability and that in $\J$ is three times the weighted variance. It is positive
for this round trip or for one with $B$, $C$, $D$ permuted
(Section~\ref{sec:cer}, after Proposition~\ref{prop:cer:universalsix}).

The exclusion at seven presses holds for every ordinary box. None reproduces from $e/3$ every word of length at most seven that begins with ``yes'' on $A$. Each is wrong on
one of these words by at least a margin $\delta>0$ that depends only on the four atoms; the proof
does not make $\delta$ explicit (Theorem~\ref{thm:cer:uniform}). For each fixed sequence of seven presses, however,
some ordinary box on $\C^{12}$ reproduces from $e/3$ every pattern of answers on it and
every word of length at most six (version~2~\cite[Prop.~6.13(a)]{MacGregorSeq2026v2}
and Appendix~\ref{app:cert:universalsix}). From any other state seven presses
suffice if the first answer may be a ``yes'' on any of the four buttons
(Corollary~\ref{cor:cer:everystate}).

The table cannot certify that the tests are ideal. For $n\ge1$ atoms and any
state, completely positive instruments (Definition~\ref{def:memorymodel}) on $\C^{17n+1}$ reproduce the table exactly. A model on
$\C^{2(17n+1)}$ uses one projection per test and an outcome-dependent channel. Its instruments
are repeatable on all states. Both constructions are given in
version~2~\cite[Thm.~8.1, Prop.~8.6, Cor.~8.7]{MacGregorSeq2026v2}. The exclusion for generating
atoms assumes that the buttons perform ideal tests.

Section~\ref{sec:set} sets up ideal tests and words, Section~\ref{sec:bri} proves the criterion,
Section~\ref{sec:four} treats three and four atoms, and Section~\ref{sec:cer} the six and seven
presses. A reader who knows L\"uders instruments but not Jordan algebras can read
Sections~\ref{sec:set} and~\ref{sec:bri} with $H_n(\C)$ in mind. Octonion
arithmetic is needed only in Section~\ref{sec:fp:inv}, parts of Sections~\ref{sec:fp:tetra}
and~\ref{sec:cer}, and Appendix~\ref{app:conv}.
 \section{Ideal tests and their sequences}\label{sec:set}

On a Hilbert space the L\"uders rule~\cite{Luders1951} replaces $\rho$ by $P\rho P$ on ``yes''
and by $(1-P)\rho(1-P)$ on ``no'' (unnormalized; the trace is the probability). This rule leaves
unchanged every state on which the outcome is certain. Theorem~\ref{thm:ideal} shows that this
property, together with sharpness, forces the same rule in every Euclidean Jordan algebra.

\subsection{Euclidean Jordan algebras in brief}\label{sec:set:eja}

This subsection fixes notation. The facts are standard and are taken from Faraut and
Kor\'anyi~\cite{FarautKoranyi1994}.

A \emph{Euclidean} (equivalently, formally real) \emph{Jordan algebra} is a
finite-dimensional real vector space $V$ with a commutative bilinear product $x\jp y$,
unit $e$, the Jordan identity $(x\jp y)\jp(x\jp x)=x\jp(y\jp(x\jp x))$, and formal
reality ($\sum_kx_k\jp x_k=0$ only if all $x_k=0$). An example is $H_n(\C)$ with
$x\jp y=\tfrac12(xy+yx)$. A \emph{Jordan homomorphism} between Jordan algebras is a linear map
$\phi$ with $\phi(x\jp y)=\phi(x)\jp\phi(y)$, \emph{unital} if it maps unit to unit; a
bijective one from $V$ to itself is a \emph{Jordan automorphism}. With the states and effects below, $V$ is a Jordan-algebraic
system in the sense of~\cite{BarnumWilce2014,BMU2014}.

\emph{Spectra, trace, cone.} An idempotent is \emph{primitive} if it is nonzero
and not a sum of two nonzero orthogonal idempotents; a \emph{Jordan frame} is a set of
orthogonal primitive idempotents with sum $e$; their number is the \emph{rank} of $V$. Every $x$ is $\sum_k\mu_kc_k$ over a Jordan frame
$\{c_k\}$ \cite[Thms.~III.1.1, III.1.2]{FarautKoranyi1994}. The trace is $\tr x=\sum_k\mu_k$, so
$\tr q=1$ for primitive $q$, and the \emph{trace form} $\ip xy=\tr(x\jp y)$ satisfies
$\ip{x\jp y}z=\ip y{x\jp z}$ \cite[Prop.~II.4.3]{FarautKoranyi1994} and is positive definite, since
$\ip xx=\sum_k\mu_k^2$. The cone $V_+$ of squares is closed, self-dual and has $e$ in its interior
\cite[Thm.~III.2.1]{FarautKoranyi1994}, and the trace is faithful on it.

\emph{Effects} are the $f$ with $0\le f\le e$, \emph{states} the $\rho\ge0$
with $\tr\rho=1$, acting by $f\mapsto\ip\rho f$; every effect counts as a possible outcome.

\emph{Quadratic representation and Peirce spaces.} Put $U_ax=2a\jp(a\jp x)-(a\jp a)\jp x$,
so $U_ax=axa$ in $H_n(\C)$. Each $U_a$ is self-adjoint for the trace form and preserves the
cone $V_+$, and the fundamental
formula $U_{U_ab}=U_aU_bU_a$ holds \cite[Props.~II.3.3, III.2.2]{FarautKoranyi1994}. For an
idempotent $p$, $V$ is the orthogonal sum of $V_\lambda(p)=\{x:p\jp x=\lambda x\}$,
$\lambda\in\{1,\tfrac12,0\}$, with $V_1\jp V_0=0$, $V_\lambda\jp V_{1/2}\subseteq V_{1/2}$ ($\lambda=0,1$),
$V_{1/2}\jp V_{1/2}\subseteq V_1+V_0$ \cite[Prop.~IV.1.1, Thm.~IV.2.1]{FarautKoranyi1994}.
Hence $U_{\alpha p+\beta(e-p)}$ acts on $V_1,V_{1/2},V_0$ by $\alpha^2,\alpha\beta,\beta^2$.
On $V_{1/2}$ the two terms of $U_a$ give
$2((\alpha+\beta)/2)^2-(\alpha^2+\beta^2)/2=\alpha\beta$.
In particular $U_p$, $U_{e-p}$ are the orthogonal projections onto $V_1(p)$, $V_0(p)$, and the Peirce
reflection $U_{2p-e}$ ($+1$ on $V_1\oplus V_0$, $-1$ on $V_{1/2}$) is a Jordan automorphism.
For $V=\J$ these spaces are written $\J_\lambda(p)$.

The Peirce space $V_1(p)$ is a Euclidean Jordan algebra with unit
$p$, so a nonzero $p$ is primitive exactly when $V_1(p)=\R p$, and then
\begin{equation}\label{eq:set:pure}
U_px=\ip px\,p\qquad(p\ \text{primitive},\ x\in V).
\end{equation}
As a state update, $U_p$ is the \emph{L\"uders update} (also called the L\"uders map).

\emph{Classification and speciality.} Unital subalgebras are again Euclidean Jordan
algebras; $\Jord\langle e,S\rangle$ is the one generated by $S$. Every Euclidean Jordan algebra is
a direct sum of simple ideals (Appendix~\ref{app:bri:ideals}). The simple
ones are $H_n(\R)$, $H_n(\C)$, $H_n(\Ha)$, the spin factors $\R\oplus\R^m$ ($m\ge2$) with product
$(x_0,\mathbf x)\jp(y_0,\mathbf y)=(x_0y_0+\mathbf x\cdot\mathbf y,\ x_0\mathbf y+y_0\mathbf x)$,
and the $27$-dimensional Albert algebra
$\J=\HO$ of Hermitian octonionic $3\times3$ matrices with $x\jp y=\frac12(xy+yx)$
(Appendix~\ref{app:A:alb}; Jordan, von Neumann and Wigner~\cite{JordanvNWigner1934};
\cite[Ch.~V]{FarautKoranyi1994}). A Jordan algebra is \emph{special} if it is
isomorphic to a Jordan subalgebra of $A^+$, an associative algebra $A$ with product
$\tfrac12(xy+yx)$. All simple ones except $\J$ are special
(Appendix~\ref{app:bri:extend}), and $\J$ is not~\cite{Albert1934,Albert1950}.

\leannote{formal}{\leandecl{AlbertChallenge.isAtom_iff_primitive}: trace-one idempotents are the primitive ones.}
On $\J$, $\tr e=3$, and $e/3$ is the \emph{maximally mixed state}; the primitive idempotents are
the \emph{atoms}, or pure states, and form the octonionic projective plane $\OP$ (the Cayley or Moufang plane)~\cite[Week~163, p.~90]{BaezFindsIV}. The transition
probability between atoms $p_i$ and $p_j$ is $o_{ij}=\tr(p_i\jp p_j)\in[0,1]$.

\leannote{formal}{\leandecl{quadraticSupport_of_canonicalTrace_pairing_zero}.}
\begin{lemma}[Support]\label{lem:set:support}
Let $c$ be an idempotent and $x\ge0$ with $\ip xc=0$. Then $U_cx=0$ and $x=U_{e-c}x$.
\end{lemma}

\begin{proof}
Since $U_c$ is self-adjoint and $U_ce=c$, the positive element $U_cx$ has trace
$\ip cx=0$, so $U_cx=0$. Write $x=x_{1/2}+x_0$. For real $t\ne0$,
$U_{tc+(e-c)}x=tx_{1/2}+x_0\ge0$; dividing by $|t|$ and letting $t\to\pm\infty$ gives
$\pm x_{1/2}\ge0$, so $x_{1/2}=0$.
\end{proof}

\subsection{Ideal tests}\label{sec:set:ideal}

A two-outcome \emph{instrument} on $V$ is a pair $(T_1,T_0)$ of positive linear maps with
$\tr(T_1\rho+T_0\rho)=\tr\rho$; outcome $k$ has probability $\tr T_k\rho$ and leaves
$T_k\rho$, with $k=1$ for yes and $k=0$ for no. Its \emph{measured effect} is $a=T_1^*(e)$, and $F_1=\{\rho:\ip\rho a=1\}$,
$F_0=\{\rho:\ip\rho a=0\}$ (states) are the exposed faces on which outcome $1$, resp.\ $0$,
is certain. Complete positivity is not assumed.

\leannote{formal}{\leandecl{PositiveInstruments.IsIdealTest}; the same two face conditions and sharpness on real, complex and quaternionic signed trace-class operators are in the three instrument namespaces of \texttt{HilbertTrace}.}
\begin{definition}[Ideal test]\label{def:ideal}
A two-outcome instrument $(T_1,T_0)$ is an \emph{ideal test} if
(Id) (\emph{ideality}) $T_k\rho=\rho$ for every $\rho\in F_k$, $k=0,1$; and
(Sh) (\emph{sharpness}) there are no state $\sigma$ and effect $f$ with $\ip\sigma f=1$ and
$\ip\rho f=0$ for all $\rho\in F_0\cup F_1$. The same definition applies to a real, complex
or quaternionic Hilbert space $\Hil$ of any dimension, with positive real-linear maps on
self-adjoint trace-class operators, density operators as states, effects $0\le f\le1$, and
$a=T_1^*(1)$.
\end{definition}

In a Euclidean Jordan algebra, (Sh) holds exactly when the measured effect is an
idempotent (proof of Theorem~\ref{thm:ideal}(a)).

On a Hilbert space $\Tr$ is the real trace, $\Tr X=\sum_k\operatorname{Re}\langle\xi_k,X\xi_k\rangle$
over an orthonormal basis. Over $\Ha$ as over $\R$ and $\C$ it is independent of the basis,
equals one on a rank-one projection, and satisfies $\Tr(XY)=\Tr(YX)$ for trace-class $X$ and
bounded $Y$, because $\operatorname{Re}(ab)=\operatorname{Re}(ba)$ for quaternions.

These are the two conditions on the buttons in Section~\ref{sec:intro}. Condition (Id) is related to the ideality of Busch, Grabowski and
Lahti~\cite{BuschGrabowskiLahti1995} and is the invariance clause in Niestegge's
Proposition~3.1(ii)~\cite{Niestegge2008}. For each outcome, (Id) says that the adjoint map $T_k^*$ is neutral in Kleinmann's sense~\cite[Def.~2(ii)]{Kleinmann2014} for the states in Definition~\ref{def:ideal}. G\"unaydin, Piron and
Ruegg~\cite[\S7, pp.~82--84]{GPR1978} describe the pure-state update of octonionic quantum
mechanics as an ideal measurement of the first kind. A nonselective L\"uders measurement of a
sharp discrete observable leaves another sharp observable's statistics unchanged in every state
exactly when the observables commute~\cite[Eqs.~(7)--(8)]{Luders1951}. Busch and
Singh~\cite[Props.~1, 2]{BuschSingh1998} extend this to some unsharp observables. The test in Example~\ref{ex:set:c3} fixes the two states with certain answers but gives
either answer with probability $\tfrac12$ on a third state perfectly distinguishable from both.
It satisfies (Id) and violates (Sh).

\leannote{formal}{\leandecl{CanonicalInstruments.idealTest_iff_quadraticRepresentation} with \leandecl{measuredEffect_of_quadraticRepresentation}; \leandecl{idealTest_iff_projection} in each of the real, complex and quaternionic instrument namespaces gives the projection, both updates and the measured effect.}
\begin{theorem}[Ideal tests are L\"uders instruments]\label{thm:ideal}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Let $V$ be a Euclidean Jordan algebra. A two-outcome instrument on $V$ is an ideal
test if and only if $T_1=U_p$ and $T_0=U_{e-p}$ for an idempotent $p\in V$; then $p$ is the
measured effect.
\item Let $\Hil$ be a real, complex or quaternionic Hilbert space of any dimension. A
two-outcome instrument on $\Hil$ is an ideal test if and only if $T_1X=PXP$ and
$T_0X=(1-P)X(1-P)$ for an orthogonal projection $P$; then $P$ is the measured effect.
\end{enumerate}
\end{theorem}

Theorem~\ref{thm:ideal} is a variant, with these operational hypotheses, of known
characterizations. Alfsen and Shultz single out the compressions $U_p$ of a unital
JB-algebra among positive projections by complementarity conditions on kernels and
ranges~\cite[Ch.~7]{AlfsenShultz2003}. On a complex Hilbert space, Kleinmann characterizes the
L\"uders map by coherence: a positive map $\phi$ in the Heisenberg picture with $\phi(1)=f$ and $\phi(g)=g$
for $0\le g\le f$, without complete positivity~\cite[Defs.~2(iii) and~3, Sec.~III\,A]{Kleinmann2014}. Cho
characterizes L\"uders instruments in a comprehensive effectus as the instruments that are sharp
and C-ideal, or repeatable and Q-ideal, or repeatable, C-ideal and
nondegenerate~\cite[Thm.~6.3.34]{Cho2019}. Chiribella and Yuan
call a measurement sharp if it is repeatable and does not disturb compatible
measurements~\cite{ChiribellaYuan2018}, a related notion. Barnum, M\"uller and Ududec
postulate filters, positive projections that do not increase trace and are complemented both
on the state space and on its dual~\cite[Def.~14]{BMU2014}.

Later sections use the statement of Theorem~\ref{thm:ideal}, not its proof: from here on a test is
an idempotent $p$ with the updates $U_p$ and $U_{e-p}$.

\begin{proof}[Proof of (a)]
\emph{The measured effect is an idempotent.} For $\rho\ge0$, $\ip\rho a=\tr T_1\rho\ge0$
and $\ip\rho{e-a}=\tr T_0\rho\ge0$, so $0\le a\le e$ by self-duality. Grouping the frame
idempotents with the same eigenvalue gives $a=\sum_\lambda\lambda c_\lambda$,
$0\le\lambda\le1$. Put $p=c_1$, taking $c_1$ or $c_0$ to be zero if that eigenvalue is absent. For a state $\rho$,
$\ip\rho{e-a}=\sum_{\lambda<1}(1-\lambda)\ip\rho{c_\lambda}$ is a sum of nonnegative terms,
so $\rho\in F_1$ iff $\ip\rho{e-p}=0$, iff $\rho\in V_1(p)$ by Lemma~\ref{lem:set:support};
likewise $F_0$ is the set of states in $V_1(c_0)$. The remaining idempotent
$r=e-p-c_0$ is orthogonal to both faces since $r\in V_0(p)\cap V_0(c_0)$.
If $r\ne0$, the effect $r$ has value one in the state $r/\tr r$ and zero on both faces,
contrary to (Sh). Thus $a=p$.

\emph{$T_1$ factors through $U_p$.} The adjoint $T_1^*$ for $\ip\cdot\cdot$ is positive,
since $\ip{T_1^*g}\rho=\ip g{T_1\rho}\ge0$ for $g,\rho\ge0$ and $V_+$ is self-dual. Let
$0\le g\le te$ with $t\ge0$. Then $0\le T_1^*g\le t\,T_1^*e=tp$, so
$0\le\ip{T_1^*g}{e-p}\le t\ip p{e-p}=0$, and Lemma~\ref{lem:set:support} with $c=e-p$ gives
$T_1^*g=U_pT_1^*g$. Every $g\in V$ is $(g+\|g\|e)-\|g\|e$, with $\|g\|$ the largest absolute
eigenvalue, a difference of two such elements. Hence $T_1^*=U_pT_1^*$. Taking adjoints
reverses the order and $U_p$ is self-adjoint, so $T_1=T_1U_p$. The yes update depends
only on the component of its input in $V_1(p)$.

\emph{$T_1=U_p$.} The map $U_p$ preserves $V_+$ and has range $V_1(p)$. A nonzero $y\ge0$
in $V_1(p)$ is $\tr y$ times a state in $V_1(p)$, that is, in $F_1$, so $T_1y=y$ by (Id).
Writing $x=x_+-x_-$ with $x_\pm\ge0$ gives $T_1x=T_1U_px_+-T_1U_px_-=U_px$. The instrument
$(T_0,T_1)$ satisfies the same hypotheses with measured effect $e-p$, so $T_0=U_{e-p}$.

\emph{Converse.} $U_p,U_{e-p}$ are positive, $U_pe+U_{e-p}e=e$, and they fix the states of
$V_1(p)$ and $V_0(p)$, which are $F_1$ and $F_0$; so (Id) holds. An effect vanishing on these
states has $\ip pf=\ip{e-p}f=0$, so $\tr f=0$ and $f=0$; so (Sh) holds.
\end{proof}

Part~(b) is the same argument with spectral projections
(Appendix~\ref{app:bri:ideal}). It gives the L\"uders, not the von Neumann, rule for
degenerate $P$, and repeatability, that an immediate repetition of the test confirms its outcome,
follows from $U_p^2=U_p$.

\subsection{Words and their probabilities}\label{sec:set:seq}

Fix $V$, idempotents $p_1,\dots,p_n$ and a state $\rho$. Test $i$ has outcome \emph{yes}$_i$
with update $U_{p_i}$ and \emph{no}$_i$ with update $U_{e-p_i}$. Tests are labelled by $i$, so
two tests with the same idempotent remain different tests. A \emph{word} is a finite sequence
$w=((i_1,k_1),\dots,(i_m,k_m))$ of labelled outcomes in chronological order, with $k_t=1$ for yes
and $k_t=0$ for no; its entries are its \emph{letters}. Write $q_t=p_{i_t}$ for a yes and $q_t=e-p_{i_t}$ for a no; when the label
is understood, $q_t$ also stands for the outcome. The word probability is
\begin{equation}\label{eq:set:prob}
\Pr\nolimits_\rho(w)=\tr\bigl(U_{q_m}\cdots U_{q_1}\rho\bigr)=\ip\rho{\theta(w)},
\qquad \theta(w)=U_{q_1}U_{q_2}\cdots U_{q_m}e .
\end{equation}
The effect $\theta(w)$ is the iterated sequential product of the outcomes in the sense of
Gudder and Greechie~\cite{GudderGreechie2002}. On a Euclidean Jordan algebra a sequential
product that is invariant under unital order isomorphisms and norm-continuous in its first
argument is $U_{\sqrt a}b$~\cite[Thm.~5.11]{vandeWetering}. The empty word has $\theta=e$. A skipped
test is absent from the word. Summing over the outcomes of the last test gives the shorter
word, but summing over a test in the middle need not do so, since $U_p+U_{e-p}$ removes the
$V_{1/2}(p)$ component. The \emph{table} of a finite labelled family of tests is the family of all
their word probabilities.

Every $\theta(w)$ lies in $B=\Jord\langle e,p_1,\dots,p_n\rangle$,
so the word probabilities (also called temporal
correlations~\cite{BMKG2013,VitaglianoBudroni2022}) depend only on $B$, the tests, and
$\rho|_B$. If $m\ge1$ and every outcome $q_t$ is an atom, \eqref{eq:set:pure} gives
$\Pr_\rho(w)=\ip\rho{q_1}\prod_{t=1}^{m-1}\ip{q_t}{q_{t+1}}$.

On a Hilbert space, projections $P_i$, a density operator $\varrho$ and the L\"uders rule give
\[
\Pr(w)=\Tr(Q_m\cdots Q_1\varrho Q_1\cdots Q_m)=\Tr(\varrho E_w),
\]
with
\[
E_w=Q_1\cdots Q_m\,1\,Q_m\cdots Q_1,\qquad Q_t=P_{i_t}\ (k_t=1),\quad
Q_t=1-P_{i_t}\ (k_t=0),
\]
the counterpart of $\theta(w)$, since $U_QX=QXQ$. In particular $E_\varnothing=1$.

\subsection{Three model classes}\label{sec:set:comp}

The results of Sections~\ref{sec:bri}--\ref{sec:cer} concern class~(I) below, which uses fixed L\"uders projections. Classes (II)
and (III) are recorded for comparison, and no proof below uses them: the
statistics of atom tests that class~(I) excludes have finite models in class~(II).

\leannote{formal}{\leandecl{HilbertProjectiveData} ($\R$, $\C$), \leandecl{Quaternionic}\allowbreak\leandecl{ProjectiveData}; the proofs use the wider class \leandecl{AlgebraicProjectiveData}.}
\begin{definition}[Sequential projective representation; class (I)]\label{def:idealmodel}
Let $V$, tests $p_1,\dots,p_n$ and a state $\rho$ be given. A \emph{sequential projective
representation} of their statistics consists of a Hilbert space $\Hil$ over $\R$, $\C$ or
$\Ha$ of arbitrary (possibly infinite, possibly nonseparable) dimension, one orthogonal
projection $P_i$ on $\Hil$ for each test, of arbitrary rank, and a state $\varphi$ of the
representation, that is, a positive real-linear functional on the bounded self-adjoint
operators with $\varphi(1)=1$ (not necessarily normal, faithful or pure), such that
\begin{equation}\label{eq:set:match}
\varphi(E_w)=\Pr\nolimits_\rho(w)\qquad\text{for every word }w .
\end{equation}
If \eqref{eq:set:match} is required only for a given set of words, it is a sequential
projective representation \emph{of those words}.
\end{definition}

The same projection is used each time a test is performed, and both outcomes update by the
L\"uders rule. For complex spaces and density-operator states these are the sequential
projective quantum representations of Budroni, Moroder, Kleinmann and
G\"uhne~\cite[p.~3, Eq.~(7)]{BMKG2013}, whose moment-matrix condition decides membership
on a finite set of words~\cite[p.~7, App.~A3]{BMKG2013}. Real and quaternionic spaces and
non-normal states give the same data. Lemma~\ref{lem:bri:gns} realizes these probabilities on a real Hilbert space with a unit vector.
Complexifying this space and its projections preserves the probabilities and gives a finite-dimensional
model when $\Hil$ is finite-dimensional (Appendix~\ref{app:bri:gns}). So their name is used here.
A degeneracy-breaking rule is not in the class; with such rules dimension-dependent bounds
appear~\cite{BudroniEmary2014}.

\leannote{formal}{\leandecl{IsNormalizedFinite}\allowbreak\leandecl{CPModel} with \leandecl{MatchesAllWords}; \leandecl{RealFiniteKrausModel} is the real subclass.}
\begin{definition}[Completely positive realization; class (II)]\label{def:memorymodel}
Let a finite family of instruments be given, with one letter per outcome. A
\emph{completely positive realization} of dimension $d$ (also called a finite quantum memory)
is a density matrix
$\sigma$ on $\C^d$ and one completely positive map $\mathcal E_a$ on $M_d(\C)$ per letter,
the same each time the letter occurs, such that the outcome maps of each instrument sum to a
trace-preserving map and $\Tr(\mathcal E_{a_m}\cdots\mathcal E_{a_1}\sigma)=\Pr(a_1\cdots a_m)$
for every word. For tests the letters are $p_i,e-p_i$, the right side is $\Pr_\rho(w)$, and a
skipped test is absent from the word.
\end{definition}

The settings may be chosen in any order, so this is a controlled version of the completely
positive realizations that Monr\`as and Winter~\cite[arXiv version, Def.~8]{MonrasWinter2016}
define for stationary processes over one alphabet. A
finite-dimensional complex sequential projective representation is a completely positive
realization ($X\mapsto P_iXP_i$, $X\mapsto(1-P_i)X(1-P_i)$), and a finite-dimensional real or
quaternionic one becomes one after the complexification above. An infinite-dimensional one is
not of this form, and a completely positive realization need not use projections or L\"uders
updates. So excluding one class does not exclude the other: for $n$ atoms of $\J$ in any
configuration, and in particular for four generating atoms, the statistics from every state
have a completely positive realization on $\C^{17n+1}$, given by real
matrices in version~2~\cite[Thm.~8.1]{MacGregorSeq2026v2}.

\emph{Class (III): arbitrary instruments in infinite dimension.} A classical
register always suffices. It stores the current normalized state of $V$ and emits each outcome
with its conditional probability.

\section{A sequential criterion for speciality}\label{sec:bri}

For a finite family of atom tests on $\J$, the word probabilities of Section~\ref{sec:set}
have a sequential projective representation (Definition~\ref{def:idealmodel}) exactly when
the atoms generate a proper unital subalgebra.

\subsection{Statement for the Albert algebra}\label{sec:bri:statements}

\leannote{route}{\leandecl{printed_albert_criterion}, \leandecl{proper_iff_hasClassIModel}, \leandecl{nativeOperatorSpecial_iff_proper}; the last sentence: \leandecl{Bridge.no_classI_of_generates}. Lean derives the nonembedding from \leandecl{albertJordanHom_eq_zero} (Corollary~\ref{thm:tet:albert}) instead of citing Albert.}
\begin{theorem}[The Albert algebra]\label{thm:bridgeJ}
Let $p_1,\dots,p_n$ be atoms of $\J=\HO$ and $B=\Jord\langle e,p_1,\dots,p_n\rangle$.
The following are equivalent.
\begin{enumerate}[label=(\arabic*),leftmargin=2em]
\item $B$ is special; equivalently, $B\neq\J$.
\item For every state $\rho$ of $\J$ there is a sequential projective representation on
$\C^d$ for some finite $d$, with a density-matrix state.
\item For at least one state $\rho$ of $\J$ there is a sequential projective
representation in class (I).
\end{enumerate}
If $B=\J$ there is no sequential projective representation from any state.
\end{theorem}

This covers every finite family of ideal tests on $\J$. By Theorem~\ref{thm:ideal} the
effects are idempotents, and in rank three these are $0$, $e$, atoms $p$ and their
complements $e-p$. The first two give constant answers without changing the state,
and testing $e-p$ interchanges the answers for $p$. Neither operation changes $B$. Four atoms can generate
$\J$ (Theorem~\ref{thm:fourpoint} gives an exact criterion),
while three never do
(Proposition~\ref{prop:three}).

Sections~\ref{sec:bri:null} and~\ref{sec:bri:recon} prove $(3)\Rightarrow(1)$ and
Section~\ref{sec:bri:converse} proves $(1)\Rightarrow(2)$; the proof of the theorem is assembled at
the end of Section~\ref{sec:bri:converse}.

\subsection{The mechanism: null vectors on every history}\label{sec:bri:null}

Fix model data $(\Hil,P_i,\varphi)$ as in Definition~\ref{def:idealmodel},
without assuming that any word matches.

\leannote{formal}{\leandecl{cyclicHilbertModel}, \leandecl{cyclicHilbertModel_probability}, \leandecl{cyclicHilbert}\allowbreak\leandecl{Representation}, \leandecl{cyclicHilbert_cyclic}, starting from an algebraic model.}
\begin{lemma}[Real cyclic representation]\label{lem:bri:gns}
Let $A_0$ be the real $*$-algebra spanned by the finite products of $P_1,\dots,P_n$ (the empty
product $1$ included). Put $\varphi_s(X)=\varphi\bigl(\tfrac12(X+X^*)\bigr)$ and
$\ip XY_\varphi=\varphi_s(X^*Y)$. This form is symmetric and positive semidefinite; let
$\Hil_\varphi$ be the real Hilbert space obtained by quotienting its null space and
completing, and $\Omega=[1]$. Left multiplication by $X\in A_0$ descends to a bounded
operator $\pi(X)$ on $\Hil_\varphi$, $\pi$ is a real $*$-representation, and each
$\pi(P_i)$ is an orthogonal projection. For a word $w=(q_1,\dots,q_m)$ put
$P_w=Q_m\cdots Q_1$ (last outcome leftmost). Then
\[
\Pr_{\mathrm{model}}(w)=\varphi(E_w)=\bigl\|\pi(P_w)\Omega\bigr\|^2,
\]
and the vectors $\pi(P_w)\Omega$, $w$ ranging over all words, span a dense subspace of
$\Hil_\varphi$.
\end{lemma}

\begin{proof}
This is the Gelfand--Naimark--Segal construction,
written so that $\varphi$ is evaluated only on self-adjoint operators; it therefore
covers real and quaternionic spaces and non-normal or non-faithful states. Since each
$Q_t$ is a self-adjoint idempotent, $E_w=P_w^*P_w$, so
$\varphi(E_w)=\varphi_s(P_w^*P_w)=\|\pi(P_w)\Omega\|^2$. Every finite product of the $P_i$ is
$P_w$ for an all-``yes'' word $w$, which gives density. Boundedness and the
$*$-property are routine (Appendix~\ref{app:bri:gns}).
\end{proof}

The data enter through squares. A \emph{formal word combination} is a finite real
combination $X=\sum_wc_w[w]$ of word symbols. It has two evaluations: the operator
$E(X)=\sum_wc_wE_w\in A_0$ in the representation, and the Jordan evaluation
$\theta(X)=\sum_wc_w\theta(w)\in B$ in $V$. Matching all words means exactly
$\varphi(E(X))=\ip\rho{\theta(X)}$ for every $X$. Prefixing a word
$t=(t_1,\dots,t_k)$, a \emph{history}, to every word of $X$ gives $t\cdot X$, and
\begin{equation}\label{eq:bri:prefix}
E(t\cdot X)=P_t^*\,E(X)\,P_t,\qquad \theta(t\cdot X)=U_{t_1}\cdots U_{t_k}\,\theta(X).
\end{equation}

\leannote{formal}{\leandecl{cyclic_null_on_histories_of_effect_recursion}, \leandecl{cyclic_null_operator_of_effect_recursion}. The matching hypothesis is needed only for the indicated history and support pairs.}
\begin{lemma}[Vanishing moments give null vectors on every history]\label{lem:bri:null}
Let $Z\in A_0$ be self-adjoint and $X$ a formal word combination with $E(X)=Z^2$ as an
identity of operators and $\theta(X)=0$. Let $\mathcal T$ be a set of words (histories).
If the representation reproduces $\Pr(t\,w)$ for every $t\in\mathcal T$ and every $w$ in
the support of $X$, then $\pi(Z)\pi(P_t)\Omega=0$ for every $t\in\mathcal T$. If it
reproduces all words, then $\pi(Z)=0$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:bri:gns}, \eqref{eq:bri:prefix} and matching,
\[
\begin{aligned}
\|\pi(Z)\pi(P_t)\Omega\|^2&=\varphi(P_t^*Z^2P_t)=\varphi(E(t\cdot X))\\
&=\sum_wc_w\Pr(t\,w)=\ip\rho{U_{t_1}\cdots U_{t_k}\theta(X)}=0 .
\end{aligned}
\]
If all words are
reproduced, the bounded operator $\pi(Z)$ vanishes on a dense subspace.
\end{proof}

The hypothesis puts $ZP_t$ in the null left ideal of the moment functional, in the
language of Pironio, Navascu\'es and Ac\'{\i}n~\cite{PNA2010} (Section~\ref{sec:prior:temporal}). The quantifier over histories matters: when $\varphi$ is not
faithful, one vanishing expectation says nothing about the operator, and finite arguments
(Section~\ref{sec:cer}) must record which histories they use.

Purity gives combinations with $\theta(X)=0$. A ``yes'' on an atom
leaves a multiple of that atom, and in the algebra this is the identity
\begin{equation}\label{eq:bri:lambda}
U_qx=\lambda_q(x)\,q,\qquad \lambda_q(x)=\ip qx/\ip qq\qquad(x\in B),
\end{equation}
valid for every idempotent $q$ that is primitive in $B$, because then $U_qB=B_1(q)=\R q$.
For an atom $q$ of $\J$, $\ip qq=1$ and \eqref{eq:bri:lambda} is \eqref{eq:set:pure}.

\leannote{formal}{\leandecl{cyclic_generatedPurity_null_history}, \leandecl{cyclic_generatedPurity_zero_operator}; the displayed identity: \leandecl{cyclicPurity_threeWords}; the vanishing combination: \leandecl{generatedPurity_probability_residual}.}
\begin{lemma}[Purity]\label{lem:purity}
Let $q$ be one of the outcomes $p_i$ or $e-p_i$, primitive in $B$ (for instance an atom
of $\J$), and $P_q$ the corresponding projection $P_i$ or $1-P_i$. Let $v=(v_1,\dots,v_m)$
be a word, $c=\lambda_q(\theta(v))$ (for an atom, $c=\tr(U_{v_m}\cdots U_{v_1}q)$), and
\[
z_q(v)=P_q\,E_v\,P_q-c\,P_q .
\]
For every word $t$,
\begin{equation}\label{eq:bri:purity}
\bigl\|\pi(z_q(v))\pi(P_t)\Omega\bigr\|^2=\Pr(t,q,v,\check v,q)-2c\,\Pr(t,q,v)+c^2\Pr(t,q),
\end{equation}
with the probabilities of the representation on the right and
$\check v=(v_{m-1},\dots,v_1)$, empty if $m\le1$ (for $m=0$, $c=1$ and $z_q(v)=0$); the same combination of probabilities in $V$ is zero.
Hence if the representation reproduces these three words, $\pi(z_q(v))\pi(P_t)\Omega=0$;
if it reproduces all words, $\pi(z_q(v))=0$.
\end{lemma}

The \emph{purity relation} $\pi(z_q(v))=0$ for the \emph{purity operator} $z_q(v)$ gives
$\Pr(t,q,v)=c\,\Pr(t,q)$ for every prior word $t$, even when $\Pr(t,q)=0$.

\begin{proof}
Expanding, $z_q(v)^2=P_qE_vP_qE_vP_q-2cP_qE_vP_q+c^2P_q$, and these three operators are
the sequential products $E$ of the words $(q,v,\check v,q)$, $(q,v)$ and $(q)$ (for the first, $Q_m^2=Q_m$ gives
$E_v=Q_1\cdots Q_{m-1}Q_mQ_{m-1}\cdots Q_1$, the projections of $v$ followed by those of $\check v$); so
$z_q(v)^2=E(X)$ for $X=[q,v,\check v,q]-2c[q,v]+c^2[q]$, and \eqref{eq:bri:purity} is
Lemma~\ref{lem:bri:null}'s computation.

\emph{The Jordan evaluation vanishes.} In $V$, iterating the fundamental formula gives
\[
U_{v_1}\cdots U_{v_{m-1}}U_{v_m}U_{v_{m-1}}\cdots U_{v_1}=U_{\theta(v)},
\]
hence, by \eqref{eq:bri:lambda},
\[
\theta(q,v,\check v,q)=U_qU_{\theta(v)}U_qe=U_{U_q\theta(v)}e=U_{cq}e=c^2q,
\qquad\theta(q,v)=U_q\theta(v)=c\,q,
\]
so $\theta(X)=c^2q-2c^2q+c^2q=0$. For an atom, $c=\ip q{\theta(v)}=\tr(U_{v_m}\cdots
U_{v_1}q)$ because the $U$'s are self-adjoint. No conditional probability is divided by
a possibly zero number.
\end{proof}

Lemma~\ref{lem:purity} is used in the finite arguments of Section~\ref{sec:cer};
the reconstruction needs it only for $v$ of length one, carried to the reflected idempotents of Section~\ref{sec:bri:recon}.

\subsection{Reconstruction of a Jordan homomorphism}\label{sec:bri:recon}

Assume every word is matched and each $p_i$ is primitive in $B$. The latter is
automatic for Albert atoms, since $U_{p_i}B\subseteq U_{p_i}\J=\R p_i$.
A reflection in a test produces further idempotents that the word data can
still reach. Together with $e$, the tests and the idempotents obtained from them by repeated reflection
span $B$ (Lemma~\ref{lem:bri:orbit}), and the homomorphism is defined by its values on them
(Proposition~\ref{prop:bri:eta}). Put $r_i=2p_i-e$ and $\Sigma_i=2P_i-1$. The Peirce reflection
$U_{r_i}$ is an automorphism, and both its action in $B$ and conjugation in
the model can be formed by prefixing outcomes:
\begin{equation}\label{eq:bri:refl}
U_{r_i}=2(U_{p_i}+U_{e-p_i})-\id,\qquad \Sigma_iY\Sigma_i=2P_iYP_i+2(1-P_i)Y(1-P_i)-Y .
\end{equation}
The outcome ``no'' enters the reconstruction only through these two identities (compare Problem~4
of Section~\ref{sec:disc}).

An \emph{orbit label} is a pair $\alpha=(g,i)$
with $g=(g_1,\dots,g_k)$ a finite sequence of indices; it names
\[
q_\alpha=U_{r_{g_1}}\cdots U_{r_{g_k}}\,p_i\in B,\qquad
P_\alpha=\Sigma_{g_1}\cdots \Sigma_{g_k}\,P_i\,\Sigma_{g_k}\cdots \Sigma_{g_1}\in A_0 .
\]
Each \emph{orbit point} $q_\alpha$ is primitive in $B$, as the image of a primitive idempotent under an
automorphism, and $P_\alpha$ is a projection. Write $r_\alpha=2q_\alpha-e$ and
$\Sigma_\alpha=2P_\alpha-1$. Different labels may name the same $q_\alpha$ but different
$P_\alpha$; their images under $\pi$ agree by Proposition~\ref{prop:bri:eta}. Composing the
conjugations by $\Sigma_j$ gives (Appendix~\ref{app:bri:lifts}):

\leannote{formal}{\leandecl{hasSequentialEffectLift_orbit_corner}, \leandecl{hasSequentialEffectLift_reflection}; for an arbitrary orbit label: \leandecl{hasSequentialEffectLift_orbit_reflection}.}
\begin{lemma}[Lifts of conjugated products]\label{lem:bri:lift}
For orbit labels $\alpha_1,\dots,\alpha_s$, $s\ge1$, there is a formal word combination $X$, a \emph{lift}, with
\[
E(X)=P_{\alpha_1}\cdots P_{\alpha_{s-1}}P_{\alpha_s}P_{\alpha_{s-1}}\cdots P_{\alpha_1},
\qquad\theta(X)=U_{q_{\alpha_1}}\cdots U_{q_{\alpha_{s-1}}}q_{\alpha_s}.
\]
Moreover, if $E(X)=Y$ and $\theta(X)=y$, there is $X'$ with $E(X')=\Sigma_\alpha Y\Sigma_\alpha$ and
$\theta(X')=U_{r_\alpha}y$. These identities hold for any projections $P_i$.
\end{lemma}

\emph{The orbit spans $B$.} The Peirce decomposition gives, for an idempotent $q$ and
any $x$, and in any associative algebra for a projection $P$ and any $Y$,
\begin{equation}\label{eq:bri:peirceid}
q\jp x=U_qx+\tfrac14\bigl(x-U_{r_q}x\bigr)\quad(r_q=2q-e),
\end{equation}
\begin{equation}\label{eq:bri:assocpeirce}
P\jp Y=PYP+\tfrac14\bigl(Y-\Sigma Y\Sigma\bigr)\quad(\Sigma=2P-1),
\end{equation}
where $P\jp Y=\tfrac12(PY+YP)$. (Both sides of \eqref{eq:bri:peirceid} agree on each Peirce space of $q$.)

\leannote{formal}{\leandecl{generatedMenu_reflection_span}.}
\begin{lemma}[Orbit span]\label{lem:bri:orbit}
If each $p_i$ is primitive in $B$, then $B=\spn\bigl(\{e\}\cup\{q_\alpha\}\bigr)$.
\end{lemma}

\begin{proof}
The span $B'$ of the right side lies in $B$ and is mapped into itself by each $U_{q_\alpha}$
(by \eqref{eq:bri:lambda}) and each $U_{r_\alpha}$ (which fixes $e$ and permutes orbit points), hence by
each $q_\alpha\jp{}$ (by \eqref{eq:bri:peirceid}). So $B'$ is a unital subalgebra
containing every $p_i$, and $B'=B$. Details are in Appendix~\ref{app:bri:orbit}.
\end{proof}

\leannote{formal}{\leandecl{generated_cyclicHilbertJordanMap}.}
\begin{proposition}[The reconstructed homomorphism]\label{prop:bri:eta}
Suppose a sequential projective representation reproduces all words and every test is
primitive in $B$. Then
\[
\eta\Bigl(c_0e+\sum_rc_rq_{\alpha_r}\Bigr)=c_0\,1+\sum_rc_r\,\pi(P_{\alpha_r})
\]
defines a unital Jordan homomorphism $\eta:B\to B(\Hil_\varphi)_{\sa}$ with
$\ip\Omega{\eta(x)\Omega}=\ip\rho x$ for all $x\in B$.
\end{proposition}

\begin{proof}
To define $\eta$ on the orbit span, the operators $\pi(P_\alpha)$ must satisfy every linear
relation among the $q_\alpha$ and the unit. To preserve products, they must also satisfy the
purity relation. In each case a square has a lift with Jordan evaluation zero,
so the operator being squared vanishes on the cyclic space by Lemma~\ref{lem:bri:null}.

Let $z=c_0e+\sum_\alpha c_\alpha q_\alpha=0$ and put $Z=c_0 1+\sum_\alpha c_\alpha P_\alpha$.
In $Z^2$ the two orders of each product combine into a Jordan product. By
\eqref{eq:bri:assocpeirce}, $P_\alpha\jp P_\beta$ is the sum of the compression
$P_\alpha P_\beta P_\alpha$ and a quarter of $P_\beta-\Sigma_\alpha P_\beta\Sigma_\alpha$.
Lemma~\ref{lem:bri:lift} lifts the compression with $s=2$, the projection $P_\beta$
with $s=1$ and its conjugate by the last assertion. Their Jordan evaluations combine to
$q_\alpha\jp q_\beta$ by \eqref{eq:bri:peirceid}. Taking these lifts and the empty word
with the coefficients in the expansion of $Z^2$ gives a lift of $Z^2$ with evaluation
$z^2=0$. Lemma~\ref{lem:bri:null} gives $\pi(Z)=0$, so the formula for $\eta$ defines
a unital linear map on $B$ by Lemma~\ref{lem:bri:orbit}.

For the product, fix $\alpha,\beta$ and put $c=\lambda_{q_\alpha}(q_\beta)$.
The square of $P_\alpha P_\beta P_\alpha-cP_\alpha$ has a lift by
Lemma~\ref{lem:bri:lift}. Its three terms evaluate under $\theta$ to
\[
 U_{q_\alpha}U_{q_\beta}q_\alpha
 =U_{U_{q_\alpha}q_\beta}e=c^2q_\alpha,\qquad
 -2c\,U_{q_\alpha}q_\beta=-2c^2q_\alpha,\qquad c^2q_\alpha.
\]
Their sum vanishes, so $\pi(P_\alpha)\pi(P_\beta)\pi(P_\alpha)=c\,\pi(P_\alpha)$ by Lemma~\ref{lem:bri:null}. By linearity
$\pi(P_\alpha)\eta(x)\pi(P_\alpha)=\lambda_{q_\alpha}(x)\pi(P_\alpha)$
for arbitrary $x$, including $e$ since $\lambda_{q_\alpha}(e)=1$.
For $\alpha=(g,i)$ and $\beta=(h,k)$, both $U_{r_\alpha}q_\beta$ and
$\Sigma_\alpha P_\beta\Sigma_\alpha$ have label $((g,i,\bar g,h),k)$, with $\bar g$ the
reverse of $g$ (Appendices~\ref{app:bri:orbit}--\ref{app:bri:eta}). Thus $\eta$ takes reflection by $r_\alpha$
to conjugation by $\pi(\Sigma_\alpha)$ on every orbit point, and on $e$ since both operations
fix the unit. Applying $\eta$ to \eqref{eq:bri:peirceid} now gives
\[
 \eta(q_\alpha\jp x)=\lambda_{q_\alpha}(x)\pi(P_\alpha)
 +\tfrac14\bigl(\eta(x)-\pi(\Sigma_\alpha)\eta(x)\pi(\Sigma_\alpha)\bigr)
 =\pi(P_\alpha)\jp\eta(x).
\]
The unit and the $q_\alpha$ span $B$, so this proves multiplicativity.
Matching a lift of each $P_\alpha$ gives the stated expectation by linearity.
\end{proof}

\emph{The contradiction.} Let $B=\J$. The map $\eta$ is a unital Jordan homomorphism of $\J$ into the real associative algebra of bounded operators on $\Hil_\varphi$, and $\eta(e)=1\ne0$ because $\|\Omega\|=1$. Its kernel is therefore a proper ideal of the simple algebra $\J$ (Section~\ref{sec:set:eja}), so $\eta$ is injective and $\J$ would be special, contradicting Albert's 1950 theorem~\cite[pp.~372--374]{Albert1950}. Corollary~\ref{thm:tet:albert} gives a self-contained proof, which uses nothing from this section.

The argument used no four-point invariant, no finite rank, no normality or faithfulness of
$\varphi$, no positivity of $\rho$, and nothing about the original Hilbert space beyond its
cyclic representation.

\subsection{The converse: embed and construct}\label{sec:bri:converse}

Let $p_1,\dots,p_n$ be atoms of $\J$ with $B\neq\J$. Then $\dim B<27$, so no simple ideal of $B$ is isomorphic to the $27$-dimensional $\J$, and by
the classification each simple ideal of
$B$ (Section~\ref{sec:set:eja}) is one of $H_m(\R)$, $H_m(\C)$, $H_m(\Ha)$ or a spin factor.
Summing the faithful representations of Appendix~\ref{app:bri:extend} over these ideals gives
an injective unital Jordan homomorphism $\iota:B\to H_d(\C)$ for some finite $d$. The
following lemma turns the restriction of a state of $\J$ to $B$ into a density matrix on
$\C^d$.

\leannote{formal}{\leandecl{explicit_state_all_words}, \leandecl{explicit_state_subalgebra_words}; uniqueness of $z$: \leandecl{exists_unique_trace_representative}.}
\begin{lemma}[Explicit state]\label{lem:bri:state}
Let $W$ be a Euclidean Jordan algebra with unit $e_W$, $\omega$ a linear functional on $W$ with
$\omega(x^2)\ge0$ for all $x\in W$ and $\omega(e_W)=1$, $p_1,\dots,p_n$ idempotents of $W$, and
$\iota:W\to H_d(\C)$ an injective unital Jordan homomorphism. There is a unique $z\in W$ with
\[
\Tr\bigl(\iota(z)\iota(x)\bigr)=\omega(x)\qquad\text{for all }x\in W .
\]
Then $\sigma=\iota(z)$ is a density matrix, and the projections $P_i=\iota(p_i)$ on $\C^d$ with
the state $X\mapsto\Tr(\sigma X)$ satisfy $\Tr(\sigma E_w)=\omega(\theta_W(w))$ for every word $w$,
where $\theta_W(w)=U_{q_1}\cdots U_{q_m}e_W$ with $q_t\in\{p_i,e_W-p_i\}$. In particular, if $W$ is
a unital subalgebra of a Euclidean Jordan algebra $V$ and $\omega(x)=\ip\rho x$ for a state $\rho$
of $V$, they form a sequential projective representation of the statistics of the tests from
$\rho$: $\Tr(\sigma E_w)=\Pr_\rho(w)$.
\end{lemma}

\begin{proof}
The pairing $(x,y)\mapsto\Tr(\iota(x)\iota(y))$ is positive definite
because $\iota$ is injective with Hermitian values, so $z$ exists and is unique. Write
$z=\sum_k\mu_kc_k$ with orthogonal spectral idempotents $c_k$. Cyclicity of the trace gives
\[
0\le\omega(c_k)=\Tr\bigl(\iota(z)\iota(c_k)\bigr)
=\Tr\iota(z\jp c_k)=\mu_k\Tr\iota(c_k).
\]
Each $\iota(c_k)$ is a nonzero projection, so $\mu_k\ge0$. Hence $\sigma$ is positive
and has trace $\omega(e_W)=1$.

A unital Jordan homomorphism carries complements to complements and $U_ab$ to
$\iota(a)\iota(b)\iota(a)$. Applied letter by letter, this gives $\iota(\theta_W(w))=E_w$,
hence $\Tr(\sigma E_w)=\omega(\theta_W(w))$. In a unital subalgebra $W$ of $V$ the updates are
the restrictions of those of $V$, so $\theta_W(w)=\theta(w)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bridgeJ}]
In (1), $B\neq\J$ implies that $B$ is special, by the embedding $\iota$ above, and $B=\J$ is
not special~\cite[pp.~372--374]{Albert1950}. $(1)\Rightarrow(2)$: apply
Lemma~\ref{lem:bri:state} to $W=B$, the atoms $p_i$, the embedding $\iota$ and
$\omega(x)=\ip\rho x$ for $x\in B$; here $\omega(x^2)\ge0$ because $x^2\in\J_+$, and
$\omega(e)=\tr\rho=1$. $(2)\Rightarrow(3)$ is trivial. $(3)\Rightarrow(1)$: if $B=\J$, the
atoms are primitive in $B$, and a representation reproducing all words gives the unital
Jordan homomorphism $\eta$ of Proposition~\ref{prop:bri:eta}, which the contradiction above
excludes. The last sentence of the theorem is the contrapositive of this implication.
\end{proof}
 \section{Three atoms fit a qutrit; four need not}\label{sec:four}
\label{sec:fp}

By Theorem~\ref{thm:bridgeJ}, the algebra generated by the tests decides whether a sequential
projective representation reproduces them. One atom $p$ generates $\R p\oplus\R(e-p)$, and a
qubit reproduces its test. Two atoms $p,q$ generate a subalgebra contained in $\spn\{e,p,q,p\jp q\}$, a
copy of $\R\oplus H_2(\R)$ when they are distinct and not orthogonal, and a real qutrit with two
rank-one projections at angle $\arccos\sqrt{\ip pq}$ reproduces them.

Conventions for octonions and for $\J$ are those of Appendix~\ref{app:conv}, and
$\Ffour=\Aut(\J)$ is the automorphism group of $\J$, a compact Lie group of dimension $52$
(Appendix~\ref{app:A:F4}). A \emph{complex subalgebra} is a unital Jordan
subalgebra of $\J$ isomorphic to $\HC$, and a \emph{quaternionic subalgebra} one isomorphic
to $\HH$. The
standard ones are $H_3(\C_i)$ and $H_3(\Ha)$, with $\C_i=\spn\{1,i\}$ and
$\Ha=\spn\{1,i,j,ij\}$.

For four atoms the issue is whether the fourth fits into a quaternionic subalgebra with
the first three. Sections~\ref{sec:fp:three}--\ref{sec:fp:inv} decide this from thirteen
traces by calculations in the normal forms of Appendix~\ref{app:conv}.
Section~\ref{sec:fp:tetra} derives an identity for four projections without using octonions,
then evaluates it on these same traces.

\subsection{Three atoms always sit in a qutrit}\label{sec:fp:three}

\leannote{route}{\leandecl{complexTripleContract_holds}: the normalizing automorphisms are constructed in the development, without the facts on $\Ffour$ used in the printed proof. With only the space $\C^3$ recorded: \leandecl{AlbertChallenge.three_atoms}.}
\begin{proposition}[Three atoms]\label{prop:three}
Any three atoms $p_1,p_2,p_3$ of $\J$ lie in a common complex subalgebra $W\subseteq\J$.
Consequently, for every state $\rho$ of $\J$, the statistics of the three tests from $\rho$
have a sequential projective representation on $\C^3$ with rank-one projections
and a density-matrix state.
\end{proposition}

Earlier results on triangles and on algebras generated by three idempotents are recalled in
Section~\ref{sec:prior:invariants}. The proof below also
covers degenerate triples, and it gives rank-one projections, where a quaternionic subalgebra
would give only rank-two projections on $\C^6$.

\begin{proof}
Lemma~\ref{lem:A:three} gives $g\in\Ffour$ with $gp_1,gp_2,gp_3\in H_3(\C_i)$; put
$W=g^{-1}H_3(\C_i)$. The consequence is Lemma~\ref{lem:A:restrict}: a unital Jordan isomorphism
$\psi:W\to H_3(\C)$ preserves the trace form, so it sends atoms to rank-one
projections, and for the trace-orthogonal projection $\rho_W$ of $\rho$ onto $W$,
$\psi(\rho_W)$ is a density matrix that reproduces every word in the three tests.
\end{proof}

\subsection{Thirteen traces}\label{sec:fp:traces}

For four atoms, words of length at most four from $e/3$ determine six numbers for pairs,
four for triples and three for all four atoms together.

\leannote{formal}{\leandecl{fpOverlap}, \leandecl{fpTriangle}, \leandecl{fpDoublePair1}, \leandecl{fpOmega1} and their analogues.}
\begin{definition}[The thirteen traces]\label{def:traces}
For atoms $p_A,p_B,p_C,p_D$ of $\J$ define the six transition probabilities, the four shape
invariants and the three double-pair traces
\begin{gather*}
o_{ij}=\ip{p_i}{p_j},\qquad R_{ijk}=\ip{p_i\jp p_j}{p_k},\\
t_1=\ip{p_A\jp p_B}{p_C\jp p_D},\quad
t_2=\ip{p_A\jp p_C}{p_B\jp p_D},\quad
t_3=\ip{p_A\jp p_D}{p_B\jp p_C},
\end{gather*}
and the combinations $\omega_r=t_1+t_2+t_3-2t_r$ ($r=1,2,3$).
\end{definition}

The transition probabilities are also called overlaps. The shape invariants are symmetric in their labels, because the trace form is associative,
$\ip{x\jp y}z=\ip x{y\jp z}$. For atoms of a qutrit, $p_k=|a_k\rangle\langle a_k|$, one has
$o_{ij}=|\langle a_i|a_j\rangle|^2$ and $R_{ijk}=\operatorname{Re}\langle a_i|a_j\rangle
\langle a_j|a_k\rangle\langle a_k|a_i\rangle$, the real part of the three-state Bargmann
invariant~\cite[p.~1, Eq.~(1)]{OszmaniecBrodGalvao2021}. When $o_{ij}o_{jk}o_{ki}>0$,
$R_{ijk}/\sqrt{o_{ij}o_{jk}o_{ki}}$ is the cosine of its phase. By
Proposition~\ref{prop:three} the same holds for any three atoms of $\J$, computed in a
complex subalgebra containing them. The double-pair traces are the only ones that involve all four atoms.

The combinations $\omega_r$ arise when a product of three projections is added to its
reverse (Lemma~\ref{lem:fp:access}). The corresponding Jordan triple product gives, by
associativity of the trace form,
\begin{equation}\label{eq:fp:Q}
\begin{aligned}
Q_{j;klm}&:=\ip{p_j}{(p_k\jp p_l)\jp p_m+(p_m\jp p_l)\jp p_k-(p_k\jp p_m)\jp p_l}\\
&\phantom{:}=\ip{p_j\jp p_m}{p_k\jp p_l}+\ip{p_j\jp p_k}{p_m\jp p_l}-\ip{p_j\jp p_l}{p_k\jp p_m},
\end{aligned}
\end{equation}
so that $Q_{A;BCD}=\omega_2$, $Q_{A;CDB}=\omega_3$ and $Q_{A;DBC}=\omega_1$.

\paragraph{Reading the traces from words.} Start in the maximally mixed state $e/3$, write
words in chronological order with $i$ for ``yes'' on test $i$ and $\bar\imath$ for ``no''. The
Jordan multiplication operator $L_p x=p\jp x$ of an idempotent is a signed sum of the identity
and the two L\"uders updates,
\begin{equation}\label{eq:fp:access}
L_p=\tfrac12\bigl(\id+U_p-U_{e-p}\bigr),
\end{equation}
since both sides act as $1,\frac12,0$ on the Peirce spaces of $p$; the same identity holds for
a projection $P$ acting on operators by $X\mapsto\frac12(PX+XP)$. So the operators generated
by the L\"uders updates are those generated by the $L_{p_i}$, and products bracketed from the right,
$p_{i_1}\jp(p_{i_2}\jp(\cdots))$, paired with a state are combinations of word probabilities.

For example, associativity of the trace form gives $t_1=\ip{p_A}{L_{p_B}L_{p_C}p_D}$.
Since $U_pe=p$ and $U_px=\ip px\,p$ for an atom, a word that starts with $i$ and ends with $k$ has probability
$\frac13\ip{p_i}{X p_k}$, where $X$ is the product of the intermediate $U$-operators, and
\eqref{eq:fp:access} gives
\begin{align*}
o_{ij}&=3\Pr(i,j),\qquad
R_{ijk}=\tfrac32\bigl[\Pr(i,k)+\Pr(i,j,k)-\Pr(i,\bar\jmath,k)\bigr],\\
t_1&=\tfrac34\textstyle\sum_{\sigma,\tau}\varepsilon_\sigma\varepsilon_\tau\,
\Pr(A,\sigma_B,\tau_C,D),
\end{align*}
where $\sigma,\tau$ range over ``skip'', ``yes'', ``no'' with signs $+,+,-$; $t_2,t_3$
follow by relabelling. In $t_1$ the two $L$ operators each supply a factor $\tfrac12$ and
conversion from probabilities starting at $e/3$ supplies the factor $3$.
Transition probabilities need words of length two, shape invariants
length three, double-pair traces length four.

The thirteen traces are not independent. Because $\J$ has rank three, the fourth elementary
symmetric function of any spectrum vanishes, and this gives one relation, linear in the shape
invariants and double-pair traces.

\leannote{formal}{\leandecl{canonical_fourPrimitive_trace_relation}.}
\begin{proposition}[The trace relation]\label{prop:fp:tracerel}
Let $V$ be a Euclidean Jordan algebra of rank three in which primitive idempotents have trace
one (for instance $\J$, or a complex or quaternionic subalgebra of $\J$). For any four
primitive idempotents $p_A,p_B,p_C,p_D$ of $V$,
\begin{equation}\label{eq:fp:tracerel}
t_1+t_2+t_3=\tfrac12-\tfrac12\sum_{i<j}o_{ij}
+\tfrac12\bigl(o_{AB}o_{CD}+o_{AC}o_{BD}+o_{AD}o_{BC}\bigr)
+R_{ABC}+R_{ABD}+R_{ACD}+R_{BCD}.
\end{equation}
\end{proposition}

\begin{proof}
For $x=\sum_i\lambda_ip_i$ with real $\lambda_i$, the spectral theorem
\cite[Thm.~III.1.2]{FarautKoranyi1994} and power associativity make $s_k=\tr(x^k)$ the power
sums of three eigenvalues, so Newton's identities give the polynomial identity in $\lambda$
\[
24e_4=s_1^4-6s_1^2s_2+3s_2^2+8s_1s_3-6s_4=0 .
\]
The coefficient of $\lambda_A\lambda_B\lambda_C\lambda_D$ in this identity is
\eqref{eq:fp:tracerel}; Appendix~\ref{app:A:tracerel} computes it.
\end{proof}

The relation is the four-point analogue of $N(p_1+p_2+p_3)=1-o_{12}-o_{13}-o_{23}+2R_{123}$,
the multilinear coefficient of the cubic norm $N$, the determinant of $\J$
(Appendix~\ref{app:A:alb}). That three-atom formula is the trace of the generic minimal equation
at $x=p_1+p_2+p_3$, with $\tr x^\#=\frac12\bigl((\tr x)^2-\tr x^2\bigr)$, $\tr x=3$,
$\tr x^2=3+2\sum_{i<j}o_{ij}$ and $\tr x^3=3+6\sum_{i<j}o_{ij}+6R_{123}$ (for this calculus on $\J$ see also Dray and
Manogue~\cite[Eqs.~(7)--(13), p.~3]{DrayManogue1999}). The equation and $x^\#$ are recalled in Appendix~\ref{app:A:alb}. The four-point relation also follows by multiplying the generic
minimal equation $x^3-s_1x^2+e_2x-e_3e=0$ by $x$ and taking the trace.

\paragraph{The dimension count.} The thirteen traces with one relation invite comparison
with the dimension of the space of configurations. The following two background observations
are not used later.

On the open set of \emph{generating quadruples}, four atoms that together with $e$
generate $\J$, the compact group $\Ffour$ acts
freely, since a Jordan automorphism fixing the generators fixes every Jordan product of them and
so the generated algebra. Its action is proper by compactness. As $\OP=\Ffour/\Spin(9)$ has
dimension $16$ and $\Ffour$ is a compact Lie group of dimension $52$ (Yokota~\cite[Thms.~2.8.3,
2.10.2]{Yokota2009}), the quotient is therefore a smooth manifold of dimension $4\cdot16-52=12$
by the quotient manifold theorem (Lee~\cite[Thm.~21.10, p.~544]{Lee2013}). The set of generating
quadruples is dense: by Theorem~\ref{thm:fourpoint}(iii) it is where the polynomial function
$\Acal$ is nonzero, and $\Acal$ does not vanish identically on the connected real-analytic manifold $(\OP)^4$
(Corollary~\ref{thm:tet:albert} exhibits a quadruple with $\Acal=\frac1{5832}$).

Traces of Jordan products are invariants of the quadruple. For $k$ elements of the Albert algebra over an
algebraically closed field of characteristic zero, the polynomial invariants of the automorphism
group form a finitely generated module over the algebra generated by such traces (Elduque and
Iltyakov~\cite[Cor.~1, p.~509]{ElduqueIltyakov1999}). The two algebras coincide for $k\le3$
(Iltyakov~\cite[Thm.~1, p.~2]{Iltyakov1997gen}, who credits the cases $k=1,2$ to earlier work),
and for $k\ge5$ some invariant is not a trace polynomial (Iltyakov~\cite[Prop.~8,
p.~21]{Iltyakov1997lap}); these two results leave $k=4$ undecided. For split octonions over an
algebraically closed field of characteristic other than two, the $G_2$-invariants of several
traceless octonions are generated by the traces of products of at most three of them, repeated
indices included, and a skew-symmetrized trace of four (Zubkov and
Shestakov~\cite[Cor.~7.11, Rem.~7.12]{ZubkovShestakov2018};
see~\cite[\S2D, pp.~2161--2162]{LopatinZubkov2024}), and the traces of products of at most three
of them, repeated indices included, do not separate quadruples of traceless
octonions~\cite[Prop.~4.5, Claim~3, p.~2165]{LopatinZubkov2024}.

\subsection{The four-point invariant}\label{sec:fp:inv}

Choose a complex subalgebra $W$ containing the first three atoms
(Proposition~\ref{prop:three}). By associativity of the trace form, each of the nine traces
involving the fourth pairs it with an element of $W$. For example,
$t_1=\ip{p_D}{(p_A\jp p_B)\jp p_C}$. Replacing $p_D$ by its trace-orthogonal projection
onto $W$ therefore leaves all thirteen traces unchanged.

This projection is a qutrit density matrix. When the triangle factor $\Delta_W$ below is
nonzero, the first three atoms generate $W$, and the rank of the projection tells how far
the fourth extends it. Rank one puts the fourth in $W$, rank two puts the four in a
quaternionic subalgebra but the fourth outside $W$, and rank three gives all of $\J$
(Corollary~\ref{cor:fp:rank}). Multiplying the determinant by $\Delta_W$ gives the
four-point invariant $\Acal$ (Proposition~\ref{prop:windowdet}).

The following polynomial defines $\Acal$ for all quadruples. Its sixteen terms are used
individually only in Appendix~\ref{app:A:Acal}. Here $\omega_r=t_1+t_2+t_3-2t_r$.
\begin{equation}\label{eq:A:Acal52}
\begin{aligned}
\Acal={}&o_{AB}o_{AC}o_{AD}o_{BC}o_{BD}o_{CD}
-\bigl(R_{ABC}^2\,o_{AD}o_{BD}o_{CD}+R_{ABD}^2\,o_{AC}o_{BC}o_{CD}\\
&+R_{ACD}^2\,o_{AB}o_{BC}o_{BD}+R_{BCD}^2\,o_{AB}o_{AC}o_{AD}\bigr)\\
&-4R_{ABC}R_{ABD}R_{ACD}R_{BCD}
-\bigl(o_{AB}o_{CD}\,\omega_1^2+o_{AC}o_{BD}\,\omega_2^2+o_{AD}o_{BC}\,\omega_3^2\bigr)\\
&+2\omega_1\bigl(R_{ABC}R_{ABD}\,o_{CD}+R_{ACD}R_{BCD}\,o_{AB}\bigr)\\
&+2\omega_2\bigl(R_{ABC}R_{ACD}\,o_{BD}+R_{ABD}R_{BCD}\,o_{AC}\bigr)\\
&+2\omega_3\bigl(R_{ABC}R_{BCD}\,o_{AD}+R_{ABD}R_{ACD}\,o_{BC}\bigr)
-2\,\omega_1\omega_2\omega_3 .
\end{aligned}
\end{equation}
The polynomial is symmetric under all $24$ relabellings of $A,B,C,D$, invariant under
$\Ffour$, and of degree three in each atom (Appendix~\ref{app:A:Acal}).
Where $o_{AB}o_{AC}o_{AD}>0$, put $a=\sqrt{o_{AB}}$, $b=\sqrt{o_{AC}}$, $c=\sqrt{o_{AD}}$.
The proof uses the shorter formula
\begin{equation}\label{eq:fp:Acal}
\Acal=a^2b^2c^2\bigl(\det G-s^2\bigr).
\end{equation}
In the normal form \eqref{eq:fp:normal}, three octonions attached to the edges $BC,BD,CD$
have squared norms $o_{BC},o_{BD},o_{CD}$. Their imaginary parts have Gram matrix $G$ and,
in the order $BC,CD,BD$, scalar triple product $s$. The entries of $G$ and the number $s$
are rational functions of the traces and $a,b,c$ (equation~\eqref{eq:A:G}).
Appendix~\ref{app:A:Acal} proves \eqref{eq:fp:Acal} for the thirteen traces treated as
independent variables.

For atoms $p_1,p_2,p_3$ define the \emph{triangle factor}
\begin{gather*}
\Delta_W(p_1,p_2,p_3)=N(p_1+p_2+p_3)\,\bigl(o_{12}o_{23}o_{31}-R_{123}^2\bigr),\\
N(p_1+p_2+p_3)=1-o_{12}-o_{13}-o_{23}+2R_{123}.
\end{gather*}
For atoms of a qutrit,
$p_k=|a_k\rangle\langle a_k|$, the first factor is $|\det(a_1,a_2,a_3)|^2$ and the second is
the square of the imaginary part of the Bargmann invariant
$\langle a_1|a_2\rangle\langle a_2|a_3\rangle\langle a_3|a_1\rangle$, equal to
$o_{12}o_{23}o_{31}\sin^2\phi$ when the overlaps are positive and $\phi$ is the Bargmann phase; so
$\Delta_W\ne0$ says that the three vectors are linearly independent and the Bargmann invariant is
not real.

In part (iv) of the next theorem, $i$, $j$ and $\ell$ are the octonion units of the
Cayley--Dickson construction $\Oct=\Ha\oplus\Ha\ell$ with $\Ha=\spn_\R\{1,i,j,ij\}$
(Appendix~\ref{app:A:oct}).

\leannote{formal}{\leandecl{thm_fourpoint}; the strict signs in (iv): \leandecl{lemma_A_normal_nondegenerate}. Parts (i) and (iii): \leandecl{AlbertChallenge.fourPoint_criterion}. The converse in (ii) assumes a trace-preserving identification of the quaternionic subalgebra.}
\begin{theorem}[Four-point criterion]\label{thm:fourpoint}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ and $\Acal$ the polynomial \eqref{eq:A:Acal52} in their
thirteen traces. Then:
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\Acal\ge0$;
\item $\Acal=0$ if and only if the four atoms lie in a common quaternionic subalgebra of $\J$;
\item $\Acal>0$ if and only if $\Jord\langle e,p_A,p_B,p_C,p_D\rangle=\J$;
\item if no two of the atoms coincide or are orthogonal, then there is $g\in\Ffour$ with
$gp_i=v_iv_i^\dagger$ for the unit vectors
\begin{equation}\label{eq:fp:normal}
v_A=(1,0,0),\enspace v_B=(B_0,B_1,0),\enspace v_C=(C_0,\,C_1+C_2i,\,C_3),\enspace
v_D=(D_0,X,Y),
\end{equation}
with $B_0,B_1,C_0,D_0>0$, $C_2,C_3\ge0$, $C_1\in\R$, $X=x_0+x_1i+x_2j$ and
$Y=y_0+y_1i+y_2j+y_3\,ij+y_4\ell$ ($x_k,y_k$ real, $x_2,y_4\ge0$), and then
\begin{equation}\label{eq:fp:assoc}
\Acal=\tfrac14\,B_0^2B_1^4\,C_0^2C_2^2C_3^2\,D_0^2\,\bigl|[i,X,Y]\bigr|^2
=B_0^2B_1^4\,C_0^2C_2^2C_3^2\,D_0^2\,x_2^2y_4^2.
\end{equation}
Here $vv^\dagger$ has the entries $v_a\bar v_b$, and $[x,y,z]=(xy)z-x(yz)$ is the associator.
\end{enumerate}
\end{theorem}

That some four atoms generate $\J$ was known (Section~\ref{sec:prior:generation}).

\begin{proof}
Suppose first that no pair coincides or is orthogonal. In the normal form
\eqref{eq:fp:normal} of Lemma~\ref{lem:A:normal}, the three overlaps at $A$ give
$(a,b,c)=(B_0,C_0,D_0)$. On the opposite face, put $z=C_1+C_2i$. The three edge amplitudes
of Lemma~\ref{lem:A:Aform} are
\[
g_1=B_0C_0+B_1z,\qquad g_2=B_0D_0+B_1X,\qquad g_3=C_0D_0+\bar zX+C_3Y .
\]
With $u_r=\operatorname{Im}g_r$, the lemma gives $G=(\ip{u_r}{u_t})_{r,t}$ and
$s=\ip{u_1\times u_3}{u_2}$. Thus the Harvey--Lawson identity \eqref{eq:A:HL} turns
the difference $\det G-s^2$ into $\tfrac14|[g_1,g_3,g_2]|^2$.

Real parts drop out of the associator, and $z,\bar z X,X$ lie in one associative
subalgebra. Only $C_3Y$ in $g_3$ contributes, giving
$[g_1,g_3,g_2]=-B_1^2 C_2 C_3[i,X,Y]$ (Lemma~\ref{lem:A:Aform}(c)).
By alternativity and the Cayley--Dickson rule,
$[i,X,Y]=x_2y_4[i,j,\ell]=2x_2y_4(ij)\ell$. Inserting these two equalities in
\eqref{eq:fp:Acal} gives both expressions in (iv) and proves $\Acal\ge0$ in this case.

A unital identification of a quaternionic subalgebra with $\HH$ preserves traces, since it maps
a Jordan frame to three nonzero orthogonal idempotents with sum $e$, each of trace one. For a
quadruple in such a subalgebra, Lemma~\ref{lem:A:zero}(a) gives the zero pattern of
\eqref{eq:fp:normal} with $X,Y\in\Ha$ and without the sign conditions, and the polynomial
identity of Lemma~\ref{lem:A:Aform}(c) gives $\Acal=0$. By Lemma~\ref{lem:A:degenerate} this
covers every coincident or orthogonal pair (four atoms with such a pair lie in a common quaternionic subalgebra), which completes (i).

Conversely, when no two of the atoms coincide or are orthogonal, $\Acal=0$ forces $C_2C_3x_2y_4=0$, and
Lemma~\ref{lem:A:zero}(b) puts the atoms in a quaternionic subalgebra in
each of these four cases. This proves (ii). When $\Acal>0$, no two of the atoms coincide or are orthogonal, none of
$C_2,C_3,x_2,y_4$ is zero, and Lemma~\ref{lem:A:generate} gives generation. A generating quadruple
lies in no proper subalgebra, so (i) and (ii) give the converse in (iii).
\end{proof}

\leannote{formal}{\leandecl{prop_windowdet}, \leandecl{prop_windowdet_zero}, for any complex subalgebra containing the three atoms; that it is the one they generate: \leandecl{lemma_A_window_generated}.}
\begin{proposition}[The invariant as a determinant in a complex subalgebra]\label{prop:windowdet}
Let $p_1,p_2,p_3$ be atoms of $\J$ with $\Delta_W(p_1,p_2,p_3)\ne0$. Then
$W=\Jord\langle e,p_1,p_2,p_3\rangle$ is a complex subalgebra, and for every atom $p_4$
\[
\Acal(p_1,p_2,p_3,p_4)=\Delta_W(p_1,p_2,p_3)\cdot N(P_Wp_4),
\]
where $P_W$ is the trace-orthogonal projection of $\J$ onto $W$ and $N$ restricted to $W$ is the
determinant of $3\times3$ Hermitian matrices. If $\Delta_W(p_1,p_2,p_3)=0$, then
$\Acal(p_1,p_2,p_3,p_4)=0$ for every atom $p_4$.
\end{proposition}

\begin{proof}
Assume $\Delta_W\ne0$. Since $p_1+p_2+p_3$ is positive and invertible, $p_4$ cannot
be orthogonal to all three. Relabel them so that $\ip{p_1}{p_4}>0$. In particular
$D_0=\sqrt{\ip{p_1}{p_4}}>0$ when the atoms take the roles $A,B,C,D$ in
\eqref{eq:fp:normal}. Lemma~\ref{lem:A:window}(a),(b) gives this normal form by some
$g\in\Ffour$, with $gW=H_3(\C_i)$ and
\begin{equation}\label{eq:fp:DeltaW}
\Delta_W=B_0^2B_1^4\,C_0^2C_2^2C_3^2 .
\end{equation}
Relabelling leaves both sides unchanged, and $g$ preserves the traces and $N$ and
satisfies $P_{gW}g=gP_W$. In these coordinates the determinant of the projection is
$D_0^2\delta$, where $\delta$ is the difference of the two sides of Cauchy--Schwarz for
the components of $X,Y$ perpendicular to $\C_i$ in the complex space
$\C_i^\perp\cong\C^3$. Lemma~\ref{lem:A:Aform}(c),(d) gives
$\delta=\tfrac14|[i,X,Y]|^2$ and
$\Acal=B_0^2B_1^4C_0^2C_2^2C_3^2\cdot D_0^2\,\delta$.
By \eqref{eq:fp:DeltaW} this is $\Delta_W\,N(P_Wp_4)$.

If $\Delta_W=0$, Lemma~\ref{lem:A:window}(c) gives $\Acal=0$.
\end{proof}

The element $P_Wp_4$ of $W$ is called the \emph{shadow} of $p_4$ in $W$.

\leannote{formal}{\leandecl{cor_fp_rank}. The converse in (ii) assumes a trace-preserving identification of the quaternionic subalgebra.}
\begin{corollary}[Rank trichotomy]\label{cor:fp:rank}
In the situation of Proposition~\ref{prop:windowdet} with $\Delta_W\ne0$, $P_Wp_4$ is a state of
the complex subalgebra $W$, and
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\operatorname{rank}P_Wp_4=1$ if and only if $p_4\in W$;
\item $\operatorname{rank}P_Wp_4\le2$ if and only if $p_1,\dots,p_4$ lie in a common quaternionic
subalgebra (which then contains $W$);
\item $\operatorname{rank}P_Wp_4=3$ if and only if $p_1,\dots,p_4$ generate $\J$.
\end{enumerate}
Moreover $N(P_Wp_4)\le\frac1{27}$, with equality if and only if $P_Wp_4=e/3$.
\end{corollary}

\begin{proof}
By Lemma~\ref{lem:A:restrict} the shadow $\sigma=P_Wp_4$ is positive of trace one,
so it has rank one exactly when $\tr(\sigma^2)=1$. Orthogonality gives
$1=\tr(p_4^2)=\tr(\sigma^2)+\tr((p_4-\sigma)^2)$, so rank one is equivalent to
$p_4=\sigma$, or $p_4\in W$. The shadow has rank at most two exactly when its determinant
vanishes. Proposition~\ref{prop:windowdet} and $\Delta_W\ne0$ identify this with
$\Acal=0$. Theorem~\ref{thm:fourpoint}(ii),(iii) now gives (ii) and (iii), and any
subalgebra containing the three generators contains $W$. The arithmetic--geometric
mean inequality for the three eigenvalues gives the asserted maximum and equality case.
\end{proof}

The right-hand side of
Proposition~\ref{prop:windowdet} is not manifestly symmetric; each choice of the fourth atom
gives a different factorization of the same number.

The quaternionic rank bound also has a converse for complex states. Every complex density
matrix of rank at most two is the complex part of a quaternionic pure state, as shown by
Asorey, Scolarici and Solombrino~\cite[Prop.~4]{AsoreyScolariciSolombrino2007}
and Masillo, Scolarici and Sozzo~\cite[Props.~2--3]{MasilloScolariciSozzo2009}.
To see this, write it as $xx^*+yy^*$ and take the quaternionic unit column $x+yj$, with
$ji=-ij$. The matrix $(x+yj)(x+yj)^*$ has complex part $xx^*+yy^*$. Taking $y=0$ covers rank one.
\subsection{The tetrahedron identity}
\label{sec:fp:tetra}

Suppose a sequential projective representation, with projections $P_A,P_B,P_C,P_D$ and state
$\varphi$, reproduces every word probability of the four tests of atoms $p_A,\dots,p_D$ from a state
$\rho$. By Lemma~\ref{lem:bri:gns} the argument passes to the real cyclic representation: a real Hilbert
space $\mathcal K$, orthogonal projections $P_i$ on it (with the same notation), and a unit vector
$\Omega$ with $\Pr(w)=\|P_w\Omega\|^2$. By Lemma~\ref{lem:purity}, for every atom $p_a$ and
every word $v$ the purity operator $P_aE_vP_a-c(v)P_a$ vanishes on $\mathcal K$, with
$c(v)=\ip{p_a}{\theta(v)}$: in $\J$ a ``yes'' on an atom leaves a multiple of that atom.
The relations below hold on $\mathcal K$, not in general on the original space: a direct summand
to which $\varphi$ gives zero weight can carry projections that violate them without changing any
word probability.

With all six overlaps positive, these operator relations force the tetrahedron statistic
$\Dtet$ to vanish whenever the base projection is nonzero (Theorem~\ref{thm:tetra}).
The atoms give $\Dtet=\Acal/\prod_{i<j}o_{ij}$ (Proposition~\ref{prop:Dacal}), so
a generating quadruple precludes a match from $e/3$ (Corollary~\ref{cor:fp:noideal}).

\leannote{stronger}{\leandecl{cyclic_native_corner_relations}, on the real cyclic space, for all ordered labels including repeated ones.}
\begin{lemma}[Relations forced by the statistics]\label{lem:fp:access}
In this situation, for all distinct labels, as operator identities on the real cyclic space
$\mathcal K$:
\begin{align*}
&\text{(R1)}\quad P_aP_bP_a=o_{ab}P_a,\\
&\text{(R2)}\quad P_a(P_bP_c+P_cP_b)P_a=2R_{abc}\,P_a,\\
&\text{(R3)}\quad P_a(P_bP_cP_d+P_dP_cP_b)P_a=2Q_{a;bcd}\,P_a .
\end{align*}
\end{lemma}

These are the \emph{corner relations}: each says that an operator compressed to the corner
$P_a\mathcal K$ is a multiple of $P_a$.

\begin{proof}
Each relation compresses a Jordan polynomial in the projections. The proof writes that
polynomial as a signed combination of word operators and applies purity to each word.
For a formal word $[v]$ let $D_i[v]=[i,v]-[\bar\imath,v]$, and extend by linearity.
Under either evaluation, $1+D_i$ acts as twice Jordan multiplication by the
$i$th projection or atom, by \eqref{eq:fp:access}. With distinct $x,y,z$, form
\[
 X_1=[x],\qquad X_2=(1+D_x)[y],\qquad
 2X_3=(1+D_z)(1+D_x)[y]+(D_xD_y-D_yD_x)[z].
\]
Under either evaluation $D_i=2L_i-1$, so the commutator in $2X_3$ gives
$4(L_xL_y-L_yL_x)$. On the operator side $L_i(Y)=P_i\jp Y$, and
\[
\begin{aligned}
 E(X_1)&=P_x,\qquad E(X_2)=P_xP_y+P_yP_x,\\
 E(X_3)&=2\bigl[L_zL_x(P_y)+L_xL_y(P_z)-L_yL_x(P_z)\bigr]
       =P_xP_yP_z+P_zP_yP_x .
\end{aligned}
\]
The same three combinations on the Jordan side evaluate to $p_x$, $2p_x\jp p_y$
and $2[p_x\jp(p_y\jp p_z)+p_z\jp(p_x\jp p_y)-p_y\jp(p_x\jp p_z)]$. The last is twice the Jordan triple
product in \eqref{eq:fp:Q}, whose trace against $p_a$ is $Q_{a;xyz}$.

For each word $v$ in one of these combinations, Lemma~\ref{lem:purity} gives
$P_aE_vP_a=\ip{p_a}{\theta(v)}P_a$ on the cyclic space. Summing the identities
with their coefficients gives (R1)--(R3) by \eqref{eq:fp:Q}. The one-letter word
recovers Niestegge's state-independent conditional probability~\cite[\S1, p.~2]{Niestegge2007}.
\end{proof}

Two subspaces with projections $P,Q$
satisfying $PQP=\lambda P$ and $QPQ=\lambda Q$ are \emph{isoclinic}: all their principal
angles are equal, with $\cos^2=\lambda$ (Wong~\cite{Wong1961}, Wolf~\cite{Wolf1963elliptic},
Hoggar~\cite[Prop.~1.2(b)]{Hoggar1977}); so (R1) is the isoclinic relation, and a
representation of four atoms is a configuration of four pairwise isoclinic subspaces with
parameters $o_{ab}$, subject to (R2) and (R3) (for algebras of projections with such relations
see Section~\ref{sec:prior:isoclinic}).

\paragraph{Holonomies at a vertex.} Fix a base vertex $j$ and order the other labels as
$k,l,m$ (Figure~\ref{fig:fp:tetra}); assume all six transition probabilities are positive. The three \emph{triangle
holonomies} at $j$ are
\[
h_1=\frac{P_jP_kP_lP_j}{\nu_1},\quad h_2=\frac{P_jP_lP_mP_j}{\nu_2},\quad
h_3=\frac{P_jP_mP_kP_j}{\nu_3},
\]
\[
\nu_1=\sqrt{o_{jk}o_{kl}o_{lj}},\ \nu_2=\sqrt{o_{jl}o_{lm}o_{mj}},\ \nu_3=\sqrt{o_{jm}o_{mk}o_{kj}}.
\]
Each $h_a$ acts on the corner $P_j\mathcal K$. It is the normalized product of projections
around one triangle, from $j$ back to $j$.

For four equi-isoclinic real subspaces with common positive cosine $c$, Et-Taoui and Fruchard~\cite[Def.~2.8 and \S4, pp.~480, 487]{EtTaouiFruchard2009} give the seven holonomies as conjugacy classes of the normalized products around the four triangles and three quadrilaterals. Here each edge is normalized by its own cosine $\sqrt{o_{ab}}$.

On a qutrit with
$P_i=|a_i\rangle\langle a_i|$, $h_1$ is multiplication by the Bargmann phase factor
$\langle a_j|a_k\rangle\langle a_k|a_l\rangle\langle a_l|a_j\rangle/\nu_1$; in general it is the
operator analogue of that phase factor. On a qutrit the shape
invariants are the real parts of the Bargmann invariants of three pure states~\cite{Bargmann1964}.
Each double-pair trace is the mean of the real parts of two four-state invariants,
$t_1=\frac12\operatorname{Re}\bigl(\Tr P_AP_BP_CP_D+\Tr P_AP_BP_DP_C\bigr)$ and likewise for
$t_2,t_3$, and the combinations of Definition~\ref{def:traces} are single ones:
$\omega_1=\operatorname{Re}\Tr P_AP_CP_BP_D$, $\omega_2=\operatorname{Re}\Tr P_AP_BP_CP_D$ and
$\omega_3=\operatorname{Re}\Tr P_AP_BP_DP_C$. Relations among Bargmann invariants of complex
vectors are studied by Oszmaniec, Brod and Galv\~ao~\cite{OszmaniecBrodGalvao2021}.

By (R2) the Hermitian part of $h_a$ is a scalar $c_a$ times the identity on the
corner. Including the analogous scalar $c_4$ on the opposite face gives
\[
c_1=\frac{R_{jkl}}{\nu_1},\quad c_2=\frac{R_{jlm}}{\nu_2},\quad c_3=\frac{R_{jmk}}{\nu_3},
\quad c_4=\frac{R_{klm}}{\sqrt{o_{kl}o_{lm}o_{mk}}}.
\]
In a product $h_1h_2$ the two traversals of the common edge cancel by (R1), leaving
a circuit through all four vertices. By (R3) the Hermitian parts of
$h_1h_2,h_2h_3,h_3h_1$ are likewise given by the scalars
\[
K_{12}=\frac{Q_{j;klm}}{\sqrt{o_{jk}o_{kl}o_{lm}o_{mj}}},\quad
K_{23}=\frac{Q_{j;lmk}}{\sqrt{o_{jl}o_{lm}o_{mk}o_{kj}}},\quad
K_{31}=\frac{Q_{j;mkl}}{\sqrt{o_{jm}o_{mk}o_{kl}o_{lj}}},
\]
where $K_{ba}=K_{ab}$. Write $N_a=\tfrac12(h_a-h_a^*)$ for the skew part.
Knowing the Hermitian parts of the single and paired loops fixes
$\tfrac12(N_aN_b+N_bN_a)=-M_{ab}I_j$, where $I_j$ is the identity on $P_j\mathcal K$ and
\[
 M_{aa}=1-c_a^2,\qquad M_{ab}=c_ac_b-K_{ab}\quad(a\ne b).
\]
In the product of all three loops the constant and quadratic terms contribute $S$ to
the Hermitian part. Theorem~\ref{thm:tetra} identifies the remainder $c_4-S$ with a
volume element whose square is $\det M$ on a nonzero corner. This leads to the
\emph{tetrahedron statistic} $\Dtet$,
\begin{equation}\label{eq:fp:D}
S=c_1c_2c_3-c_1M_{23}-c_2M_{13}-c_3M_{12},\qquad
\Dtet=\det M-(c_4-S)^2 .
\end{equation}
The thirteen traces, hence $\Dtet$, can be read from words of length at most four
from $e/3$ (Section~\ref{sec:fp:traces}). The corner relations used to prove $\Dtet=0$
require more than a match on those words. Even for $\Acal>0$ there is a representation
matching every word through length six from $e/3$ (Proposition~\ref{prop:cer:universalsix}).

\paragraph{The volume element.} The tetrahedron identity in a representation and its failure for
atoms of $\J$ are two cases of the next lemma. Here $\mathcal B$ denotes an
\emph{alternative} algebra, one in which the associator $[x,y,z]=(xy)z-x(yz)$ is alternating, for instance an associative algebra or $\Oct$
(Appendix~\ref{app:A:oct}).

\leannote{formal}{The four volume declarations are \leandecl{expand}, \leandecl{changeBasis}, \leandecl{square} and \leandecl{octonion}; see the coverage table.}
\begin{lemma}[Volume element]\label{lem:A:clifford}
Let $\mathcal B$ be a real alternative algebra with unit, with real numbers read as multiples of
the unit. Let $N_1,N_2,N_3\in\mathcal B$ satisfy $N_aN_b+N_bN_a=-2M_{ab}$ for a real symmetric
$3\times3$ matrix $M$, and let their \emph{volume element} be
\[
\Gamma=\tfrac12\bigl((N_1N_2)N_3-(N_3N_2)N_1\bigr).
\]
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item $\Gamma=(N_1N_2)N_3+M_{23}N_1-M_{13}N_2+M_{12}N_3$.
\item For a real $3\times3$ matrix $L$, the elements $N'_a=\sum_bL_{ab}N_b$ satisfy the same
relations with $LML^{\mathsf T}$ in place of $M$, and their volume element is $\det(L)\,\Gamma$.
\item If $\mathcal B$ is associative, then $\Gamma^2=\det M$.
\item If $\mathcal B=\Oct$ and $N_1,N_2,N_3$ are imaginary, so that $M$ is their Gram matrix, then
\[
|\Gamma|^2=\det M,\qquad \operatorname{Re}\Gamma=\operatorname{Re}\bigl((N_1N_2)N_3\bigr),\qquad
\operatorname{Im}\Gamma=\tfrac12[N_1,N_2,N_3].
\]
\end{enumerate}
\end{lemma}

Part (c) is the classical fact that the volume element of a Clifford algebra squares to the
determinant of the form; the proof below needs no Clifford module and no positivity of $M$. Part
(d) is Harvey and Lawson's computation of the triple cross product of imaginary octonions,
which equals $-\bar\Gamma$~\cite[App.~B, Def.~B.3 (p.~145), Lemma~B.4 (p.~146), Prop.~B.14 (p.~149)]{HarveyLawson1982}. Since
$\operatorname{Re}((N_1N_2)N_3)=-\ip{N_1\times N_2}{N_3}$ (Appendix~\ref{app:A:oct}), inserting
$\operatorname{Re}\Gamma$ and $\operatorname{Im}\Gamma$ in $|\Gamma|^2=\det M$ gives their
identity~\eqref{eq:A:HL}.

\begin{proof}
For $x$ in the span $V$ of $N_1,N_2,N_3$, by bilinearity, $x^2\in\R1$.

(a) Reverse the factors by adjacent exchanges. In the middle exchange
$(xy)z+(xz)y=x(yz+zy)$ by alternativity. Subtract the middle line below from
the sum of the other two to obtain (a).
\[
\begin{aligned}
 (N_3N_2)N_1+(N_2N_3)N_1&=-2M_{23}N_1,\\
 (N_2N_3)N_1+(N_2N_1)N_3&=-2M_{13}N_2,\\
 (N_2N_1)N_3+(N_1N_2)N_3&=-2M_{12}N_3.
\end{aligned}
\]

(b) The relations for the $N'_a$ follow by bilinearity. The map
$\Gamma(x,y,z)=\frac12((xy)z-(zy)x)$ on $V^3$ is trilinear, and it vanishes when two arguments are
equal: $\Gamma(x,y,x)=0$ trivially, while $x^2$ is a scalar and alternativity gives
$(zx)x=z(xx)$, so $\Gamma(x,x,z)=\frac12(x^2z-zx^2)=0$ and
$\Gamma(z,x,x)=\frac12(zx^2-x^2z)=0$. A trilinear map with this property is alternating, so
$\Gamma(N'_1,N'_2,N'_3)=\det(L)\,\Gamma(N_1,N_2,N_3)$.

(c), (d): reduction. Every real symmetric matrix is congruent to a diagonal one: there is an
invertible real $L$ with $LML^{\mathsf T}$ diagonal (symmetric Gaussian elimination; $M$ may be
singular or indefinite). By (b), passing to the $N'_a$ multiplies $\Gamma$ by $\det L$ and $\det M$
by $(\det L)^2$, and in (d) it keeps the $N'_a$ imaginary. Since $\det L\ne0$, it suffices to prove
$\Gamma^2=\det M$, resp.\ $|\Gamma|^2=\det M$, for diagonal $M$. Then the $N_a$ anticommute
pairwise, $N_a^2=-M_{aa}$, and (a) reads $\Gamma=(N_1N_2)N_3$.

(c) In the associative case, moving the second $N_1$ two places to the left,
$\Gamma^2=N_1N_2N_3N_1N_2N_3=N_1^2\,N_2N_3N_2N_3=-N_1^2N_2^2N_3^2=M_{11}M_{22}M_{33}=\det M$.

(d) The norm of $\Oct$ is multiplicative, so $|\Gamma|^2=|N_1|^2|N_2|^2|N_3|^2=\det M$. For the
real and imaginary parts return to arbitrary imaginary $N_a$. Conjugation reverses products and
changes the sign of imaginary octonions, so $\overline{N_1(N_2N_3)}=-(N_3N_2)N_1$, and
$N_1(N_2N_3)-(N_3N_2)N_1=2\operatorname{Re}(N_1(N_2N_3))$. Hence
\[
2\Gamma=[N_1,N_2,N_3]+2\operatorname{Re}\bigl(N_1(N_2N_3)\bigr).
\]
The associator of imaginary octonions is imaginary: by the same rule
$\overline{[x,y,z]}=-z(yx)+(zy)x=[z,y,x]=-[x,y,z]$. This gives $\operatorname{Im}\Gamma$ and
$\operatorname{Re}\Gamma=\operatorname{Re}(N_1(N_2N_3))=\operatorname{Re}((N_1N_2)N_3)$.
\end{proof}

In an associative algebra the relations give $\Gamma^2=\det M$. For imaginary octonions
$|\Gamma|^2=\det M$ and the imaginary part of $\Gamma$ is half the associator.

\leannote{stronger}{\leandecl{hilbert_tetrahedronNormalized_eq_zero}, \leandecl{hilbert_fpTetraDtet_eq_zero}. The $P_x$ need only be idempotent, not self-adjoint, and (R2) at the base $k$ is used only for the pair $l,m$. Compared form: \leandecl{AlbertChallenge.tetrahedron_identity}.}
\begin{theorem}[Tetrahedron identity]\label{thm:tetra}
Let $P_j,P_k,P_l,P_m$ be orthogonal projections on a real Hilbert space $\mathcal K$ of any
dimension, with $P_j\ne0$. Let $o_{ab}>0$, $R_{abc}$ and
$Q_{j;klm},Q_{j;lmk},Q_{j;mkl}$ be real numbers,
with $Q_{j;xyz}=Q_{j;zyx}$, $o_{ab}=o_{ba}$ and $R_{abc}$ symmetric in its indices. As operator identities on
$\mathcal K$, assume (R1) for all pairs, (R2) at the bases $j$ and $k$, and (R3) at the base $j$. Define $\Dtet$ from these numbers by \eqref{eq:fp:D}.
Then $\Dtet=0$.
\end{theorem}

The precedent is Wolf's Lemma~7 in~\cite{Wolf1963elliptic}, discussed below. No division by
$\sqrt{1-c_a^2}$ occurs, so real triangles ($c_a=\pm1$) and degenerate $M$ are covered.

\begin{proof}
The holonomies at $j$ behave like unit quaternions: their skew parts satisfy Clifford
relations, and the far face $klm$ fixes their volume element, whose square is $\det M$.
An edge from $y$ to $x$ carries the normalized map
$U_{xy}=P_xP_y/\sqrt{o_{xy}}:P_y\mathcal K\to P_x\mathcal K$.
By (R1), $U_{xy}U_{yx}=I_x$ and $U_{yx}U_{xy}=I_y$, where $I_x=P_x$ is the
identity at $x$. The reverse edge is the adjoint. Thus $h_1=U_{jk}U_{kl}U_{lj}$
runs around a triangle from $j$ back to $j$, and the other two $h_a$ are its cyclic counterparts.
Write $\operatorname{sym}H=(H+H^{-1})/2$ for the symmetric part of a product $H$ of edge maps around a closed loop.

Relation (R2) gives $\operatorname{sym}h_a=c_aI_j$. In the following products the edges traversed
in opposite directions cancel:
\[
 h_1h_2=U_{jk}U_{kl}U_{lm}U_{mj},\qquad
 h_1h_2h_3=U_{jk}\bigl(U_{kl}U_{lm}U_{mk}\bigr)U_{kj}.
\]
The first product has denominator $\sqrt{o_{jk}o_{kl}o_{lm}o_{mj}}$, so (R3) at $j$
gives $\operatorname{sym}(h_1h_2)=K_{12}I_j$, with the other pairs obtained cyclically.
In the second product the holonomy at $k$ has symmetric part $c_4I_k$ by (R2).
Conjugation transports that scalar to $j$ since $U_{jk}(c_4I_k)U_{kj}=c_4I_j$.

In the corner with unit $I_j$ suppress this unit in scalar expressions. Write
$h_a=c_a+N_a$, so $h_a^{-1}=c_a-N_a$. Then $1=h_ah_a^{-1}=c_a^2-N_a^2$, and for
$a\ne b$ the symmetric part of $h_ah_b$ is
$c_ac_b+\tfrac12(N_aN_b+N_bN_a)=K_{ab}$. Together these give
\begin{equation}\label{eq:fp:clifford}
 N_aN_b+N_bN_a=-2M_{ab}\qquad (a,b=1,2,3).
\end{equation}
The transported far-face identity reads
\begin{equation}\label{eq:fp:face}
 \operatorname{sym}(h_1h_2h_3)=c_4 .
\end{equation}
Since $h_a^{-1}=c_a-N_a$, the left side is
\[
 \tfrac12\bigl[(c_1+N_1)(c_2+N_2)(c_3+N_3)+(c_3-N_3)(c_2-N_2)(c_1-N_1)\bigr].
\]
The linear terms cancel. The two quadratic terms with coefficient $c_1$ give
$\tfrac12c_1(N_2N_3+N_3N_2)=-c_1M_{23}$ by \eqref{eq:fp:clifford}. Adding the other two
pairs and the constant gives $S=c_1c_2c_3-c_1M_{23}-c_2M_{13}-c_3M_{12}$.
The cubic term is the volume element $\Gamma$. Thus $c_4=S+\Gamma$, and
Lemma~\ref{lem:A:clifford}(a),(c) in the corner algebra gives
\begin{equation}\label{eq:fp:volume}
 \Gamma=N_1N_2N_3+M_{23}N_1-M_{13}N_2+M_{12}N_3=c_4-S,\qquad
 \Gamma^2=\det M .
\end{equation}
Thus $\Dtet\,P_j=0$, and $P_j\ne0$ gives the scalar assertion.
\end{proof}

\emph{Algebraic form.} For idempotents $P_j,P_k,P_l,P_m$ in any associative real algebra
$A$ satisfying the same relations with the same scalar hypotheses, $\Dtet\,P_j=0$.
In the corners $P_x A P_y$, (R1) still makes $U_{yx}$ the inverse edge.
Only these inverses enter the calculation.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[scale=1.0,every node/.style={font=\small}]
\coordinate (j) at (0,0); \coordinate (k) at (90:1.9);
\coordinate (l) at (210:1.9); \coordinate (m) at (330:1.9);
\draw[thick] (k)--(l)--(m)--cycle; \draw (j)--(k) (j)--(l) (j)--(m);
\fill (j) circle (1.5pt) node[above right=1pt] {$j$}; \fill (k) circle (1.5pt) node[above] {$k$};
\fill (l) circle (1.5pt) node[left] {$l$}; \fill (m) circle (1.5pt) node[right] {$m$};
\node at (150:0.75) {$h_1$}; \node at (270:0.62) {$h_2$}; \node at (30:0.75) {$h_3$};
\node[align=left,anchor=west] at (2.4,0.2) {far face $klm$:\\ cosine $c_4$};
\end{tikzpicture}
\caption{Schematic, drawn flat with the vertex $j$ in the middle. The holonomies $h_1,h_2,h_3$
go around the triangles $jkl$, $jlm$, $jmk$. After two contractions by (R1) their product is
the holonomy around the far face $klm$, transported from $k$ to $j$. When the relations hold on a nonzero corner at $j$ this
gives $\Dtet=0$. For four atoms of $\J$ with no coincident or orthogonal pair,
$\Dtet=\tfrac14|[h_1,h_2,h_3]|^2$ in the octonionic form of Proposition~\ref{prop:Dacal}.}
\label{fig:fp:tetra}
\end{figure}

\paragraph{The polynomial in the traces.} Treat $c_1,\dots,c_4,K_{12},K_{23},K_{31}$
as independent variables. Expanding $\det M$ in \eqref{eq:fp:D} gives
\[
\Dtet=-\tfrac14\,\Phi(2c_1,2c_2,2c_3,2c_4;\,2K_{12},2K_{23},2K_{31}),
\]
where
$\Phi(a,b,c,d;x,y,z)=x^2+y^2+z^2+xyz-(ab+cd)x-(ad+bc)y-(ac+bd)z+a^2+b^2+c^2+d^2+abcd-4$
is the classical Fricke polynomial of the four-holed sphere in Goldman's
notation~\cite[arXiv version~1, \S5.2, eqs.~(5.2.1)--(5.2.2)]{Goldman2009}.
Goldman's variables $a,\dots,z$ are traces of matrices in $SL(2,\C)$. Here only the polynomial
identity is needed.

For a direct check, the derivative of either expression for $\Dtet$ with respect
to $K_{31}$ is $2(c_1c_3+c_2c_4-K_{31}-K_{12}K_{23})$. Cyclic relabelling gives
the other two derivatives, and setting all three $K$'s to zero gives
$1-\sum_{a=1}^4c_a^2-4c_1c_2c_3c_4$. Each $K_{ab}$ belongs to a pair of opposite edges of the tetrahedron ($K_{12}$ to $jl$ and
$km$), and its coefficient pairs the two faces through one of these edges with the two faces through
the other, which makes the symmetry of $\Dtet$ under relabelling visible.

\leannote{route}{\leandecl{prop_Dacal_poly} clears denominators and expands the polynomial. \leandecl{tetrahedronDiscriminant_eq_overlap_mul_fourPointInvariant} is a cleared identity at one vertex for all Albert quadruples. Compared form: \leandecl{AlbertChallenge.tetrahedron_trace_identity}.}
\begin{proposition}[The tetrahedron statistic is the invariant]\label{prop:Dacal}
For every choice of base $j$ and order $k,l,m$,
\[
\Dtet\cdot o_{AB}\,o_{AC}\,o_{AD}\,o_{BC}\,o_{BD}\,o_{CD}=\Acal ,
\]
as an identity of rational functions in the thirteen traces regarded as independent variables
with positive transition probabilities. In particular $\Dtet$ does not depend on the base or
the order.
\end{proposition}

\begin{proof}
In each term of $-\tfrac14\Phi$ at the doubled arguments, each edge under a square
root occurs twice or not at all. Thus the six overlaps clear the denominators.
For instance the square of $c_1$ contributes $-R_{jkl}^2o_{jm}o_{km}o_{lm}$, since the
three overlaps on the face $jkl$ cancel. The same count for all face and edge weights in
Appendix~\ref{app:A:Acal} identifies
$\prod_{i<j}o_{ij}\,\Dtet$ with the symmetric polynomial \eqref{eq:A:Acal52}
without imposing a relation on the traces.

For atoms in the normal form \eqref{eq:fp:normal} with no coincident or orthogonal pair,
take $j=A$ and $(k,l,m)=(B,C,D)$. Equation~\eqref{eq:fp:traceids} gives the unit octonions
\[
 h_1=g_1/\sqrt{o_{BC}},\qquad h_2=g_3/\sqrt{o_{CD}},\qquad
 h_3=\bar g_2/\sqrt{o_{BD}}.
\]
Their imaginary parts $v_a$ have Gram matrix $M=TG'T$ by the signed congruence
in Appendix~\ref{app:A:Acal}, where $G'$ is the matrix $G$ of \eqref{eq:fp:Acal} in the order $(1,3,2)$ and
$T=\operatorname{diag}(1/\sqrt{o_{BC}},1/\sqrt{o_{CD}},-1/\sqrt{o_{BD}})$, whose last entry is negative
because of the conjugate in $h_3$. Thus $M\succeq0$. The proof of
Lemma~\ref{lem:A:Aform}(c) gives $4\Acal=o_{AB}o_{AC}o_{AD}|[g_1,g_3,g_2]|^2$.
Dividing by all six overlaps and using trilinearity gives
\[
 \Dtet=\tfrac14 |[h_1,h_2,h_3]|^2 .
\]
The conjugation on the third octonion changes only the sign of the associator.
To compare with the operator calculation, $h_a=c_a+v_a$ and
$c_4=\operatorname{Re}((h_1h_2)h_3)$ by \eqref{eq:fp:traceids}. As
$v_av_b+v_bv_a=-2M_{ab}$, the constant and quadratic terms again give $S$.
Now $c_4-S=\operatorname{Re}\Gamma$ and $|\Gamma|^2=\det M$ by
Lemma~\ref{lem:A:clifford}(d), so $\Dtet=|\operatorname{Im}\Gamma|^2$.
\end{proof}

By the proof of Proposition~\ref{prop:Dacal}, the tetrahedron identity holds for four atoms of $\J$,
no two of which coincide or are orthogonal, exactly when the three imaginary parts $v_1,v_2,v_3$ of $h_1,h_2,h_3$ lie in
an associative $3$-plane, the imaginary part of a quaternion subalgebra of $\Oct$ (for linearly independent
$v_a$ this is Harvey and Lawson~\cite[Cor.~IV.1.7, p.~114]{HarveyLawson1982}; dependent $v_a$ lie in
such a subalgebra by Artin's theorem).

\leannote{stronger}{\leandecl{LengthSeven.Uniform.noideal_algebraic}, \leandecl{LengthSeven.Uniform.noideal_hilbert}, \leandecl{LengthSeven.Uniform.noideal_rightQuaternionic}, from every state; also \leandecl{FiveTest.cor_fp_noideal}. Lean argues as in Theorem~\ref{thm:bridgeJ}.}
\begin{corollary}[No sequential projective representation]\label{cor:fp:noideal}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$. No sequential
projective representation reproduces all word probabilities of the four tests from $e/3$.
\end{corollary}

\begin{proof}
If $\Acal>0$, no two atoms coincide or are orthogonal (Theorem~\ref{thm:fourpoint}), so all
$o_{ij}\in(0,1)$. In a reproducing representation Lemma~\ref{lem:fp:access} supplies the
hypotheses of Theorem~\ref{thm:tetra}, with $P_j\ne0$ on $\mathcal K$ because
$\|P_j\Omega\|^2=\Pr(j)=\frac13$. So $\Dtet=0$, against $\Dtet=\Acal/\prod o_{ij}>0$
(Proposition~\ref{prop:Dacal}).
\end{proof}

\leannote{formal}{$\Acal=0$: \leandecl{fourPoint_zero_c6_representation}, with fixed rank-two projections; with only the space $\C^6$ recorded, \leandecl{AlbertChallenge.zero_invariant_model}.}
From a state assigning probability zero to the base test, the corner $P_j\mathcal K$
can be zero, and Theorem~\ref{thm:tetra} then says nothing. But a match from
\emph{any} state forces the atoms to generate a proper unital subalgebra
(Theorem~\ref{thm:bridgeJ}), so $\Acal=0$ by Theorem~\ref{thm:fourpoint}(i),(iii).
Thus $\Dtet=\Acal/\prod o_{ij}=0$ when the six overlaps are positive
(Proposition~\ref{prop:Dacal}). If $\Acal=0$, the atoms lie in a quaternionic subalgebra and the
standard embedding $\iota_{\Ha}\colon\HH\to H_6(\C)$ gives a representation on $\C^6$ with rank-two
projections.

The same computation, run in an arbitrary associative algebra at one quadruple with $\Acal>0$,
gives Albert's theorem.

\leannote{route}{\leandecl{albertJordanHom_eq_zero}: the development applies the algebraic tetrahedron identity at the same four atoms, which gives $\eta(E_{11})=0$, and then passes to $\eta=0$ through the other two diagonal atoms. Compared form: \leandecl{AlbertChallenge.albert_jordan_hom_eq_zero}.}
\begin{corollary}[Albert's theorem]\label{thm:tet:albert}
Let $A$ be an associative real algebra, not necessarily unital, and $\eta:\J\to A$ a real-linear
map with $\eta(x\jp y)=\frac12\bigl(\eta(x)\eta(y)+\eta(y)\eta(x)\bigr)$ for all $x,y\in\J$. Then
$\eta=0$. In particular $\J$ is not special.
\end{corollary}

That $\J$ is not special is Albert's theorem. Albert~\cite[\S6, Thm.~5, pp.~70--73]{Albert1934}
excluded realizations of $\J$ by the symmetrized product in a finite-dimensional real full matrix
algebra, and Albert~\cite[pp.~372--374]{Albert1950} excluded realizations in an arbitrary
associative algebra over a field of characteristic other than two. The proof below runs the
tetrahedron argument at one quadruple.

\begin{proof}
\emph{Corner relations.} For $x,y,z\in\J$ write $X=\eta(x)$, $Y=\eta(y)$, $Z=\eta(z)$. Then
\[
\eta(U_xy)=\eta\bigl(2x\jp(x\jp y)-(x\jp x)\jp y\bigr)
=\tfrac12\bigl(X^2Y+2XYX+YX^2\bigr)-\tfrac12\bigl(X^2Y+YX^2\bigr)=XYX .
\]
Since $\eta((x\jp y)\jp z)=\frac14(XYZ+YXZ+ZXY+ZYX)$, the Jordan triple product
$\{xyz\}=(x\jp y)\jp z+(z\jp y)\jp x-(x\jp z)\jp y$ of \eqref{eq:fp:Q} satisfies
$\eta(\{xyz\})=\frac12(XYZ+ZYX)$. For atoms $p_a$ put $X_a=\eta(p_a)$; then
$X_a^2=\eta(p_a\jp p_a)=X_a$. By \eqref{eq:set:pure} and the definitions of the traces,
$U_{p_a}p_b=o_{ab}\,p_a$, $U_{p_a}(p_b\jp p_c)=R_{abc}\,p_a$ and
$U_{p_a}\{p_bp_cp_d\}=Q_{a;bcd}\,p_a$. Applying $\eta$ gives (R1)--(R3) of
Lemma~\ref{lem:fp:access} for the idempotents $X_a$ of $A$, with the traces of the atoms.

\emph{The rational quadruple.} Let $s_a=v_av_a^\dagger$ with
\[
v_A=(1,0,0),\quad v_B=\tfrac1{\sqrt2}(1,1,0),\quad v_C=\tfrac1{\sqrt3}(1,i,1),\quad
v_D=\tfrac1{\sqrt3}(1,j,\ell).
\]
The entries of each $v_a$ lie in an associative subalgebra of $\Oct$, so each $s_a$ is an atom
(Appendix~\ref{app:A:points}). The vectors have the shape \eqref{eq:fp:normal} with
$B_0=B_1=1/\sqrt2$, $C_0=C_2=C_3=D_0=1/\sqrt3$, $C_1=0$, $X=j/\sqrt3$ and $Y=\ell/\sqrt3$, so
$x_2=y_4=1/\sqrt3$. Lemma~\ref{lem:A:Aform}(a) gives $o_{AB}=\frac12$ and $o_{ab}=\frac13$ for the
other five pairs (for instance $g_3=\frac13(1-ij+\ell)$ gives $o_{CD}=\frac13$), so
$\prod o_{ij}=\frac1{486}$, and
Lemma~\ref{lem:A:Aform}(c) gives
\[
\Acal=B_0^2B_1^4\,C_0^2C_2^2C_3^2\,D_0^2\,x_2^2y_4^2=\tfrac1{5832}.
\]
By Proposition~\ref{prop:Dacal}, at the base $A$ with the order $B,C,D$,
$\Dtet=\Acal/\prod o_{ij}=\frac1{12}$.

Applying the algebraic form of Theorem~\ref{thm:tetra} to the idempotents $\eta(s_a)$ gives
$\Dtet\,\eta(s_A)=0$. Since $\Dtet=1/12$, $\eta(s_A)=0$.

\emph{Simplicity.} The kernel $I$ of $\eta$ is an ideal of $\J$, since $\eta(x)=0$ implies
$\eta(x\jp y)=0$, and it contains $s_A$. The following argument shows $I=\J$, which is the simplicity
of $\J$ in the form needed here. The real unit vectors $w_1=\frac1{\sqrt3}(1,1,1)$,
$w_2=\frac1{\sqrt2}(1,-1,0)$ and $w_3=\frac1{\sqrt6}(1,1,-2)$ are orthonormal, so
$f_k=w_kw_k^\dagger$ are orthogonal atoms with $f_1+f_2+f_3=e$, and
$\ip{f_k}{s_A}=\frac13,\frac12,\frac16$. By \eqref{eq:set:pure},
$U_{f_k}s_A=\ip{f_k}{s_A}f_k$, and $U_xy=2x\jp(x\jp y)-(x\jp x)\jp y$ lies in $I$ for $y\in I$;
so $f_k\in I$, hence $e\in I$ and $I=\J$. Thus $\eta=0$. If $\J$ were special, its embedding into
some $A$ with the symmetrized product would be a nonzero map of this kind.
\end{proof}

An argument of the same form appears in Wolf's study of totally geodesic families of pairwise isoclinic
subspaces~\cite[Prop.~1, Lemma~7, Thm.~2]{Wolf1963elliptic}. When the projective lines of such a
family have real dimension four, the family supplies three anticommuting unitaries satisfying the
Hurwitz equations, and its closure under the Lie triple product forces $A_1A_2A_3=\pm1$
(pp.~454--455). The Hurwitz equations alone do not force this, since the sum of the two irreducible
Clifford modules with opposite volume elements satisfies them with $A_1A_2A_3$ not scalar. The same
argument rules out lines of dimension greater than four, which excludes the Cayley plane.
Wolf assumes a whole totally geodesic family in a finite-dimensional Grassmannian over an
associative field; here the input is four points in an arbitrary representation, the
parameters $o_{ab}$ vary, $M$ may be degenerate, and the failure is measured by $\Acal$.
Neither result implies the other.

Glennie's identity, a degree-eight identity satisfied by every special Jordan algebra and not by
$\J$~\cite[\S2, Eq.~(9), p.~57]{Glennie1966}, sees the same quantity. Over a field of
characteristic zero every Jordan $s$-identity in three variables is a consequence of it
(Sverchkov~\cite[Thm.~4, p.~120 in Russian, PDF p.~26 in arXiv v1]{Sverchkov2011}). Take it in Shestakov's form,
as recorded by McCrimmon~\cite[\S13, p.~277]{McCrimmonIdentities2004}, and polarize it to a form
of degree two in each of four variables. Evaluated at the four elements $2p_a-e$, this
polarization vanishes exactly when $\Acal=0$; its squared norm is
$9\cdot2^{21}N(p_A+p_B+p_C)\,\Acal$ in the normalization of version~2~\cite[Thm.~F.6]{MacGregorSeq2026v2}, where
the polarization is defined and the identity proved. So the tetrahedron identity, Glennie's
identity and, through the proof above, Albert's theorem all detect the four-point invariant.

 \section{The minimum separating word length}\label{sec:cer}

For four atoms with $\Acal>0$, no projective model matches every word. From $e/3$ the
first length at which all models can be excluded is seven. The two bounds use different
features of the word probabilities. Through six presses, once the overlaps and shape
invariants are fixed, each probability is affine in the remaining three traces.
A suitable mixture can therefore match them all. At length seven, conditioning on
an initial ``yes'' leaves six presses from a pure state, enough to fix inner products
that no family of Hilbert-space vectors can have.

Throughout, a model is a sequential projective representation
(class~(I) of Definition~\ref{def:idealmodel}). Words are chronological, with
$i$ for ``yes'' and $\bar\imath$ for ``no'' on test $i$. One letter records one press.
A word is \emph{reduced} if no two consecutive letters belong to the same test. An
immediately repeated test confirms its preceding outcome, since $Q_a^2=Q_a$ and $P_i(1-P_i)=0$. Thus every
word has the probability of a reduced word or zero.

For four atoms with $\Acal>0$, let the \emph{minimum separating word length} $L_{\min}$ be the least $L$
such that no sequential projective representation reproduces the \emph{octonionic} probabilities, those computed in $\J$, from
$e/3$ of all words of length at most $L$.

\leannote{route}{\leandecl{AlbertChallenge.seven_steps_exclude}, \leandecl{AlbertChallenge.Bridge.least_separating_length_all_universes}, \leandecl{Ends.uniformSevenMargin_physical_minima}, \leandecl{Ends.uniformSevenMargin_physical_witness}. Part (b): \leandecl{AlbertChallenge.positive_seven_step_margin}. Lemmas~\ref{lem:cer:reduce}--\ref{lem:cer:negative} are formalized as described in Appendix~\ref{app:lean-plan}.}
\begin{theorem}[Words of length seven suffice for every generating quadruple]\label{thm:cer:uniform}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item No sequential projective representation, over $\R$, $\C$ or $\Ha$, of any dimension, with
projections of any rank and any state, reproduces from $e/3$ the probability of every word of length
at most seven that begins with ``yes'' on $A$; none reproduces from $p_A$ the probability of every
word of length at most six. With Proposition~\ref{prop:cer:universalsix}, $L_{\min}=7$.
\item There is $\delta>0$, depending on the quadruple, such that every sequential projective
representation differs from the octonionic table from $e/3$ by at least $\delta$ on some word of
length at most seven that begins with ``yes'' on $A$.
\end{enumerate}
\end{theorem}

Section~\ref{sec:cer:horizon} proves the exclusion. Through six presses a mixture of
two quadruples of atoms of $\HH$ reproduces every word from $e/3$. The two quadruples differ only in the fourth
atom, both have the transition probabilities and shape invariants of $p_A,\dots,p_D$,
and their mixture restores the remaining three traces (Appendix~\ref{app:cert}). The standard embedding
$\iota_{\Ha}\colon\HH\to H_6(\C)$ makes each atom a projection of rank two on $\C^6$.

\leannote{formal}{\leandecl{MatchingModels.prop_cer_universalsix_witness}, \leandecl{MatchingModels.prop_cer_universalsix_c12}, \leandecl{AlbertChallenge.Bridge.least_separating_length_all_universes}.}
\begin{proposition}[Models for words of length six, for every generating quadruple]\label{prop:cer:universalsix}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$. There are atoms $p_i^+$ and $p_i^-$
($i=A,\dots,D$) of $\HH$ and $\lambda\in(0,1)$ such that the projections
$\iota_{\Ha}(p_i^+)\oplus\iota_{\Ha}(p_i^-)$ on $\C^{12}$ with the density matrix
$\lambda I_6/6\oplus(1-\lambda)I_6/6$, a mixture of two quaternionic quadruples, form a sequential
projective representation that reproduces from $e/3$ every word of length at most six.
Consequently, with Theorem~\ref{thm:cer:uniform}, $L_{\min}=7$ for every generating quadruple, and
no linear equality valid in every sequential projective representation and supported on words of
length at most six is violated by its table from $e/3$.
\end{proposition}

\begin{proof}
Proposition~\ref{prop:cer:quatpair} gives two quadruples $p^\pm=(p_A^\pm,\dots,p_D^\pm)$ of atoms of
the standard $\HH\subset\J$ with the transition probabilities and shape invariants of
$p_A,\dots,p_D$, and $\lambda\in(0,1)$ with $t=\lambda t^++(1-\lambda)t^-$, where $t$ and $t^\pm$
are the triples of double-pair traces. The projections and density matrix of the statement have the
table $\lambda\Pr^+_{e/3}+(1-\lambda)\Pr^-_{e/3}$ on all words, and on words of length at most six
this is the octonionic table, because for all quadruples with these transition probabilities and shape
invariants the probability of such a word is one affine function of $t$ (Appendix~\ref{app:cert:universalsix}). So $L_{\min}\ge7$, and $L_{\min}=7$ by
Theorem~\ref{thm:cer:uniform}. The representation satisfies every linear equality valid in all
sequential projective representations, which gives the last assertion.
\end{proof}

Through six presses no term of the expansion of a word probability contains two trace factors
that both involve all four atoms, since such factors occupy at least $4+4-1=7$ positions
(Appendix~\ref{app:cert:universalsix}). At length seven a ``yes'' at the fourth press can leave two
factors that each contain all four atoms, on presses $1$ to $4$ and on presses $4$ to $7$ \ \tikz[baseline=-0.55ex,x=0.72em,y=1ex,line width=0.45pt]{%
\foreach \k in {1,2,3,5,6,7} \draw (\k,0) circle (0.13em);
\fill (4,0) circle (0.23em);
\draw (1,0.9)--(1,1.4)--(4,1.4)--(4,0.9);
\draw (4,-0.9)--(4,-1.4)--(7,-1.4)--(7,-0.9);}\,.

Consider the round trip
$u^{\rm rt}=(A,\bar C,\bar B,D,\bar B,\bar C,A)$, whose outward half is
$u=(A,\bar C,\bar B,D)$. In $\J$ and in each quaternionic block of the model on
$\C^{12}$, a ``yes'' on an atom leaves a multiple of it. Hence with
$c=3\Pr_{e/3}(u)$ the effects of $u$ and $u^{\rm rt}$ are $c\,p_A$ and $c^2p_A$,
as in the proof of Lemma~\ref{lem:purity}. Thus
$\Pr_{e/3}(u^{\rm rt})=3\Pr_{e/3}(u)^2$ in each case.

In $c=\ip{p_A}{U_{e-p_C}U_{e-p_B}p_D}$ expand both ``no'' updates by
$U_{e-p}=\id-2L_p+U_p$. Choosing $-2L_p$ twice gives
$4\ip{p_A\jp p_C}{p_B\jp p_D}=4t_2$. Every other choice either omits an atom
or splits the expression at $U_p x=\ip px\,p$, so its value depends only on the
$o$ and $R$ shared by the two blocks. Hence the only part of
$3\Pr_{e/3}(u)$ that can differ between blocks is $4t_2$.

This is the round trip of Section~\ref{sec:intro:box}, with $r=\Pr_{e/3}(u)$. So the
probability of $u^{\rm rt}$ in the mixture of Proposition~\ref{prop:cer:universalsix} minus its
octonionic value is $\tfrac{16}{3}\operatorname{Var}(t_2)$, where the variance is taken over the two blocks
with weights $\lambda$ and $1-\lambda$. This difference is positive exactly when the two blocks have
different values of $t_2$. At least one of the three double-pair traces differs between the two
blocks (Appendix~\ref{app:cert:universalsix}); if it is $\ip{p_A\jp p_x}{p_y\jp p_z}$ with
$\{x,y,z\}=\{B,C,D\}$, the same computation shows that the round trip
$(A,\bar x,\bar y,z,\bar y,\bar x,A)$ separates the mixture from the octonionic table.

The word on which the coin fails need not expose a different model. For any one
sequence of seven tests, a sequential projective representation on $\C^{12}$ reproduces from $e/3$ every word of length at most six and
every pattern of answers on that sequence (version~2~\cite[Prop.~6.13(a)]{MacGregorSeq2026v2},
proved below in Appendix~\ref{app:cert:universalsix}).

Conditioning on a first ``yes'' carries Theorem~\ref{thm:cer:uniform}(a) over to every
initial state (Corollary~\ref{cor:cer:everystate}), provided the first outcome may be a
``yes'' on any of the four tests. One cannot prescribe a first ``yes'' on $A$, since a state may give $p_A$ weight zero.

\leannote{formal}{\leandecl{BlockB.cor_cer_everystate}, \leandecl{BlockB.everystate_lengthSeven_algebraic} and its Hilbert and quaternionic versions; compared form: \leandecl{AlbertChallenge.seven_steps_every_state}.}
\begin{corollary}[Words of length seven from every state]\label{cor:cer:everystate}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$, and let $\rho$ be any state of $\J$. No sequential projective representation, over $\R$, $\C$ or $\Ha$, of any dimension,
with projections of any rank and any state, reproduces from $\rho$ the probability of every word of
length at most seven whose first outcome is ``yes''. For $\rho=e/3$ the length seven cannot be
replaced by six.
\end{corollary}

\begin{proof}
Let $y=p_A+p_B+p_C+p_D$. If $y$ were not invertible, an atom $r$ with $\ip ry=0$
would have $\ip r{p_i}=0$ for each $i$, so every $p_i$ would lie in $\J_0(r)$
(Lemma~\ref{lem:set:support}) and the atoms would generate a subalgebra of the proper subalgebra
$\R r\oplus\J_0(r)$, against Theorem~\ref{thm:fourpoint}(iii). So $y$ is invertible and positive,
$\ip\rho y>0$, and $a=\ip\rho{p_j}>0$ for some $j$. Suppose a representation with state $\varphi$ reproduces the
words. Then $\varphi(P_j)=a$, and $\varphi_j(X)=a^{-1}\varphi(P_jXP_j)$ is again a state. For a word
$v$ of length at most six, $E_{(j,v)}=P_jE_vP_j$, and in $\J$ the ``yes'' on $j$ leaves
$U_{p_j}\rho=a\,p_j$; hence $\varphi_j(E_v)=a^{-1}\Pr_\rho(j,v)=\Pr_{p_j}(v)$. So the same projections
with the state $\varphi_j$ reproduce from $p_j$ every word of length at most six, which
Theorem~\ref{thm:cer:uniform}(a), with the labels exchanged so that $j$ plays the part of $A$,
forbids. The last sentence is Proposition~\ref{prop:cer:universalsix}.
\end{proof}

\subsection{Words of length seven suffice and length six does not}\label{sec:cer:horizon}

The tetrahedron argument of Theorem~\ref{thm:tetra} uses (R2) as an operator identity.
After a first ``yes'', the argument below obtains (R2$_t$) from the remaining
six presses only for histories of length at most one. This suffices with the
other short relations to determine the inner products of history vectors
for all-``yes'' words of length at most four (Lemmas~\ref{lem:cer:short}
and~\ref{lem:cer:reduce}). Any space with the same short-history relations gives
the same pairings, even if its symmetric form is indefinite.
Lemmas~\ref{lem:cer:tablemodel} and~\ref{lem:cer:gram28} give such a space,
$\Oct^4$ with the comparison form. In this space three linear combinations of
twenty-eight histories have negative Gram determinant (Lemma~\ref{lem:cer:negative}). The same combinations
of histories in a matching Hilbert space would have that determinant too.
The proof of Theorem~\ref{thm:cer:uniform} at the end of this subsection uses only
the statements of these lemmas.

\paragraph{The conditioned representation.} Suppose a sequential projective representation
reproduces, from $e/3$, the probability of every word of length at most seven that begins with
``yes'' on $A$. Pass to its real cyclic representation (Lemma~\ref{lem:bri:gns}): a real Hilbert
space $\mathcal K$, orthogonal projections on it, written again $P_A,\dots,P_D$, and a unit vector
$\Omega$ with $\Pr(w)=\|P_w\Omega\|^2$. Since $\Pr(A)=\frac13>0$, the vector
$\xi=P_A\Omega/\|P_A\Omega\|$ is a unit vector with $P_A\xi=\xi$, and since
$U_{p_A}(e/3)=\frac13p_A$, \emph{conditioning on ``yes'' to $A$} gives
\begin{equation}\label{eq:cer:H}
\|P_u\xi\|^2=3\Pr\nolimits_{e/3}(A,u)=\Pr\nolimits_{p_A}(u)\qquad\text{for every word $u$ of length at most six.}
\end{equation}
A representation that reproduces from the pure state $p_A$ every word of length at most six gives
\eqref{eq:cer:H} directly, with $\xi=\Omega$: there $\|(1-P_A)\Omega\|^2=1-\Pr(A)=0$. Below,
\emph{hypothesis (H)} means: a real Hilbert space with orthogonal projections $P_A,\dots,P_D$ and a
unit vector $\xi=P_A\xi$ satisfying \eqref{eq:cer:H}. Only this direction of the conditioning is used.

All inner products are real. A \emph{walk} is a finite sequence $w=w_1\cdots w_n$ of the letters
$A,B,C,D$ (tests, without answers or time order), standing for the operator $P_{w_1}\cdots P_{w_n}$, and
\[
L(w)=\ip{\xi}{P_{w_1}\cdots P_{w_n}\xi}.
\]
$L$ is unchanged by reversing $w$ (the $P_i$ are self-adjoint) and by deleting a letter $A$ at
either end ($P_A\xi=\xi$), and $L$ of the empty walk is $1$. For a word $u=(u_1,\dots,u_k)$ of ``yes'' outcomes, in
chronological order, its \emph{history vector} is $[u]=P_{u_k}\cdots P_{u_1}\xi$, with
$[\varnothing]=\xi$, and $u^{\mathrm{rev}}=(u_k,\dots,u_1)$ is the reversed word (the word $\check u$ of
Lemma~\ref{lem:purity} is $u^{\mathrm{rev}}$ without its first letter). Since the
projections are self-adjoint, $\ip{[u]}{[v]}=\ip{\xi}{P_{u_1}\cdots P_{u_k}P_{v_m}\cdots P_{v_1}\xi}$ for
$v=(v_1,\dots,v_m)$: in this product the letters of $u$ stand in chronological order and those of $v$ are
reversed. Then
\begin{equation}\label{eq:cer:walkrule}
\ip{[u]}{[v]}=L(u\,v^{\mathrm{rev}}):
\end{equation}
the word $u$ followed by $v$ reversed, equal neighbours merged ($P_i^2=P_i$). For two histories of length four the product has eight factors before merging. Lemmas~\ref{lem:cer:short} and~\ref{lem:cer:reduce} determine this inner product from the probabilities through six presses in \eqref{eq:cer:H}. A
palindromic walk is a word probability: $L(u\,u^{\mathrm{rev}})=\|[u]\|^2=\|P_u\xi\|^2=\Pr_{p_A}(u)$ for $u$ of length at most six, by \eqref{eq:cer:H}.

\leannote{formal}{\leandecl{LengthSeven.WalkForm.r3_of_prescribed_words} uses the seventeen displayed suffixes. \leandecl{LengthSeven.WalkForm.shortRules_of_table} supplies the three relations.}
\begin{lemma}[Relations at short histories]\label{lem:cer:short}
Assume (H). Let $q$ be one of $A,B,C,D$, let $t$ be a \emph{yes history}, that is, a word of
``yes'' outcomes, and $\zeta=P_qP_t\xi$. Then, with the numbers of Definition~\ref{def:traces},
\begin{align*}
&\text{(R1$_t$)}\quad P_qP_vP_q\,\zeta=o_{qv}\,\zeta\qquad(v\ne q,\ |t|\le3),\\
&\text{(R2$_t$)}\quad P_q(P_vP_w+P_wP_v)P_q\,\zeta=2R_{qvw}\,\zeta\qquad(v,w,q\text{ distinct},\ |t|\le1),\\
&\text{(R3$_0$)}\quad P_A(P_xP_yP_z+P_zP_yP_x)P_A\,\xi=2\omega_y\,\xi\qquad((x,y,z)\text{ an ordering of }B,C,D),
\end{align*}
where $\omega_B=\omega_1$, $\omega_C=\omega_2$, $\omega_D=\omega_3$ (the index is the middle letter).
In the probabilities from $p_A$, the words used are $(t,q,v,q)$, $(t,q,v)$, $(t,q)$ for (R1$_t$);
$(t,q,w,q)$, $(t,q,\bar v,w,\bar v,q)$, $(t,q,v,w,v,q)$, $(t,q,w)$, $(t,q,\bar v,w)$, $(t,q,v,w)$,
$(t,q)$ for (R2$_t$); and $(v,\check v,A)$, $(v)$ and the empty word for (R3$_0$), with $v$ one of
seventeen words of length at most three. All have length at most six; from $e/3$ they are the
same words after a leading ``yes'' on $A$, of length at most seven.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:fp:access} obtains each corner relation by adding purity
identities with signed coefficients. Here they need hold only on
$\zeta=P_qP_t\xi$. For a suffix $u$, Lemma~\ref{lem:purity} gives
$P_q E_u\zeta=\ip{p_q}{\theta(u)}\zeta$ as soon as the three probabilities
for $(t,q,u,\check u,q)$, $(t,q,u)$ and $(t,q)$ match. Their combination
in \eqref{eq:bri:purity} is the squared norm of the difference. For $|u|=k\ge1$ this costs at most
$|t|+2k+1$ letters, since $\check u$ omits the last letter before reversing.

For (R1$_t$) the sole suffix $v$ allows $|t|\le3$. For (R2$_t$) use $w$,
$(v,w)$ and $(\bar v,w)$ with signs $+,+,-$. The three applications share
$(t,q)$, leaving the seven words of the statement, with $|t|+5\le6$.
Exchanging $v,w$ gives the other choice.

For (R3$_0$), $D_i$ prefixes a ``yes'' on $i$ minus a ``no'' on $i$ to a
formal word. Twice the combination in Lemma~\ref{lem:fp:access} has coefficients
$\pm1$ on seventeen suffixes, nine from $(1+D_z)(1+D_x)y$ and eight from
$(D_xD_y-D_yD_x)z$.
\[
\begin{gathered}
 y;\quad zy,\bar zy,\ xy,\bar xy;\\
 xyz,\bar xyz,x\bar yz,\bar x\bar yz;\quad
 zxy,\bar zxy,z\bar xy,\bar z\bar xy;\quad
 yxz,\bar yxz,y\bar xz,\bar y\bar xz .
\end{gathered}
\]
Here $q=A$ and $t$ is empty. A leading $A$ fixes $\xi$ and prepares $p_A$
with certainty from $p_A$. Removing it leaves $(v,\check v,A)$, $(v)$ and the
empty word, all of length at most six. Halving the signed sum gives
$2Q_{A;xyz}=2\omega_y$ by~\eqref{eq:fp:Q}.
\end{proof}

\paragraph{Twenty-eight history vectors.} The proof uses the vectors $[w]$ for
the words in the following list $\mathcal W_{28}$, written without commas.
\begin{equation}\label{eq:cer:W28}
\begin{array}{ll}
\text{ending in }A: & \varnothing,\ CBA,\ DCA,\ BDA,\ DCBA,\ CDBA,\ DBCA;\\
\text{ending in }B: & B,\ CB,\ DB,\ CDAB,\ DCB,\ CDB,\ BDCB;\\
\text{ending in }C: & C,\ DC,\ BC,\ DBAC,\ BDC,\ DBC,\ CBDC;\\
\text{ending in }D: & D,\ BD,\ CD,\ BCAD,\ CBD,\ BCD,\ DCBD.
\end{array}
\end{equation}
The last two rows are cyclic relabellings of the second. The corresponding vectors
in $\Oct^4$ form a basis of a product of four hyperplanes (Lemma~\ref{lem:cer:negative}).
Until then only the length bound four matters.

\paragraph{Walk spaces.} The calculation uses the relations of
Lemma~\ref{lem:cer:short} without positivity. A \emph{walk space} is a
real vector space $\mathcal Y$ with a symmetric bilinear form $b$, linear maps $P_A,\dots,P_D$ with
$P_i^2=P_i$ and $b(P_iu,v)=b(u,P_iv)$, and a vector $\xi=P_A\xi$ with $b(\xi,\xi)=1$. Walks, yes histories,
$[t]=P_{t_r}\cdots P_{t_1}\xi$ and $L(w)=b(\xi,P_{w_1}\cdots P_{w_n}\xi)$ are defined as for (H).
As there, $L$ is unchanged by reversal, by merging equal neighbours and by deleting a letter $A$ at
either end, and $b([u],[v])=L(u\,v^{\mathrm{rev}})$. A walk is \emph{trimmed} if it has no equal
neighbours and neither begins nor ends with $A$; a \emph{factor} of a walk is a string of consecutive letters.

In a walk $\alpha\,f\,\beta$, use the right side $\beta$ read backwards as the
history $t$. Whenever the corresponding relation of Lemma~\ref{lem:cer:short} holds
on this history, (R1$_t$) for $v\ne q$ or (R2$_t$) for distinct $q,v,w$ gives
\begin{equation}\label{eq:cer:steps}
L(\alpha\,qvq\,\beta)=o_{qv}\,L(\alpha\,q\,\beta),\qquad
L(\alpha\,qvwq\,\beta)=2R_{qvw}\,L(\alpha\,q\,\beta)-L(\alpha\,qwvq\,\beta).
\end{equation}
Reversing the walk lets the left side $\alpha$, read forwards, serve as history instead.
For distinct $x,y,z\in\{B,C,D\}$, (R3$_0$) gives, when $\alpha$ is empty or ends in $A$,
\begin{equation}\label{eq:cer:R3step}
L(\alpha\,xyz)=2\omega_y\,L(\alpha)-L(\alpha\,zyx).
\end{equation}

\leannote{formal}{\leandecl{ShortHistoryRelations.walkValue}, \leandecl{ShortHistoryRelations.historyGram}, using only the three short-history relations on a symmetric walk form.}
\begin{lemma}[Reduction of walks]\label{lem:cer:reduce}
Fix thirteen real numbers $o_{ij}=o_{ji}$, $R_{ijk}$ ($i,j,k$ distinct letters, $R_{ijk}$ symmetric
in its indices) and $\omega_B,\omega_C,\omega_D$. Let a walk space satisfy
the vector identities (R1$_t$) for $|t|\le2$, (R2$_t$) for $|t|\le1$ and (R3$_0$) of
Lemma~\ref{lem:cer:short}, for all yes histories $t$ in the letters $A,B,C,D$, with these thirteen
numbers in place of the traces.
Then for every walk $w$ of length at most eight there is a polynomial $\Upsilon(w)$ with integer
coefficients in the thirteen numbers, depending only on $w$ and not on the walk space, with
$L(w)=\Upsilon(w)$. In particular $b([u],[v])=\Upsilon(u\,v^{\mathrm{rev}})$ for all yes
histories $u,v$ of length at most four.
\end{lemma}

\begin{proof}
Induct on the length $n\le8$ of a trimmed walk $w$, starting with
$L(\varnothing)=1$. A backtrack $qvq$ shortens the walk. Each reversal gives
a shorter term minus the value of the new walk. The aim is to reach a backtrack
or the reverse of $w$ itself.

Since $P_A\xi=\xi$, look for factors in $s=AwA$, with the two understood
letters at places $0$ and $n+1$. Count only letters of $w$ on either side of
a factor, so a factor touching an understood $A$ has an empty side there.
With the shorter side as history, \eqref{eq:cer:steps} and \eqref{eq:cer:R3step} allow three moves.
\begin{itemize}[leftmargin=2.2em,itemsep=1pt]
\item[(c)] collapse $qvq$ to $q$ with multiplier $o_{qv}$ if one side has length at most two,
\item[(e)] reverse $qvwq$ to $qwvq$ if one side has length at most one,
\item[(t)] reverse $xyz$ at an end if it meets $A$ inside $w$ or is all of $w$.
\end{itemize}
In (e) and (t) the shorter terms carry the factors $2R_{qvw}$ and $2\omega_y$.
If the new walk is the reverse of $w$, the left side becomes $2L(w)$, so
cancelling the factor two keeps all coefficients integral.

\emph{Backtracks.} Move (c) always applies to $qvq$. If neither side is empty,
their lengths sum to $n-3\le5$, so one has length at most two.
Hence suppose there is no backtrack. Every three successive letters of $s$
are distinct. In a factor $abcd$, call the place of $d$ \emph{closing} if
$d=a$ (a \emph{triangle} $abca$), and \emph{open} if all four letters differ.
In $s=AxyAzxA$ the places $3$ and $6$ close ($AxyA$ and $AzxA$), and $4$ and $5$
are open. Either triangle here has an empty side, even though the walk $xyAzx$
has five letters.

\emph{Triangles.} For a triangle with neither side empty, their lengths sum
to $n-4\le4$. Thus (e) applies except for the \emph{middle} triangle of an
eight-letter walk, with two letters on either side.

\emph{Two rules.} (1) If two consecutive places are closing, $s$ has a factor $qvwqv$. Reversing its
first triangle gives $qwvqv$, with the factor $vqv$, and reversing its second, $vwqv$, gives $qvqwv$,
with the factor $qvq$. One of the two is not the middle triangle, and (e) applied to it expresses
$L(w)$ through a shorter walk and a walk that (c) shortens. (2) If the places $n-1$, $n$, $n+1$ are open,
$s$ ends in $zAxyzA$ with $x,y,z$ the three letters other than $A$, since each open place completes
the four letters. Then (t) applies at the right end and produces a walk that ends in $zAzyxA$, which
(c) shortens. The same holds at the left end, for the places $3$, $4$, $5$.

\emph{The walks that remain.} A one-letter walk shortens by (c) in $AxA$.
For $n\ge2$ start $s$ with $Axy$ up to renaming. At each place $3,\dots,n+1$,
either repeat the letter three places back (closing) or use the unique letter
missing from the last three (open). Discard consecutive closings and three open
places at either end by the two rules. Keeping only strings ending in $A$ gives
the following list up to reversal and renaming of $B,C,D$, with the closing
places beneath each walk.
\[
\setlength{\arraycolsep}{3.5pt}
\begin{array}{@{}ccccccccc@{}}
xy & xyz & xyzx & xyAzx & xyAzyx & xyAzyxz & xyAzxyz & xyzAyxzy & xyAzxAyz\\
3 & \varnothing & 4 & 3,6 & 3,5 & 3,5,7 & 3,7 & 5,8 & 3,6,9
\end{array}
\]
For $xy$, $xyz$, $xyzx$ and $xyAzyx$, reverse $AxyA$, $xyz$, $xyzx$ and $yAzy$,
respectively. The last reversal uses the one-letter side $x$. Each gives the reversed
walk, so
\[
 \begin{gathered}
 L(xy)=R_{Axy},\qquad L(xyz)=\omega_y,\qquad L(xyzx)=R_{xyz}\,o_{Ax},\\
 L(xyAzyx)=R_{Ayz}L(xyx)=o_{Ax}o_{xy}R_{Ayz}.
 \end{gathered}
\]
For the five remaining walks, apply (e) to the triangle indicated on the right.
\begin{align*}
L(xyAzx)&=2R_{Axz}L(xy)-L(xyAxz) &&(AzxA),\\
L(xyAzyxz)&=2R_{Ayz}L(xyxz)-L(xyzAyxz) &&(yAzy),\\
L(xyAzxyz)&=2R_{xyz}L(xyAz)-L(xyAzyxz) &&(zxyz),\\
L(xyzAyxzy)&=2R_{Ayz}L(xyxzy)-L(xyAzyxzy) &&(yzAy),\\
L(xyAzxAyz)&=2R_{Ayz}L(xyAzx)-L(xyAzxAzy) &&(AyzA).
\end{align*}
In rows two and four the shorter side is $x$, elsewhere empty. The last terms
in rows one, four and five have consecutive closings, and that in row two ends
with three open places. The two rules apply. Row three uses row two. All other
terms are shorter.
\end{proof}

Under (H), $\mathcal K$ satisfies the short-history relations by
Lemma~\ref{lem:cer:short}. By Lemma~\ref{lem:cer:reduce} any other walk space with those
relations gives the same pairings of histories of length at most four.

\paragraph{Octonion facts.} The comparison form is built from octonions, with the notation of
Appendix~\ref{app:A:oct} and Artin's theorem (F5). Write $\mathsf L_x$ for left multiplication
$y\mapsto xy$ on $\Oct=\R^8$ (not the Jordan multiplication $L_p$). Four standard facts are used, for
$x,y,z\in\Oct$ (Springer and Veldkamp~\cite[Ch.~1]{SpringerVeldkamp2000}), together with
$\operatorname{Re}(xy)=\operatorname{Re}(yx)$, $\operatorname{Re}((xy)z)=\operatorname{Re}(x(yz))$,
$\overline{xy}=\bar y\bar x$ and $|xy|=|x||y|$.
\begin{enumerate}[label=(O\arabic*),leftmargin=2.6em]
\item $\ip{xy}z=\ip y{\bar xz}$, $\bar x(xy)=x(\bar xy)=|x|^2y$ and $x(yz)+y(xz)=(xy+yx)z$. So $\mathsf L_x$ has adjoint
$\mathsf L_{\bar x}$, $\mathsf L_{\bar x}\mathsf L_x=\mathsf L_x\mathsf L_{\bar x}=|x|^2$, and imaginary $u,v$ satisfy
$\mathsf L_u\mathsf L_v+\mathsf L_v\mathsf L_u=-2\ip uv$.
\item $(xy)x=x(yx)=2\operatorname{Re}(xy)\,x-|x|^2\bar y$, and $x(y(xz))=(xyx)z$ (the left Moufang identity).
\item The associator $[x,y,z]$ is orthogonal to $1$, $x$, $y$, $z$ and to every product of two of
$x,y,z$.
\item If $[x,y,z]\ne0$, the reflection of $\Oct$ across the orthogonal complement of $[x,y,z]$ exchanges $(xy)z$ and $x(yz)$,
and $\ip{x(yz)}{[x,y,z]}=-\frac12|[x,y,z]|^2$.
\end{enumerate}
The formula in (O2) holds because $yx=2\operatorname{Re}(yx)-\bar x\bar y$ in the associative subalgebra
generated by $x$ and $y$. For (O3), $\ip{[x,y,z]}1=\operatorname{Re}((xy)z)-\operatorname{Re}(x(yz))=0$. By (O1),
$\ip{(xy)z}{xy}=|xy|^2\operatorname{Re}z=|x|^2\ip{yz}y=\ip{x(yz)}{xy}$, and
$\ip{(xy)z}x=\operatorname{Re}((\bar x(xy))z)=|x|^2\operatorname{Re}(yz)=\ip{x(yz)}x$. Since the associator
is alternating, this gives orthogonality to $y$, $z$, $yz$ and $zx$ as well. Linearizing
$x^2=2\operatorname{Re}(x)x-|x|^2$ shows $xy+yx\in\spn\{1,x,y\}$, which covers $yx$, $zy$ and $xz$. For (O4),
$(xy)z$ and $x(yz)$ have the same norm, so their sum is orthogonal to their difference $[x,y,z]$.

\paragraph{The comparison form.} Fix four atoms with $\Acal>0$. By Theorem~\ref{thm:fourpoint} no
two coincide or are orthogonal, so every $o_{ab}$ lies in $(0,1)$, and by Theorem~\ref{thm:fourpoint}(iv)
the atoms may be taken in the normal form \eqref{eq:fp:normal}, after an automorphism, which changes no
trace and no word probability. For $x\in\{B,C,D\}$ put
\[
m_x=1/o_{Ax}>1,\qquad \mu_x=m_x-1>0,\qquad m=m_Bm_Cm_D,\qquad \mu=\mu_B\mu_C\mu_D,
\]
and $m_A=1$. Rescale the vectors of \eqref{eq:fp:normal} to $w_x=v_x/(v_x)_1$,
so they have first coordinate $1$ and squared norm $m_x$. In their octonionic Gram
matrix the row and column of $A$ consist of ones. The remaining off-diagonal entries
are the pairings $\sum_i\bar w_{x,i}w_{y,i}$ for the three oriented edges
$1=BC$, $2=CD$, $3=DB$ and their conjugates. The edge amplitudes
$g_1,g_2,g_3$ of Lemma~\ref{lem:A:Aform} are ordered $BC,BD,CD$, so following
the triangle uses $g_3$ second and conjugates $g_2$.
\[
\hat h_1=\frac{g_1}{B_0C_0},\qquad \hat h_2=\frac{g_3}{C_0D_0},\qquad \hat h_3=\frac{\bar g_2}{B_0D_0},
\qquad \hat c_a=\operatorname{Re}\hat h_a,\qquad \varepsilon_a=\operatorname{Im}\hat h_a .
\]
Normalizing these entries to unit length gives the octonionic holonomies
$h_a=\hat h_a/|\hat h_a|$ of Section~\ref{sec:fp:tetra}. For example,
$\omega_C=\omega_2=B_0D_0\operatorname{Re}(g_1g_3)$ by \eqref{eq:fp:traceids},
so $\operatorname{Re}(\hat h_1\hat h_2)=\omega_C/(B_0C_0D_0)^2=\omega_C m$.
Rescaling the other identities in the same way gives
\begin{equation}\label{eq:cer:dict}
\begin{gathered}
|\hat h_1|^2=o_{BC}m_Bm_C,\quad |\hat h_2|^2=o_{CD}m_Cm_D,\quad |\hat h_3|^2=o_{BD}m_Dm_B,\\
\hat c_1=R_{ABC}m_Bm_C,\quad \hat c_2=R_{ACD}m_Cm_D,\quad \hat c_3=R_{ADB}m_Dm_B,\\
\operatorname{Re}(\hat h_1\hat h_2)=\omega_C\,m,\quad \operatorname{Re}(\hat h_2\hat h_3)=\omega_D\,m,\quad
\operatorname{Re}(\hat h_3\hat h_1)=\omega_B\,m,\\
\hat c_4:=\operatorname{Re}((\hat h_1\hat h_2)\hat h_3)=R_{BCD}\,m,
\end{gathered}
\end{equation}
with $\omega_B,\omega_C,\omega_D$ as in Lemma~\ref{lem:cer:short}. Put
\[
\mathfrak g=-\tfrac12[\hat h_1,\hat h_2,\hat h_3]\in\operatorname{Im}\Oct,\qquad \hat D=|\mathfrak g|^2 .
\]
Conjugating the third edge reverses the sign, so
$[\hat h_1,\hat h_2,\hat h_3]=-m[g_1,g_3,g_2]$. As $m=(B_0C_0D_0)^{-2}$,
the identity $|[g_1,g_3,g_2]|^2=4m\Acal$ in the proof of
Lemma~\ref{lem:A:Aform}(c) yields
\begin{equation}\label{eq:cer:Dhat}
 \hat D=\tfrac14 m^2 |[g_1,g_3,g_2]|^2=m^3\Acal>0 .
\end{equation}

Two consequences of (O3) and (O4) are used throughout. The associator is alternating and vanishes
when an argument is real, so $[x,y,z]=\pm2\mathfrak g$ whenever $x,y,z$ are $\hat h_1,\hat h_2,\hat h_3$,
or $\varepsilon_1,\varepsilon_2,\varepsilon_3$, in some order.
\begin{enumerate}[label=(P\arabic*),leftmargin=2.6em]
\item $\mathfrak g$ is orthogonal to the subalgebra generated by any two of $\hat h_1,\hat h_2,\hat h_3$.
This subalgebra is associative (F5) and spanned by $1$, the two elements and their product (squares and the
reversed product lie in that span), so (O3) applies. It contains every product, in any bracketing, of
factors $\hat h_a,\bar{\hat h}_a,\varepsilon_a$ in which only two indices $a$ occur. In particular every
product of at most two such factors is orthogonal to $\mathfrak g$.
\item For distinct $a,b,c$, $\ip{\varepsilon_a(\varepsilon_b\varepsilon_c)}{\mathfrak g}=\operatorname{sgn}(abc)\,\hat D$,
where $\operatorname{sgn}(abc)$ is the sign of the permutation $(a,b,c)$ of $(1,2,3)$. This holds
because $[\varepsilon_a,\varepsilon_b,\varepsilon_c]=-2\operatorname{sgn}(abc)\,\mathfrak g$ and (O4) gives
$\ip{\varepsilon_a(\varepsilon_b\varepsilon_c)}{[\varepsilon_a,\varepsilon_b,\varepsilon_c]}=-2\hat D$.
\end{enumerate}
On the face $BCD$, left multiplication around the triangle and its reverse
would give different bracketings on $1$ after conjugation. The reflection
below exchanges them so that (R2$_t$) holds (Lemma~\ref{lem:cer:tablemodel}).
Let $\varsigma(\beta)=\beta-2\hat D^{-1}\ip\beta{\mathfrak g}\,\mathfrak g$ be the reflection of $\Oct$ across
$\mathfrak g^\perp$, called the \emph{twist}. It is self-adjoint, $\varsigma^2=1$, it fixes $1$ and commutes with
conjugation, it fixes every element orthogonal to $\mathfrak g$, and by (O4) it exchanges $(xy)z$ and
$x(yz)$ whenever $x,y,z$ are $\hat h_1,\hat h_2,\hat h_3$ in some order.

Apply this twist on the three edges opposite $A$, before left multiplication in
one direction and after its adjoint in the other. On $\mathcal V=\Oct^4$, with elements $F=(F_A;F_B;F_C;F_D)$, define the \emph{comparison form}
\[
\mathcal Q(F,F')=\sum_{x,y}\ip{F_x}{T_{xy}F'_y},
\]
with the inner product of $\Oct$, where $T_{AA}=T_{Ax}=T_{xA}=1$, $T_{xx}=m_x$ for $x\in\{B,C,D\}$, and
\[
\begin{aligned}
T_{BC}&=\mathsf L_{\hat h_1}\varsigma,\quad &T_{CD}&=\mathsf L_{\hat h_2}\varsigma,\quad &T_{DB}&=\mathsf L_{\hat h_3}\varsigma,\\
T_{CB}&=\varsigma\mathsf L_{\bar{\hat h}_1}, &T_{DC}&=\varsigma\mathsf L_{\bar{\hat h}_2}, &T_{BD}&=\varsigma\mathsf L_{\bar{\hat h}_3}.
\end{aligned}
\]
$\mathcal Q$ is symmetric because $T_{yx}=T_{xy}^*$ by (O1). For a letter $x$ let $P_x$ be the operator
on $\mathcal V$ (written as in (H), since it plays the role of the projection) whose $x$-component is $(P_xF)_x=m_x^{-1}\sum_yT_{xy}F_y$ and whose other components
vanish. Since $T_{xx}=m_x$, $P_x^2=P_x$, and $\mathcal Q(F,P_xF')=m_x^{-1}\sum_{z,y}\ip{F_z}{T_{zx}T_{xy}F'_y}
=\mathcal Q(P_xF,F')$. For a word $w$ put $\hat u(w)=P_{w_k}\cdots P_{w_1}(1;0;0;0)$, the counterpart
of $[w]$. Without the twist the blocks $T_{xy}$ would be the octonionic Gram matrix
of the $w_x$ acting by left multiplication. The definition of $\mathcal Q$ and the facts used below (\eqref{eq:cer:dict},
(O1)--(O4), (P1)--(P2)) are symmetric under the cyclic relabelling $B\to C\to D\to B$, which maps
$(\hat h_1,\hat h_2,\hat h_3;m_B,m_C,m_D)$ to $(\hat h_2,\hat h_3,\hat h_1;m_C,m_D,m_B)$
and fixes $\mathfrak g$. The walk-space axioms allow $\mathcal Q$ to be indefinite,
as Lemma~\ref{lem:cer:negative} will show.

\leannote{route}{\leandecl{native_tablemodel} checks the relations (R2$_t$) on the short histories individually. \leandecl{exists_chart_native_traces_with_ghost} builds the octonionic data for every generating quadruple.}
\begin{lemma}[The comparison form satisfies the relations]\label{lem:cer:tablemodel}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$. Then $(\mathcal V,\mathcal Q,P_A,\dots,P_D,
\hat u(\varnothing))$ is a walk space satisfying the hypothesis of Lemma~\ref{lem:cer:reduce} with the
thirteen traces of the quadruple. Hence $\mathcal Q(\hat u(u),\hat u(v))=\Upsilon(u\,v^{\mathrm{rev}})$ for all
yes histories $u,v$ of length at most four.
\end{lemma}

\begin{proof}
A vector supported at $y$ with component $\beta$ reaches $x$ under $P_x$ with
component $m_x^{-1}T_{xy}\beta$. Thus a loop can be checked by multiplying its
blocks and dividing by $m_x$ for each arrival at $x$. The form and projections
already satisfy the walk-space axioms, with $\hat u(\varnothing)=(1;0;0;0)$ fixed
by $P_A$ and of square norm one.

For $x\ne y$, (O1), $\varsigma^2=1$ and \eqref{eq:cer:dict} give
$T_{xy}T_{yx}=o_{xy}m_xm_yI$. Dividing by $m_xm_y$ proves
$P_xP_yP_x=o_{xy}P_x$ on all of $\mathcal V$.

For (R2$_t$), the $q$-component $\beta$ of $P_q\hat u(t)$ with $|t|\le1$ is a
real multiple of $1$ or of $T_{qr}1$ for a neighbouring vertex $r$.
On a triangle containing $A$, only the edge $xy$ opposite $A$ has a nonidentity
block. Both $\beta$ and the products of at most two factors that occur here are
fixed by the twist by (P1). Thus the loop and its reverse give
$(T_{xy}+T_{yx})\beta=2\hat c_a\beta$, with $a$ the index of $xy$.
Dividing by $m_xm_y$ gives $2R_{Axy}\beta$ by \eqref{eq:cer:dict}.

On the face $BCD$ put $K_B=T_{BC}T_{CD}T_{DB}$, with $K_C,K_D$ defined
cyclically. Without the twist the half-sum of the loop and its reverse on $1$
would be $\hat c_4+\mathfrak g$, since
$\hat h_1(\hat h_2\hat h_3)=(\hat h_1\hat h_2)\hat h_3+2\mathfrak g$.
By (P1) every twist acting on at most two factors is the identity. Only the
last twist in the reverse loop acts on three factors. It commutes with
conjugation and exchanges the two bracketings by (O4), so
\[
 K_B1=\hat h_1(\hat h_2\hat h_3),\qquad
 K_B^*1=\varsigma\!\left(\overline{(\hat h_1\hat h_2)\hat h_3}\right)
       =\overline{\hat h_1(\hat h_2\hat h_3)} .
\]
The two values are now conjugate. Thus $(K_q+K_q^*)1=2\hat c_4\,1$ at all
three vertices by cyclic relabelling.

To transfer this identity to $T_{qr}1$ along an edge of $BCD$, use
\[
 (K_q+K_q^*)T_{qr}=T_{qr}(K_r+K_r^*).
\]
In one orientation the products are identical. In the other, $T_{qr}T_{rq}$
on one side and $T_{rq}T_{qr}$ on the other contract to the same scalar.
Hence the sum acts by $2\hat c_4$ on every required component. Dividing by
$m=m_Bm_Cm_D$ gives $2R_{BCD}$ by \eqref{eq:cer:dict}, completing (R2$_t$).

For (R3$_0$) the $A$-component on the initial vector is
$m^{-1}(T_{xy}T_{yz}+T_{zy}T_{yx})1$. By (P1) this equals
$2m^{-1}\operatorname{Re}(\hat h_a\hat h_b)$ for the two consecutive edges, hence
$2\omega_y$ by \eqref{eq:cer:dict}. Lemma~\ref{lem:cer:reduce} and the walk rule
\eqref{eq:cer:walkrule} now give the stated pairings.
\end{proof}

\leannote{route}{\leandecl{native_gram28} compares the two Gram matrices on the stated octonionic form under the formal walk-space axioms.}
\begin{lemma}[The words fix the Gram matrix]\label{lem:cer:gram28}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$. Let $\mathcal K$ be a real Hilbert space with
orthogonal projections $P_A,\dots,P_D$ and a unit vector $\xi=P_A\xi$, and let $\mathcal S$ be a set
of words with $\|P_u\xi\|^2=\Pr_{p_A}(u)$ for every $u\in\mathcal S$. Suppose that
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item $\mathcal S$ contains every word of length at most five;
\item for every yes history $t$ of length one and distinct $q,v,w$, $\mathcal S$ contains
the seven words listed for (R2$_t$) in Lemma~\ref{lem:cer:short} for at least one
of the orders $(v,w)$ and $(w,v)$;
\item $[xyzA]+[zyxA]=2\omega_y\,\xi$ for every ordering $(x,y,z)$ of $B,C,D$.
\end{enumerate}
Then $\ip{[u]}{[v]}=\mathcal Q(\hat u(u),\hat u(v))$ for all yes histories $u,v$ of length at most four, in
particular for all $u,v\in\mathcal W_{28}$. Under (H), taking $\mathcal S$ to be all words of length
at most six gives (i)--(iii) by Lemma~\ref{lem:cer:short}.
\end{lemma}

\begin{proof}
The proof of Lemma~\ref{lem:cer:short} applies to each relation instance whose words lie in
$\mathcal S$: by (i) this covers (R1$_t$) with $|t|\le2$ and (R2$_0$), by (ii) the
instances of (R2$_t$) with $|t|=1$, and (iii) is (R3$_0$).
So $\mathcal K$ satisfies the hypotheses of
Lemma~\ref{lem:cer:reduce}, and $\ip{[u]}{[v]}=\Upsilon(u\,v^{\mathrm{rev}})=\mathcal Q(\hat u(u),\hat u(v))$ by
Lemma~\ref{lem:cer:tablemodel}.
\end{proof}

\leannote{route}{\leandecl{native_negative} gives the three vectors and their normalized Gram entries by transporting their coefficients from the Clifford construction.}
\begin{lemma}[Three vectors with negative Gram determinant]\label{lem:cer:negative}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$. There are vectors $\Xi_B,\Xi_C,\Xi_D$ in the real
span of the $\hat u(w)$, $w\in\mathcal W_{28}$, with
\[
\mathcal Q(\Xi_x,\Xi_x)=\hat D\bigl(1+\mu_x^2/\mu\bigr),\qquad
\mathcal Q(\Xi_x,\Xi_y)=-\hat D\bigl(1+1/\mu_z\bigr)\quad(\{x,y,z\}=\{B,C,D\}).
\]
Their Gram matrix has determinant $-4\hat D^3/\prod_x(1-o_{Ax})<0$.
\end{lemma}

\begin{proof}
The twenty-eight vectors $\hat u(w)$ span a product of four hyperplanes,
leaving one linear constraint per component. Completing a square eliminates
the component at $A$. For the other three, the characteristic identity
of Dray, Manogue and Okubo supplies vectors whose pairings give the needed coordinates.
Number the components $B,C,D$ as $1,2,3$, with indices modulo three, so that edge $i$ joins
component $i$ to component $i+1$ and $T_{i,i+1}=\mathsf L_{\hat h_i}\varsigma$.
The edge opposite $i$ has index $a(i)=i+1$. Recall that $\hat D=|\mathfrak g|^2>0$
and $\mu=\mu_1\mu_2\mu_3$, with $\mu_i=m_i-1=1/o_{Ai}-1>0$.

\emph{The span of the history vectors.} Let $H_A=\mathfrak g^\perp$ and, for $w\in\{B,C,D\}$,
$H_w=(\bar{\hat h}_{a(w)}\mathfrak g)^\perp=\{\beta:\ip{\hat h_{a(w)}\beta}{\mathfrak g}=0\}$, by (O1). The $\hat u(w)$,
$w\in\mathcal W_{28}$, form a basis of $H=H_A\times H_B\times H_C\times H_D$.
For each nonempty word $w$ in this list ending in $f$,
$\hat u(w)$ has only an $f$-component, namely $T_{w_kw_{k-1}}\cdots T_{w_1A}1/\prod_im_{w_i}$, and every
$\varsigma$ in it acts on a product of at most two factors $\hat h_a,\bar{\hat h}_a$ and is deleted by (P1).
In the order of \eqref{eq:cer:W28}, each word ending in $A$ or $B$ stands above
its component up to a positive factor. Cyclic relabelling gives the lists for $C$ and $D$.
\[
\begin{array}{ccccccc}
\varnothing&CBA&DCA&BDA&DCBA&CDBA&DBCA\\
1&\hat h_1&\hat h_2&\hat h_3&\hat h_1\hat h_2&\bar{\hat h}_3\bar{\hat h}_2&\bar{\hat h}_1\bar{\hat h}_3\\[1.2ex]
B&CB&DB&CDAB&DCB&CDB&BDCB\\
1&\hat h_1&\bar{\hat h}_3&\bar{\hat h}_2&\hat h_1\hat h_2&\bar{\hat h}_3\bar{\hat h}_2&\hat h_1(\hat h_2\hat h_3).
\end{array}
\] The first seven are orthogonal to
$\mathfrak g$ by (P1). To test the second seven against $H_B$, multiply them on the left by $\hat h_2$.
For the first six, each product uses at most two edge indices and belongs to
their associative subalgebra, orthogonal to $\mathfrak g$ by (P1).
For the seventh, Moufang gives
$\hat h_2(\hat h_1(\hat h_2\hat h_3))=(\hat h_2\hat h_1\hat h_2)\hat h_3$.
By (O2) the parenthesis is
$2\operatorname{Re}(\hat h_2\hat h_1)\hat h_2-|\hat h_2|^2\bar{\hat h}_1$,
so (P1) again applies.

Each list has seven elements in its hyperplane, so it remains to prove independence.
Pair any linear relation in a list with $\mathfrak g$. This removes the triple
product if present, since it pairs to $\hat D>0$ by (P2) and all other entries
pair to zero by (P1).

Each two-factor product in the list now has a different missing edge $a$.
Multiply the relation on the left by $\varepsilon_a$ and pair with $\mathfrak g$.
On the chosen product this gives $\pm\hat D$ by (P2). For example,
$\ip{\varepsilon_3(\hat h_1\hat h_2)}{\mathfrak g}=\hat D$ since only
$\varepsilon_3(\varepsilon_1\varepsilon_2)$ contributes. Every other entry
uses at most two indices after the multiplication and gives zero by (P1).
So each two-factor product has coefficient zero. Of the first four entries,
one is $1$ and the others have imaginary parts $\varepsilon_1,\varepsilon_2,\varepsilon_3$
up to signs and order. These are independent since their associator is nonzero.
This proves the basis assertion.

\emph{Completing the square.} For $F=(F_A;u_1;u_2;u_3)\in\mathcal V$ put $\sigma=u_1+u_2+u_3$ and,
for $i=1,2,3$,
\[
\lambda_i=\ip{u_i}{\mathfrak g},\qquad \kappa_i=\ip{u_{i-1}}{\hat h_{i-1}\mathfrak g},\qquad
\nu_i=\ip{u_i}{\bar{\hat h}_{i+1}\mathfrak g}.
\]
Thus $F\in H$ exactly when $F_A\perp\mathfrak g$ and $\nu=0$. Since all blocks in
row and column $A$ equal $1$, completing the square gives
\[
\mathcal Q(F,F)=|F_A+\sigma|^2+\sum_{i,j=1}^3\ip{u_i}{(T_{ij}-1)u_j}.
\]
For $F_A\perp\mathfrak g$ split $\sigma$ into its projection $\Pi\sigma$ onto
$\mathfrak g^\perp$ and its component along $\mathfrak g$. The latter contributes
$\hat D^{-1}(\lambda_1+\lambda_2+\lambda_3)^2$ to the square.

In the sum, replacing the twist by the identity gives a self-adjoint operator
$\Theta^0$ on $\Oct^3$ with diagonal blocks $\mu_i I$ and off-diagonal blocks
$\Theta^0_{i,i+1}=\mathsf L_{z_i}$, $\Theta^0_{i+1,i}=\mathsf L_{\bar z_i}$,
where $z_i=\hat h_i-1$. Restoring the twist on the edge $i,i+1$ and its
reverse adds
\[
2\ip{u_i}{\hat h_i((\varsigma-1)u_{i+1})}
=-4\hat D^{-1}\ip{u_i}{\hat h_i\mathfrak g}\ip{u_{i+1}}{\mathfrak g}
=-4\hat D^{-1}\kappa_{i+1}\lambda_{i+1}.
\]
Combining these contributions gives, for $F_A\perp\mathfrak g$,
\begin{equation}\label{eq:cer:square}
\begin{aligned}
\mathcal Q(F,F)={}&|F_A+\Pi\sigma|^2+\ip u{\Theta^0u}\\
&+\hat D^{-1}\bigl[(\lambda_1+\lambda_2+\lambda_3)^2-4(\lambda_1\kappa_1+\lambda_2\kappa_2+\lambda_3\kappa_3)\bigr].
\end{aligned}
\end{equation}

Taking $F_A=-\Pi\sigma$ cancels the first square. Only the constraint $\nu=0$
remains. To evaluate the term $\ip u{\Theta^0u}$ while imposing this constraint,
choose $u$ in the span of vectors representing $\kappa_i,\nu_i$ for the symmetric
form $(u,v)_0=\ip u{\Theta^0v}$. Then $(u,u)_0$ is the same linear combination of
$\kappa_i,\nu_i$.

\emph{The untwisted operator.} Let
\[
 Z=\begin{pmatrix}\mu_1&z_1&\bar z_3\\
 \bar z_1&\mu_2&z_2\\ z_3&\bar z_2&\mu_3\end{pmatrix}.
\]
Deleting the common first coordinate $1$ from $w_B,w_C,w_D$ subtracts one
from every entry of their Gram matrix. This gives $Z$, the pairings of the tails
\[
 (b,0)=\frac{(B_1,0)}{B_0},\quad
 (c,t)=\frac{(C_1+C_2i,C_3)}{C_0},\quad (x,y)=\frac{(X,Y)}{D_0}
\]
with $b>0$ and $t$ real. Thus $\mu_1=b^2$, $z_1=bc$,
$z_2=\bar cx+ty$ and $z_3=b\bar x$, and the cubic norm of
Appendix~\ref{app:A:alb} gives
\[
 \frac{N(Z)}{\mu_1}=
 \left(\mu_2-\frac{|z_1|^2}{\mu_1}\right)\left(\mu_3-\frac{|z_3|^2}{\mu_1}\right)
 -\left|z_2-\frac{\bar z_1\bar z_3}{\mu_1}\right|^2 .
\]
The cross term uses $\ip{z_2}{\bar z_1\bar z_3}=\operatorname{Re}((z_1z_2)z_3)$.
The three residuals are $t^2,|y|^2,ty$, so $N(Z)=0$.

The entries of $Z$ act by left multiplication in $\Theta^0$.
Let $C=(\Theta^0)^2-\tr(Z)\Theta^0+\tr(Z^\#)I$, where the square is
composition of real operators, and write $E_if$ for $f$ in component $i$.
The characteristic identity of Dray, Manogue and
Okubo~\cite[arXiv version~1, \S2, Eqs.~(2)--(3), and \S4, pp.~5--6, Eqs.~(21), (23)--(25), the text after (25), and (29)]{DrayManogueOkubo2002}
applies to this Hermitian matrix. Their off-diagonal parameters are
$(a',b',c')=(z_1,z_3,z_2)$. The last two entries are interchanged, so
$[a',b',c']=-[\hat h_1,\hat h_2,\hat h_3]=2\mathfrak g\ne0$. For
$f\in\spn_\R\{1,a',b',c'\}=\spn_\R\{1,\varepsilon_1,\varepsilon_2,\varepsilon_3\}$,
their identity gives
\[
 (\Theta^0 C-N(Z)I)E_i f=E_i\bigl(f[a',b',c']\bigr).
\]
Since $N(Z)=0$, this reads $\Theta^0 C E_i f=2E_i(f\mathfrak g)$.
Consequently the vectors $R_i=\tfrac12 C E_{i-1}\hat h_{i-1}$ and
$S_i=\tfrac12 C E_i\bar{\hat h}_{i+1}$ satisfy
\[
 (u,R_i)_0=\ip{u_{i-1}}{\hat h_{i-1}\mathfrak g}=\kappa_i,\qquad
 (u,S_i)_0=\ip{u_i}{\bar{\hat h}_{i+1}\mathfrak g}=\nu_i .
\]

\emph{The coordinate pairings.} For $\gamma,\eta\in\R^3$ put
$u=2\hat D^{-1}\sum_i(\gamma_iR_i+\eta_iS_i)$. Its coordinates are
\begin{equation}\label{eq:cer:S}
 \begin{pmatrix}\lambda\\\kappa\\\nu\end{pmatrix}
 =\begin{pmatrix}I&0\\\mathbf J-I&I\\I&-M\end{pmatrix}
   \begin{pmatrix}\gamma\\\eta\end{pmatrix},
 \qquad \mathbf J=\mathbf1\mathbf1^{\mathsf T},\quad
 M=\begin{pmatrix}0&\mu_3&\mu_2\\\mu_3&0&\mu_1\\\mu_2&\mu_1&0\end{pmatrix}.
\end{equation}
For cyclic $(j,k,l)$, block multiplication gives
\[
 C_{jj}=(\mu_k\mu_l-|z_k|^2)I,\qquad
 C_{kj}=\mathsf L_{z_k}\mathsf L_{z_l}-\mu_l\mathsf L_{\bar z_j},
 \qquad C_{jk}=C_{kj}^* .
\]
The two inputs to $C$ in component $j$ are $\hat h_j$ with coefficient
$\gamma_k/\hat D$ and $\bar{\hat h}_k$ with coefficient $\eta_j/\hat D$.
In component $k$ the three coordinates $\lambda_k,\kappa_l,\nu_k$ pair the
output with $f\mathfrak g$ for $f=1,\hat h_k,\bar{\hat h}_l$, respectively.
Moving $f$ across by (O1), the six entries of \eqref{eq:cer:S} are
\[
\frac{\ip{C_{kj}q}{f\mathfrak g}}{\hat D}
=\frac{\ip{\bar f\bigl(z_k(z_lq)-\mu_l(\bar z_j q)\bigr)}{\mathfrak g}}{\hat D},
\qquad
\begin{array}{c|cc}
 f\ \backslash\ q & \hat h_j & \bar{\hat h}_k\\ \hline
 1 & 1&0\\
 \hat h_k & 1&0\\
 \bar{\hat h}_l & 1&-\mu_l
\end{array}
\]

For the first term $\bar f(z_k(z_lq))$, the second column uses only indices
$k,l$ and vanishes by (P1). In the first column the top entry is $1$ by (P2),
since the three imaginary parts occur in cyclic order $k,l,j$. The other two
rows insert $\bar f=1+\bar z_k$ and $\bar f=1+z_l$. The extra products are,
by (O1) and the Moufang identity (O2),
\[
 \bar z_k(z_k(z_lq))=|z_k|^2(z_lq),\qquad
 z_l(z_k(z_lq))=\bigl(2\operatorname{Re}(z_lz_k)z_l-|z_l|^2\bar z_k\bigr)q .
\]
Each summand uses at most two indices, so both pair to zero by (P1).

For the second term $-\mu_l\bar f(\bar z_j q)$, only the bottom right entry
uses all three indices. There $\hat h_l(\bar z_j\bar{\hat h}_k)$ pairs to
$+\hat D$ by (P2), since the order $l,j,k$ is cyclic and the two conjugates
contribute two minus signs. This gives $-\mu_l$.

Within component $j$, $f,q$ use only $j,k$, so the scalar block $C_{jj}$
gives zero by (P1).
The reversed $\kappa,\nu$ pairings follow by symmetry of $(\, ,\,)_0$.
For the reversed $\lambda$ pairing, the two multipliers in the first term of
$C_{lj}$ have indices $j,k$ and $q=\hat h_j$ or $\bar{\hat h}_k$ repeats one
of them. The other term has a single multiplier, so (P1) gives zero for both
terms. This accounts for every entry of \eqref{eq:cer:S}.

\emph{The three vectors.} Since $\det M=2\mu>0$, choose $\eta=M^{-1}\gamma$.
Then $\nu=0$ as required for the history span, while $\lambda=\gamma$ and
$\kappa=(\mathbf J-I+M^{-1})\gamma$. The representing property gives
$(u,u)_0=2\hat D^{-1}(\gamma^{\mathsf T}\kappa+\eta^{\mathsf T}\nu)
=2\hat D^{-1}\gamma^{\mathsf T}\kappa$.
Taking $F(\gamma)=(-\Pi\sigma;u)$ cancels the first square in \eqref{eq:cer:square}
and puts $F(\gamma)$ in $H$. The untwisted term contributes
$2\gamma^{\mathsf T}\kappa/\hat D$ and the twist contributes
$-4\gamma^{\mathsf T}\kappa/\hat D$. Thus
\[
 \hat D\,\mathcal Q(F(\gamma),F(\gamma))
 =\gamma^{\mathsf T}\mathbf J\gamma-2\gamma^{\mathsf T}\kappa
 =\gamma^{\mathsf T}G\gamma,\qquad G=2I-\mathbf J-2M^{-1}.
\]
By polarization the vectors $\Xi_i=F(\hat D\,\mathbf1_i)$ for the standard basis
of $\R^3$ have Gram matrix $\hat DG$. The diagonal entries of $M^{-1}$ are
$-\mu_i^2/(2\mu)$ and the off-diagonal entries are $1/(2\mu_k)$ for
$\{i,j,k\}=\{1,2,3\}$. These give the entries in the statement.

\emph{The determinant.} For $s_x=\mu_x/\mu^{1/2}$, so that $s_xs_y=1/\mu_z$, $G_{xx}=1+s_x^2$ and
$G_{xy}=-(1+s_xs_y)$. Let $G^+$ be $G$ with the signs of its off-diagonal entries reversed. It is the Gram
matrix of the three vectors $(1,s_x)$ of the plane, so $\det G^+=0$. Only the two three-cycles use an odd number of off-diagonal entries in the determinant. Reversing the signs therefore changes just their sum $2G^+_{BC}G^+_{CD}G^+_{BD}$, so
\[
\det G=\det G^+-4G^+_{BC}G^+_{CD}G^+_{BD}=-4\prod_{x<y}(1+s_xs_y).
\]
Since $\mu_z=1/o_{Az}-1>0$, we have $1+s_xs_y=1+1/\mu_z=1/(1-o_{Az})$. Thus the Gram matrix $\hat DG$ has determinant
$-4\hat D^3/\prod_z(1-o_{Az})$, negative since $\hat D=m^3\Acal>0$ by
\eqref{eq:cer:Dhat}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cer:uniform}]
(a) A match in either case gives (H) on the real cyclic representation
(Lemma~\ref{lem:bri:gns}). The six-press probabilities from $p_A$ agree directly
or after conditioning on a first ``yes'' on $A$, by \eqref{eq:cer:H}.
By Lemma~\ref{lem:cer:negative} there are reals $c_{x,w}$ with
$\Xi_x=\sum_{w\in\mathcal W_{28}}c_{x,w}\hat u(w)$. Put $Y_x=\sum_wc_{x,w}[w]$, a vector of the real
Hilbert space $\mathcal K$. By Lemma~\ref{lem:cer:gram28} and bilinearity,
$\ip{Y_x}{Y_y}=\sum_{w,w'}c_{x,w}c_{y,w'}\,\mathcal Q(\hat u(w),\hat u(w'))=\mathcal Q(\Xi_x,\Xi_y)$. So
the Gram matrix of the real vectors $Y_x$ has negative determinant by
Lemma~\ref{lem:cer:negative}, which is impossible for a Gram matrix of vectors in a real inner
product space. The model on $\C^{12}$ matching all words through length six gives $L_{\min}\ge7$
(Proposition~\ref{prop:cer:universalsix}).

(b) The margin comes from compactness, once every table on the words of length at most seven is
realized in one fixed finite dimension. Let $\mathcal W$ be the set of reduced words of length at most seven that begin with ``yes'' on
$A$, and $N$ the number of reduced words of length at most seven. Take a sequential projective
representation and its real cyclic representation $(\mathcal K,P_A,\dots,P_D,\Omega)$
(Lemma~\ref{lem:bri:gns}). For a reduced word $w=(a_1,\dots,a_k)$ put $\Omega_w=Q_{a_k}\cdots Q_{a_1}\Omega$,
with $Q_a=P_i$ for $a=i$ and $Q_a=1-P_i$ for $a=\bar\imath$, so that the probability of $w$ is
$\|\Omega_w\|^2$.

Let $\mathcal K'$ be the span of the $\Omega_w$ with $k\le7$, and $P'_i$ the orthogonal projection of
$\mathcal K'$ onto the span of those $\Omega_w$ whose last letter is $i$. If $k<7$ and $w$ is either
empty or ends in a letter of a test other than $i$, then $\Omega_{wi}=P_i\Omega_w$ lies in that span, and
$\Omega_{w\bar\imath}=(1-P_i)\Omega_w$ is orthogonal to it because the span lies in the range of $P_i$;
so $P'_i\Omega_w=\Omega_{wi}$ and $(1-P'_i)\Omega_w=\Omega_{w\bar\imath}$. By induction on $k$, the
projections $P'_i$ on $\mathcal K'$ with the vector $\Omega$ give every reduced word of length at most
seven the probability $\|\Omega_w\|^2$. This is the construction of Budroni, Moroder, Kleinmann and
G\"uhne~\cite[App.~A3]{BMKG2013}. As $\dim\mathcal K'\le N$, an isometry of $\mathcal K'$ into $\R^N$,
with each $P'_i$ extended by zero, gives a representation on $\R^N$ with a unit vector state and the
same probabilities on $\mathcal W$.

Hence the set $\mathcal T$ of tables on $\mathcal W$ of all sequential projective
representations is the image of the compact set of tuples consisting of a unit vector
and four independently chosen orthogonal projections on $\R^N$, under the continuous map sending
$(v,P'_A,\dots,P'_D)$ to $\bigl(\|Q'_{a_k}\cdots Q'_{a_1}v\|^2\bigr)_{w\in\mathcal W}$, with $Q'_a$ formed
from the $P'_i$ as $Q_a$ from the $P_i$. So $\mathcal T$ is compact. In every representation and in $\J$
a word that is not reduced has the probability of a reduced word or zero, so by (a) the octonionic
table from $e/3$, restricted to $\mathcal W$, is not in $\mathcal T$. Its distance from $\mathcal T$
in the maximum norm is therefore a positive number $\delta$.
\end{proof}

The compactness argument gives no explicit value of $\delta$ for a general quadruple
(Problem~1).

The length $L_{\min}$ refers to $e/3$; the least such length depends on the initial state. The analogous minimum from the pure state $p_A$ is six
for every quadruple with $\Acal>0$: by Theorem~\ref{thm:cer:uniform}(a) no representation reproduces
from $p_A$ every word of length at most six; conversely, conditioning the model of
Proposition~\ref{prop:cer:universalsix} on the outcome ``yes'' of $A$ reproduces every word of length
at most five from $p_A$, because $\Pr_{p_A}(u)=3\Pr_{e/3}(A,u)$.

\Needspace{6\baselineskip}
\section{Relation to other work}\label{sec:intro:known}

\label{sec:prior:recon}Several single-system reconstructions
admit~$\J$~\cite{Wilce2019,BarnumHilgert2020,Niestegge2020a,Niestegge2026b}. Barnum, M\"uller and
Ududec~\cite[\S VI, App.~B]{BMU2014} exclude it with observability of energy.
Other approaches study the state spaces, conditional probabilities and sequential products of
single systems~\cite{Araki1980b,Niestegge2008,Niestegge2012,Niestegge2026a,GudderGreechie2002,vandeWetering2019a,WWvdW2020}.
Sorkin's third-order interference~\cite{Sorkin1994} vanishes in every Jordan-algebraic
system, including $\J$~\cite{UdudecBarnumEmerson2011,Niestegge2012}. H\"ohn~\cite[\S5, Lemma~5.2, Eq.~(53)]{Hohn2026}
recovers the traceless part of the Jordan product of $\J$ from the third moment of a projective
$3$-design in its atoms. The trace form and unit recover the remaining part. Quaternionic quantum
mechanics, part of class~(I), goes back to Finkelstein, Jauch, Schiminovich and Speiser and
to Adler~\cite{FJSS1962,Adler1995}.

Composite systems give further exclusions, each under its own assumptions.
Barnum, Graydon and Wilce exclude an exceptional summand when the other factor is
nonclassical~\cite[Def.~4.1, Prop.~4.14]{BGW2020}, and they exclude an Albert
self-composite~\cite[Def.~1, Cor.~1]{BGW2015}. Barnum and Wilce use local tomography with a qubit
in a factorizably homogeneous self-dual theory~\cite[Prop.~1]{BarnumWilce2014}, and Westerbaan and
van de Wetering the assumptions of a monoidal sequential effectus~\cite[\S6, Thm.~136]{WWvdW2022}.

M\"uller and Garner~\cite[Thm.~2]{MullerGarner2023},~\cite{GarnerMuller2020} show that
an unrestricted finite-dimensional generalized probabilistic theory has an exact linear
embedding into finite-dimensional quantum theory if and only if it is a special Euclidean
Jordan algebra. Their embedding concerns the whole state and effect spaces and specifies
no update rule. Theorem~\ref{thm:bridgeJ} fixes finitely many tests and compares all
sequences under the L\"uders update, allowing Hilbert spaces of any dimension.

The algebraic criterion behind Theorem~\ref{thm:bridgeJ} says that a JB-algebra is special
if and only if it admits no surjective Jordan homomorphism onto $\J$. This criterion is due to
Alfsen, Shultz and St{\o}rmer~\cite[Lemma~9.4, Thm.~9.5, pp.~53--54]{AlfsenShultzStormer1978}
and Roelands and Tiersma~\cite[Thm.~2.11]{RoelandsTiersma2026}, after Albert and
Paige~\cite{AlbertPaige1959}. For a subalgebra of $\J$ the criterion reduces to proper
containment. A proper subalgebra has too small a dimension to map onto $\J$, while
$\J$ itself has the identity map.

The update $\rho\mapsto P\rho P$ is L\"uders' rule~\cite{Luders1951}. The map $U_p$ of an idempotent
is a compression in the sense of Alfsen and Shultz~\cite{AlfsenShultz2003}, a filter in the sense of
Wilce~\cite{Wilce2019} and of Barnum, M\"uller and Ududec~\cite{BMU2014}, and the projection that
represents conditional probability for
Niestegge~\cite[Prop.~3.1, Thm.~3.2]{Niestegge2008},~\cite[\S1, p.~2]{Niestegge2007}, whose axioms
require $U_p$ to fix every state in which the yes outcome for $p$ is
certain~\cite[Prop.~3.1(ii)]{Niestegge2008},~\cite[Assumptions~3.1]{Niestegge2009}. For Hermitian
matrices of size at least three these axioms permit octonionic entries only in size
three~\cite[Thm.~6.3]{Niestegge2009}. That ideal or sharp
measurements have the L\"uders form is due, in their settings, to Busch, Grabowski and Lahti,
Kleinmann, Chiribella and Yuan, and
Cho~\cite{BuschGrabowskiLahti1995},~\cite[Def.~3, Sec.~III\,A]{Kleinmann2014},~\cite{ChiribellaYuan2014,ChiribellaYuan2018},~\cite[Thm.~6.3.34]{Cho2019},
and the sequential product $U_{\sqrt a}b$ was characterized by van de
Wetering~\cite[Thm.~5.11]{vandeWetering}. Niestegge recovered the Jordan product from two
complementary filters, the identity \eqref{eq:fp:access}~\cite[proof of
Thm.~5.1]{Niestegge2008},~\cite[arXiv version, \S7, Eq.~(11)]{Niestegge2012}, and characterized
state-independent transition probabilities by $pqp=rp$~\cite[\S3, Thm.~1(i)]{Niestegge2020b}. Lean
formalizations treat sequential products, Euclidean Jordan algebras, and $\HO$ with Glennie's
identity~\cite{Ehrlich2026,Ehrlich2026ej,Soares2026}.

\label{sec:prior:temporal}Temporal correlations entered with Leggett and
Garg~\cite{LeggettGarg1985} and Fritz~\cite[Prop.~3.1]{Fritz2010}. Their moment-matrix
characterization is due to Budroni, Moroder, Kleinmann and G\"uhne~\cite[p.~3,
App.~A3]{BMKG2013}, whose construction follows Navascu\'es, Pironio and
Ac\'{\i}n~\cite{NPA2008} (see also the review~\cite{VitaglianoBudroni2022}); it is recalled in Section~\ref{sec:set:comp},
and the construction of their Appendix~A3 is used in Section~\ref{sec:cer}. That a measured square
with zero expectation kills a vector of the cyclic representation is standard in noncommutative
optimization~\cite{PNA2010,SupicBowles2020,SahaSantosAugusiak2020}.

\label{sec:prior:isoclinic}\label{sec:prior:invariants}\label{sec:prior:generation}The Clifford
relations for isoclinic subspaces go back to Wong and
Wolf~\cite{Wong1961},~\cite[\S12, Thm.~7]{Wolf1963geodesic},~\cite{Wolf1963elliptic}; in
Section~\ref{sec:fp:tetra} they are derived on the cyclic space from the test statistics. The
$*$-algebras of projections with $P_aP_bP_a=\tau_{ab}P_a$ were studied by Popova, Samoilenko,
Yershova, Strelets and
Feshchenko~\cite{PopovaSamoilenko2006,SamoilenkoYershova2006},~\cite[\S1.1]{StreletsFeshchenko2013},~\cite[\S5.6, Thm.~12, pp.~1701--1702]{SamoilenkoStrelets2009}.
Ortega and Santander~\cite[\S8, p.~40 of the preprint]{OrtegaSantander2002} state the geometric form of the containment in Proposition~\ref{prop:three}. Every triangle in the octonionic plane lies in a complex chain. Invariants of triples and quadruples of points in related
geometries are due to Brehm, Hsiang, Oszmaniec, Brod and Galv\~ao, and
Cao~\cite{Brehm1990,Hsiang1989},~\cite[\S2, Thm.~1]{OszmaniecBrodGalvao2021},~\cite[Thms.~1.1(i), 5.2]{Cao2015},~\cite{Cao2017}.
Up to the factor $-\tfrac14$ and doubled variables, the tetrahedron statistic is the Fricke polynomial of the four-holed sphere in Goldman's trace
coordinates~\cite[arXiv version~1, \S5.2]{Goldman2009}. The proofs in Sections~\ref{sec:fp}
and~\ref{sec:cer} use the associator identity of Harvey and
Lawson~\cite[Thm.~IV.1.6, p.~114]{HarveyLawson1982} and the characteristic identity of Dray,
Manogue and Okubo~\cite[\S4]{DrayManogueOkubo2002}.
Three primitive axes of Jordan type $\frac12$ generate an algebra of dimension at most nine before a
unit is adjoined~\cite[Thm.~1]{GorshkovStaroletov2020}. Roelands and Tiersma~\cite[Thm.~6.3]{RoelandsTiersma2026} prove that two projections and an arbitrary third element, with or without the unit adjoined, generate a special JB-algebra. Examples of four atoms generating
$\J$ are given by Gorshkov, Mamontov and Staroletov~\cite[Prop.~6.1]{GMS2025} and by Roelands and Tiersma~\cite[Lemma~6.5]{RoelandsTiersma2026}. See also~\cite{MacGregorPhi2026}.

\label{sec:prior:octonionic}G\"unaydin, Piron and Ruegg~\cite[\S7]{GPR1978} built octonionic
quantum mechanics on the Moufang plane, with ideal measurements of the first kind and compatible
experiments; the theorems here concern incompatible tests. See also Baez, Bokor and
Boyle~\cite[\S3]{BaezBokorBoyle2026} and Pineda Montoya and R\'ua
Mu\~noz~\cite[\S\S3.1--3.3]{PinedaRua2026}.

\section{Conclusion and open problems}\label{sec:disc}

Albert's theorem concerns the whole algebra. Here four ideal tests suffice to detect
the obstruction. For a generating quadruple the word probabilities through seven presses
from $e/3$ fix the pairings of twenty-eight histories after a first ``yes''.
Three linear combinations would have a negative Gram determinant
(Lemma~\ref{lem:cer:negative}), violating the inequality every Hilbert-space Gram
matrix satisfies. Glennie's identity gives an equation instead.
Compactness gives a positive margin of separation without an explicit value.

Every exclusion here assumes the L\"uders update on both outcomes. With general
completely positive instruments the same tables have finite-dimensional quantum
realizations (Section~\ref{sec:set:comp}).

\begin{enumerate}[label=\arabic*.,leftmargin=1.6em,itemsep=3pt]
\item \emph{Optimal separation.} The proof of Theorem~\ref{thm:cer:uniform}(b) gives no explicit
margin $\delta$. Is there a margin bounded below by an explicit function of $\Acal$?

\item \emph{Separating linear equalities.} Which families of tests of atoms and which states admit
a linear equality among word probabilities that holds in every sequential projective
representation and fails for the table of the atoms in $\J$? For generating quadruples from $e/3$, none exists through length six
(Proposition~\ref{prop:cer:universalsix}).

\item \emph{Least dimension of a completely positive realization.} For four generating atoms the
least dimension $d_{\min}$ of a completely positive realization (class~(II)) from $e/3$ satisfies
$6\le d_{\min}\le68$ by version~2~\cite[Prop.~8.4]{MacGregorSeq2026v2}. The construction cited in
Section~\ref{sec:set:comp} gives $17n+1=69$ from every state. What is $d_{\min}$?

\item \emph{The L\"uders rule on one outcome.} Does the exclusion survive if the L\"uders update is
required only on the outcome ``yes''? The tetrahedron argument uses both updates in
$2L_p=\id+U_p-U_{e-p}$, by~\eqref{eq:fp:access}.
\end{enumerate}
\appendix
\section{Octonion and Jordan conventions; normal forms}\label{app:conv}

This appendix fixes the conventions of the paper and proves the normal-form statements used in
Sections~\ref{sec:four} and~\ref{sec:cer}. Apart from the facts (F1)--(F5) of
Section~\ref{app:A:F4} and the identities cited in Sections~\ref{app:A:oct} and~\ref{app:A:alb},
its numbered statements are proved here, and the computation on which Theorem~\ref{thm:fourpoint} rests is
Lemma~\ref{lem:A:Aform}. Standard references are Baez~\cite{Baez2002}, Springer and
Veldkamp~\cite{SpringerVeldkamp2000}, McCrimmon~\cite{McCrimmon2004} and Faraut and
Kor\'anyi~\cite{FarautKoranyi1994}; for the classification and representations of semisimple
Jordan algebras, Jacobson and Jacobson~\cite{JacobsonJacobson1949}, and for $\Ffour$ and the
other exceptional groups, Yokota~\cite{Yokota2009}.

\subsection{Octonions}\label{app:A:oct}

The octonions are built from the quaternions $\Ha=\spn_\R\{1,i,j,ij\}$ by the Cayley--Dickson
construction:
\[
\Oct=\Ha\oplus\Ha\ell,\qquad (a+b\ell)(c+d\ell)=(ac-\bar db)+(da+b\bar c)\ell\qquad(a,b,c,d\in\Ha).
\]
The basis is $e_0=1$, $e_1=i$, $e_2=j$, $e_3=ij$, $e_4=\ell$, $e_5=i\ell$, $e_6=j\ell$,
$e_7=(ij)\ell$. Conjugation is $\overline{a+b\ell}=\bar a-b\ell$, $|x|^2=x\bar x$, and
$\ip xy=\operatorname{Re}(x\bar y)$ is the Euclidean inner product of $\R^8$. The norm is
multiplicative, so $\Oct$ has no zero divisors. Write $\C_i=\spn\{1,i\}$ and
$\operatorname{Im}\Oct$ for the imaginary octonions.

\paragraph{Associators.} The associator $[x,y,z]=(xy)z-x(yz)$ is trilinear and alternating, and
vanishes if one argument is real. By Artin's theorem (F5), $[x,y,z]=0$ whenever $z$ lies in the subalgebra generated by $x$ and $y$. In the present
basis $[i,j,\ell]=2(ij)\ell$, so $|[i,j,\ell]|^2=4$. For imaginary $u,v$ put
$u\times v=\operatorname{Im}(uv)$; then $uv=-\ip uv+u\times v$, and so $uv+vu=-2\ip uv$ for
imaginary $u,v$.

\paragraph{The Harvey--Lawson identity.} For $u,v,w\in\operatorname{Im}\Oct$,
\begin{equation}\label{eq:A:HL}
\det\begin{pmatrix}\ip uu&\ip uv&\ip uw\\ \ip vu&\ip vv&\ip vw\\ \ip wu&\ip wv&\ip ww\end{pmatrix}
=\ip{u\times v}{w}^2+\tfrac14\bigl|[u,v,w]\bigr|^2
\end{equation}
(Harvey and Lawson~\cite[Thm.~IV.1.6, p.~114]{HarveyLawson1982}; Salamon and
Walpuski~\cite[Lemma~4.4, Eq.~(4.5), p.~15]{SalamonWalpuski2017}, with their bracket equal to half
of the octonion associator). The relations among the cross product, the associative three-form
and its dual four-form behind it are collected, with explicit sign conventions, by
Karigiannis~\cite[Lemma~A.1, Cor.~A.2, p.~41]{Karigiannis2009}.

\subsection{The Albert algebra}\label{app:A:alb}

$\J=\HO$ is the space of Hermitian $3\times3$ octonionic matrices,
\begin{equation}\label{eq:A:matrix}
x=\begin{pmatrix}\xi_1&x_3&\bar x_2\\ \bar x_3&\xi_2&x_1\\ x_2&\bar x_1&\xi_3\end{pmatrix},
\qquad \xi_k\in\R,\ x_k\in\Oct,
\end{equation}
so $x_1,x_2,x_3$ occupy the slots $23,31,12$. The Jordan product is $x\jp y=\frac12(xy+yx)$
(matrix products, octonion entries), $e=\mathrm{diag}(1,1,1)$, $\tr x=\xi_1+\xi_2+\xi_3$, and
\[
\ip xy=\tr(x\jp y)=\textstyle\sum_k\xi_k\eta_k+2\sum_k\ip{x_k}{y_k}
\]
is positive definite and associative. $E_{kk}$ are the diagonal matrix units, and $F_k(a)$
denotes the element with $a\in\Oct$ in slot $k$ (and $\bar a$ in the transposed position) and
zeros elsewhere.

\paragraph{The Freudenthal adjoint and the cubic norm.} The adjoint goes back to Freudenthal's
work on the octave plane~\cite{Freudenthal1954}.
\[
N(x)=\xi_1\xi_2\xi_3-\xi_1|x_1|^2-\xi_2|x_2|^2-\xi_3|x_3|^2+2\operatorname{Re}\bigl((x_1x_2)x_3\bigr),
\]
and $x^\#$ has diagonal entries $\xi_2\xi_3-|x_1|^2$, $\xi_3\xi_1-|x_2|^2$,
$\xi_1\xi_2-|x_3|^2$ and slots
\begin{equation}\label{eq:A:sharp}
(x^\#)_1=\overline{x_2x_3}-\xi_1x_1,\qquad (x^\#)_2=\overline{x_3x_1}-\xi_2x_2,\qquad
(x^\#)_3=\overline{x_1x_2}-\xi_3x_3 .
\end{equation}
They satisfy $x\jp x^\#=N(x)e$ and the generic minimal equation $x^3-\tr(x)x^2+\tr(x^\#)x-N(x)e=0$
\cite[Ch.~5]{SpringerVeldkamp2000}, \cite[\S2.1]{Yokota2009}; in the notation of Dray and
Manogue, $x^\#$ is the Freudenthal square $x*x$, and the determinant formula with its triple-product
term and the characteristic equation appear in~\cite[Eqs.~(7)--(15), pp.~3--4]{DrayManogue1999}. The eigenvalues of $x^\#$ are
$\lambda_2\lambda_3,\lambda_3\lambda_1,\lambda_1\lambda_2$, so $x$ has rank at most one exactly
when $x^\#=0$.

\leannote{formal}{\leandecl{cyclicSlot_product}, \leandecl{cyclicSlot_extract}, \leandecl{cyclicSlot_coefficientSubalgebra}; the formula for $U_{E_{kk}}$ in (b): \leandecl{quadraticMap_diagAtom}.}
\begin{lemma}[Slots]\label{lem:A:slots}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item For $a,b\in\Oct$: $F_1(a)\jp F_2(b)=\frac12F_3(\overline{ab})$,
$F_2(a)\jp F_3(b)=\frac12F_1(\overline{ab})$, $F_3(a)\jp F_1(b)=\frac12F_2(\overline{ab})$.
\item For $\{k,l,m\}=\{1,2,3\}$ and $x\in\J$: $U_{E_{kk}}x=\xi_kE_{kk}$, and
$4E_{ll}\jp(E_{mm}\jp x)$ is the component of $x$ in the slot $lm$.
\item Let $B\subseteq\J$ be a unital subalgebra containing $E_{11},E_{22},E_{33}$ and
$F_1(1),F_2(1),F_3(1)$, and let $S=\{a\in\Oct:F_1(a),F_2(a),F_3(a)\in B\}$. Then $S$ is a
subalgebra of $\Oct$ closed under conjugation, and if $F_k(a)\in B$ for one $k$ then $a\in S$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) In $F_1(a)F_2(b)$ the only nonzero entry is $ab$ at position $(2,1)$; in $F_2(b)F_1(a)$ it
is $\bar b\bar a=\overline{ab}$ at $(1,2)$. The other two are the same computation with indices
permuted cyclically. (b) The formula for $U_{E_{kk}}$ follows from
\eqref{eq:set:pure} since $E_{kk}$ is an atom. For slot extraction, $E_{mm}$ acts by $1$ on $E_{mm}$, by $\frac12$ on the two slots
through $m$, and by $0$ elsewhere; apply this twice.

(c) Multiplication by a real slot unit transfers a coefficient to the remaining
slot and conjugates it, up to the factor $\tfrac12$ in (a). Start with $F_3(a)\in B$.
Then $F_1(\bar a)=2F_2(1)\jp F_3(a)$ and $F_2(\bar a)=2F_3(a)\jp F_1(1)$ lie in $B$.
Transferring again gives $F_2(a)=2F_3(1)\jp F_1(\bar a)$ and
$F_1(a)=2F_2(\bar a)\jp F_3(1)$, and now $F_3(\bar a)=2F_1(a)\jp F_2(1)$.
Thus $a,\bar a\in S$. Cyclic permutation covers either other starting slot.
If $a,b\in S$, then
$F_3(\overline{ab})=2F_1(a)\jp F_2(b)\in B$, so $\overline{ab}\in S$ and hence
$ab=\overline{\overline{ab}}\in S$.
\end{proof}

\subsection{Atoms and dyads}\label{app:A:points}\label{app:A:peirce}

The atoms (Section~\ref{sec:set:eja}) are the elements $p\ge0$ with $\tr p=1$ and $p^\#=0$, that is,
the elements with $p^2=p$ and $\tr p=1$.
For an idempotent $c$ write $p\le c$ for $p\in\J_1(c)$. For $c=E_{11}$, $\J_{1/2}$ is the
sum of the slots $12$ and $31$ and $\J_0$ is the $23$ block, a copy of $H_2(\Oct)$. An
idempotent of trace two is a sum of two orthogonal atoms.

\paragraph{Dyads.} For $v=(v_1,v_2,v_3)\in\Oct^3$ put $(vv^\dagger)_{ab}=v_a\bar v_b$. If the
entries of $v$ lie in an associative subalgebra and $\sum|v_a|^2=1$, then $vv^\dagger$ is an atom:
the computation is that of a rank-one projection over an associative $*$-algebra. Conversely,
let $p$ be an atom with $\xi_1=p_{11}>0$ and put
\begin{equation}\label{eq:A:dyadvec}
v=\bigl(\sqrt{\xi_1},\ \bar x_3/\sqrt{\xi_1},\ x_2/\sqrt{\xi_1}\bigr)
\end{equation}
Then
$p=vv^\dagger$: the entries in the first row and column agree by construction; the diagonal
entries agree because $p^\#=0$ gives $\xi_1\xi_2=|x_3|^2$ and $\xi_1\xi_3=|x_2|^2$; and the slot
$23$ agrees because $(p^\#)_1=0$ gives $x_1=\overline{x_2x_3}/\xi_1=\bar x_3\bar x_2/\xi_1$. The entries of $v$ lie in
the subalgebra generated by $x_2,x_3$, which is associative. That an atom has its entries in a
quaternion subalgebra is stated by Dray and Manogue~\cite[Eqs.~(16)--(18), p.~4]{DrayManogue1999},
who credit Harvey's \emph{Spinors and Calibrations}. In the same way $p^\#=0$ implies
that if $\xi_k=0$, the $k$-th row and column of $p$ vanish.

If the entries of both columns $v,w$ lie in a common associative subalgebra, $\ip{vv^\dagger}{ww^\dagger}=
|\sum_a\bar v_aw_a|^2$. For general octonionic dyads all traces are computed from the explicitly
parenthesized matrix products, as in Lemma~\ref{lem:A:Aform}.

\subsection{Imported facts about \texorpdfstring{$\Ffour$}{F4} and \texorpdfstring{$\Oct$}{O}}
\label{app:A:F4}

$\Ffour=\Aut(\J)$ is a compact connected Lie group of dimension $52$; it preserves $e$, $\tr$,
$\ip\cdot\cdot$, $N$ and $x\mapsto x^\#$. Two families of automorphisms are elementary: any
automorphism of $\Oct$ applied entrywise (automorphisms of $\Oct$ commute with conjugation), and
conjugation $x\mapsto\sigma x\sigma^{\mathsf T}$ by a real permutation matrix $\sigma$ (real
entries associate with everything). The first fixes every real matrix, and the second permutes
$E_{11},E_{22},E_{33}$. The following facts are used without proof
(Baez~\cite[\S\S3--4]{Baez2002}; Springer and Veldkamp~\cite[Chs.~1, 7]{SpringerVeldkamp2000};
Yokota~\cite{Yokota2009} at the locators given).
\begin{enumerate}[label=(F\arabic*),leftmargin=2.6em]
\item $\Ffour$ is transitive on atoms. The stabilizer of $E_{11}$ acts on the traceless part of
$\J_0(E_{11})$ (the $23$ block with trace zero, $\cong\R^9$) through $SO(9)$
\cite[Thms.~2.7.4, 2.8.3]{Yokota2009}. Transitivity follows from Freudenthal's diagonalization
of elements of $\J$ by $\Ffour$~\cite[\S5.1]{Freudenthal1985}, who also identifies the stabilizer
of a point as a group of type $B_4$~\cite[\S6.5]{Freudenthal1985}.
\item The stabilizer of $E_{11},E_{22},E_{33}$ acts on each single slot through all of $SO(8)$
\cite[Thm.~2.7.1, \S\S1.14, 1.16]{Yokota2009}. It is $\Spin(8)$, acting on the slots $12$,
$23$, $31$ by the vector and the two half-spin representations, and $\Ffour$ is transitive on
Jordan frames (Baez and Schwahn~\cite[Lemma~5, p.~8]{BaezSchwahn2026}).
\item Within that stabilizer, the subgroup fixing the real unit $F_3(1)$ is transitive on the unit
sphere of each of the slots $23$ and $31$ \cite[Thms.~1.15.1, 1.15.2, 2.7.5]{Yokota2009}.
\item (Basic triples.) If $e_1,e_2,e_3$ are unit imaginary octonions with $e_2\perp e_1$ and
$e_3\perp e_1,e_2,e_1e_2$, there is an automorphism of $\Oct$ with $i\mapsto e_1$, $j\mapsto e_2$,
$\ell\mapsto e_3$ \cite[\S4.1]{Baez2002}.
\item The subalgebra generated by two octonions is associative (Artin's
theorem~\cite[II.21.1.2]{McCrimmon2004}) and contained in a quaternion subalgebra, i.e.\ a
subalgebra isomorphic to $\Ha$.
\end{enumerate}
The second half of (F5) is elementary: the subalgebra generated by $x,y$ is generated by
$\operatorname{Im}x,\operatorname{Im}y$. If these span at most a line, they lie in
$\spn\{1,u\}$ for a unit imaginary $u$; otherwise Gram--Schmidt gives orthonormal imaginary $u,w$
spanning the same plane, and $\spn\{1,u,w,uw\}$ is a quaternion subalgebra, since $u,w$
anticommute, square to $-1$ and generate an associative subalgebra by Artin's theorem. In the first
case any unit imaginary $w\perp u$ gives such a subalgebra containing $\spn\{1,u\}$.
From (F4): automorphisms of $\Oct$ act transitively on unit imaginary octonions; those fixing $i$
act transitively on unit vectors of $\C_i^\perp$; and there is one with $i\mapsto-i$, $j\mapsto j$,
$\ell\mapsto\ell$, which acts on $\C_i$ by complex conjugation. The automorphisms fixing $\Ha$
pointwise act transitively on unit vectors of $\Ha\ell$: for a unit quaternion $q$, the map
$a+b\ell\mapsto a+(qb)\ell$ is an automorphism, as one checks from the multiplication rule
($\overline{qd}\,qb=\bar db$ and $(qd)a+(qb)\bar c=q(da+b\bar c)$).

A unital Jordan isomorphism between unital subalgebras of $\J$ that contain a Jordan frame of
$\J$ preserves traces, because it maps frames to frames. If $\Ha'\subseteq\Oct$ is a quaternion
subalgebra, then $H_3(\Ha')$ is a quaternionic subalgebra of $\J$: an algebra isomorphism
$\Ha\to\Ha'$ commutes with conjugation (in a unital subalgebra of $\Oct$,
$\bar x=2\operatorname{Re}x-x$, and $\operatorname{Re}x$ is read off the minimal equation
$x^2-2\operatorname{Re}(x)\,x+|x|^2=0$) and preserves the norm, so applied entrywise it is a
Jordan isomorphism $\HH\to H_3(\Ha')$, unital in $\J$.

\leannote{part}{\leandecl{complexRestriction}\allowbreak\leandecl{Contract_holds}; the trace pairing on $W$: \leandecl{windowProj_tracePairing}. Lean's complex subalgebras carry a trace-preserving identification, so $\tr x=\Tr\psi(x)$ is assumed there, not proved; the other conclusions are proved.}
\begin{lemma}[Restriction to a complex subalgebra]\label{lem:A:restrict}
Let $W\subseteq\J$ be a complex subalgebra, $\psi:W\to H_3(\C)$ a unital Jordan
isomorphism, $\rho$ a state of $\J$ and $\rho_W$ its trace-orthogonal projection onto $W$. Then
$\tr x=\Tr\psi(x)$ and $\ip xy=\Tr(\psi(x)\psi(y))$ on $W$, $\psi$ maps the atoms of $\J$ lying in
$W$ to rank-one projections, $\psi(\rho_W)$ is a density matrix, and for every word
$w=(q_1,\dots,q_m)$ in tests of atoms of $\J$ lying in $W$
\[
\Pr\nolimits_\rho(w)=\Tr\bigl(\psi(\rho_W)E_w\bigr),
\qquad E_w=Q_1\cdots Q_m\,1\,Q_m\cdots Q_1,\quad Q_t=\psi(q_t).
\]
In particular these statistics depend on $\rho$ only through $\rho_W$.
\end{lemma}

\begin{proof}
The diagonal idempotents of a Jordan frame of $W$ are three nonzero orthogonal
idempotents of $\J$ with sum $e$, hence atoms, since $\tr e=3$. Every $x\in W$ is diagonalized
by such a frame, so $\tr x=\Tr\psi(x)$, and $\ip xy=\Tr(\psi(x)\psi(y))$ on $W$ because
$\psi(x\jp y)=\frac12(\psi(x)\psi(y)+\psi(y)\psi(x))$. In particular $\psi$ maps the atoms of
$\J$ lying in $W$ to rank-one projections. For
$x\ge0$ in $W$, $\ip{\rho_W}x=\ip\rho x\ge0$, and the cone of $W$ is self-dual for the
restricted trace form, so $\rho_W\ge0$; also $\tr\rho_W=\ip\rho e=1$. The subalgebra $W$ is
closed under $U_q$ for $q\in W$, and $\psi(U_ab)=\psi(a)\psi(b)\psi(a)$. So for every such word
$w=(q_1,\dots,q_m)$, $\theta(w)\in W$ and
\[
\Pr\nolimits_\rho(w)=\ip\rho{\theta(w)}=\ip{\rho_W}{\theta(w)}
=\Tr\bigl(\psi(\rho_W)E_w\bigr).
\qedhere
\]
\end{proof}

\subsection{Normal forms for three and four points}\label{app:A:normal}

Lemmas~\ref{lem:A:three} and~\ref{lem:A:normal} bring three and four atoms to normal form, and
Lemmas~\ref{lem:A:pairing} and~\ref{lem:A:Aform} compute the thirteen traces and $\Acal$ there.
Lemmas~\ref{lem:A:degenerate}--\ref{lem:A:generate} supply the cases of the proof of
Theorem~\ref{thm:fourpoint}, and Lemma~\ref{lem:A:window} that of Proposition~\ref{prop:windowdet}.

\leannote{route}{\leandecl{lemma_A_three}: automorphisms constructed in the development instead of the facts on $\Ffour$.}
\begin{lemma}[Three points]\label{lem:A:three}
For any atoms $p_1,p_2,p_3$ of $\J$ there is $g\in\Ffour$ with $gp_1=E_{11}$,
$gp_2\in\spn\{E_{11},E_{22}\}+F_3(\R_{\ge0})$, and $gp_3\in H_3(\C_i)$ with real nonnegative
slot-$31$ entry. The slot-$12$ entry of $gp_3$ may be taken with nonnegative coefficient of
$-i$.
\end{lemma}

\begin{proof}
\emph{The first two atoms.} First some $g\in\Ffour$ makes $gp_1$ and $gp_2$ real,
that is, $gp_k=w_kw_k^{\mathsf T}$ for real unit vectors $w_1,w_2\in\R^3$. For $0<o_{12}<1$ this is
Günaydin, Piron and Ruegg's two-point lemma~\cite[\S3, Lemma~3, pp.~74--75]{GPR1978}. In the
two remaining cases take $g_1\in\Ffour$ with $g_1p_1=E_{11}$ (F1). If $o_{12}=1$, then $p_2=p_1$ by the equality case of the Cauchy--Schwarz inequality, as
$\ip pp=\tr p=1$ for atoms, and $g=g_1$ will do. If
$o_{12}=0$, then $g_1p_2\in\J_0(E_{11})$ by Lemma~\ref{lem:set:support}, so
$g_1p_2=\frac12(E_{22}+E_{33})+t$ with $t$ in the traceless part of $\J_0(E_{11})$. Writing
$g_1p_2=\xi_2E_{22}+\xi_3E_{33}+F_1(x_1)$, the atom conditions give $\xi_2+\xi_3=1$ and
$\xi_2\xi_3=|x_1|^2$, so $\ip tt=\frac12(\xi_2-\xi_3)^2+2|x_1|^2=\frac12$, which is also the squared
norm of $s=\frac12(E_{22}-E_{33})$. By (F1) some $h$ in the stabilizer of $E_{11}$ takes $t$ to $s$,
and $g=hg_1$ gives $gp_1=E_{11}$ and $gp_2=E_{22}$. For a real orthogonal
matrix $O$, the map $x\mapsto OxO^{\mathsf T}$ is an automorphism of $\J$ (real entries associate
with everything, so the matrix products regroup). Write $w_2=B_0w_1+B_1n$ with $n\perp w_1$ a unit
vector and $B_1\ge0$; replacing $w_2$ by $-w_2$ makes $B_0\ge0$. This covers the coincident case
$B_1=0$ (choose any unit $n\perp w_1$) and the orthogonal case $B_0=0$. The orthogonal matrix $O$
with $Ow_1=(1,0,0)$ and $On=(0,1,0)$ sends $gp_1$ to $E_{11}$ and $gp_2$ to the dyad of
$(B_0,B_1,0)$, which lies in $\spn\{E_{11},E_{22}\}+F_3(\R_{\ge0})$. Let $K$ be the subgroup of
(F3), fixing the frame and $F_3(1)$; it fixes $p_1$ and $p_2$.

\emph{The third atom: slots $31$ and $23$.} Write $p_3$ with entries $\xi_k,x_k$. Using $K$, rotate $x_2$ to a nonnegative
real number. Then apply an automorphism of $\Oct$ entrywise, which fixes $p_1,p_2$ and the real
$x_2$, to rotate $\operatorname{Im}x_1$ into $\R_{\ge0}i$, so $x_1\in\C_i$.

\emph{The third atom: slot $12$.} If $\xi_3\ne0$, $(p_3^\#)_3=0$ gives $x_3=\overline{x_1x_2}/\xi_3\in\C_i$. If
$\xi_3=0$, the third row and column of $p_3$ vanish, and an entrywise automorphism rotates
$\operatorname{Im}x_3$ into $\R i$. In both cases $p_3\in H_3(\C_i)$.

Finally, the entrywise automorphism with $i\mapsto-i$ (from (F4))
fixes $p_1,p_2$ and the real slot $31$, keeps $p_3$ in $H_3(\C_i)$, and changes the sign of the
$i$-component of its slot $12$.
\end{proof}

Baez and Schwahn~\cite[Lemma~6, p.~9]{BaezSchwahn2026} show, by moving a frame to the standard
frame and then using the Peirce decomposition and $\Spin(8)$, that $\Ffour$ is transitive on the
complex subalgebras of $\J$, so every complex subalgebra has the form $g^{-1}H_3(\C_i)$ in which
the proof of Proposition~\ref{prop:three} produces $W$.

\leannote{route}{\leandecl{lemma_A_normal}, \leandecl{lemma_A_normal_nondegenerate}: automorphisms constructed in the development instead of the facts on $\Ffour$.}
\begin{lemma}[Four points]\label{lem:A:normal}
Let $p_A,p_B,p_C,p_D$ be atoms with $0<o_{AB}<1$, $o_{AC}>0$, $o_{AD}>0$. There is $g\in\Ffour$
with $gp_i=v_iv_i^\dagger$ for unit vectors of the form \eqref{eq:fp:normal}:
$v_A=(1,0,0)$, $v_B=(B_0,B_1,0)$, $v_C=(C_0,C_1+C_2i,C_3)$, $v_D=(D_0,X,Y)$ with
$B_0,B_1,C_0,D_0>0$, $C_2,C_3\ge0$, $X=x_0+x_1i+x_2j$, $Y=y_0+y_1i+y_2j+y_3\,ij+y_4\ell$, $x_2,y_4\ge0$.
If no two of four atoms coincide or are orthogonal, the hypotheses hold.
\end{lemma}

\begin{proof}
Apply Lemma~\ref{lem:A:three} to $p_A,p_B,p_C$ and take the vectors \eqref{eq:A:dyadvec}. For
$p_B$: $B_0=\sqrt{o_{AB}}>0$, $B_1=(p_B)_{12}/B_0\ge0$, and $B_1^2=(p_B)_{22}=1-o_{AB}>0$. For
$p_C$: $C_0=\sqrt{o_{AC}}>0$, the second entry is the conjugate of the slot-$12$ entry over $C_0$,
of the form $C_1+C_2i$ with $C_2\ge0$, and $C_3=(p_C)_{31}/C_0\ge0$. For $p_D$:
$D_0=\sqrt{o_{AD}}>0$ and $v_D=(D_0,X,Y)$ with arbitrary $X,Y\in\Oct$.

The automorphisms of $\Oct$ fixing $i$, applied entrywise, fix $p_A,p_B,p_C$, and one of them
rotates the part of $X$ in $\C_i^\perp$ to a nonnegative multiple of $j$. Those fixing $\Ha$
pointwise fix $p_A,p_B,p_C$ and $X$, and one of them rotates the part of $Y$ in $\Ha\ell$ to a
nonnegative multiple of $\ell$ (Section~\ref{app:A:F4}). An entrywise automorphism $\alpha$ maps
$vv^\dagger$ to $\alpha(v)\alpha(v)^\dagger$.

For the last sentence: if no pair coincides or is orthogonal, every $o_{ij}\in(0,1)$, since
$o_{ij}=1$ iff $p_i=p_j$ and $o_{ij}=0$ iff $p_i\jp p_j=0$ (Lemma~\ref{lem:set:support}).
\end{proof}

In the normal form three of the atoms are complex and the fourth is an octonionic dyad. The next
lemma pairs such a dyad with complex matrices through a complex Hermitian form on $\Oct$. Besides
conjugation reversal it uses two rules valid for all octonions, $\operatorname{Re}(xy)=\operatorname{Re}(yx)$
and $\operatorname{Re}((xy)z)=\operatorname{Re}(x(yz))$. For the second, $[x,y,z]=[\operatorname{Im}x,
\operatorname{Im}y,\operatorname{Im}z]$, and for imaginary $x,y,z$ conjugation reversal gives
$\overline{[x,y,z]}=[z,y,x]=-[x,y,z]$. So the real part of a product of three octonions needs no
brackets, and $\ip{xy}z=\operatorname{Re}(x(y\bar z))=\ip x{z\bar y}$.

\leannote{formal}{\leandecl{ComplexDyad.hermitian_pairing}, \leandecl{ComplexDyad.projection_eq_Q} and \leandecl{ComplexDyad.matrix_coefficient} give the three pairing identities.}
\begin{lemma}[An octonionic dyad against complex matrices]\label{lem:A:pairing}
For $x,y\in\Oct$ let $h(x,y)\in\C_i$ be the $\C_i$-component of $x\bar y$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If two of $x,y,z\in\Oct$ lie in $\C_i$, then $[x,y,z]=0$.
\item $h(x,y)=\ip xy+\ip x{iy}\,i$, and for $\lambda\in\C_i$:
$h(\lambda x,y)=\lambda h(x,y)$, $h(x,\lambda y)=h(x,y)\bar\lambda$, $h(y,x)=\overline{h(x,y)}$ and
$h(x,x)=|x|^2$. So $h$ is the Hermitian form of the complex structure of left multiplication by
$i$, which preserves $\C_i^\perp$.
\item For $v\in\Oct^3$ the trace-orthogonal projection of $vv^\dagger$ onto $H_3(\C_i)$ is the
complex Hermitian matrix $Q(v)=\bigl(h(v_k,v_l)\bigr)_{k,l}$. For $a,b\in\C_i^3$, with
$\alpha=a^\dagger v=\sum_k\bar a_kv_k$ and $\beta=b^\dagger v$ in $\Oct$, one has
$b^\dagger Q(v)\,a=h(\beta,\alpha)$.
\item Let moreover $c\in\C_i^3$, $\gamma=c^\dagger v$, $p_a=aa^\dagger$, $p_b=bb^\dagger$,
$p_c=cc^\dagger$ and $\lambda_{ab}=a^\dagger b\in\C_i$. Then
\begin{gather*}
\ip{vv^\dagger}{p_a}=|\alpha|^2,\qquad
\ip{vv^\dagger}{p_a\jp p_b}=\operatorname{Re}\bigl(\bar\alpha\,\lambda_{ab}\,\beta\bigr),\\
\ip{vv^\dagger}{(p_a\jp p_b)\jp p_c}=\tfrac12\operatorname{Re}\bigl(\bar\alpha\,\lambda_{ab}\lambda_{bc}\,\gamma
+\bar\beta\,\lambda_{ba}\lambda_{ac}\,\gamma\bigr).
\end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Write the two arguments in $\C_i$ as $\lambda+\mu i$ and $\lambda'+\mu'i$ with real
coefficients. The associator is trilinear, vanishes when an argument is real, and is
alternating, so $[x,y,z]$ is $\mu\mu'$ times an associator with two arguments equal to $i$,
which is zero.

(b) The real part of $x\bar y$ is $\ip xy$, and its $i$-component is
$\ip{x\bar y}{i}=\ip x{iy}$. Left multiplication $L_i$ is orthogonal, as the norm is
multiplicative, and $L_i^2=-1$ by alternativity, so $L_i$ is skew: $\ip{ix}y=-\ip x{iy}$ and
$\ip{ix}{iy}=\ip xy$. Hence $h(ix,y)=i\,h(x,y)$ and $h(y,x)=\overline{h(x,y)}$; the rule for
$h(x,\lambda y)$ follows from these two. Since $\C_i\C_i^\perp\subseteq\C_i^\perp$, $L_i$ preserves
$\C_i^\perp$.

(c) The trace form is $\ip XY=\sum_{k,l}\operatorname{Re}(X_{kl}\overline{Y_{kl}})$
(Section~\ref{app:A:alb}). For $Y\in H_3(\C_i)$ each $Y_{kl}$ lies in $\C_i$, so
$\operatorname{Re}(v_k\bar v_l\,\overline{Y_{kl}})=\operatorname{Re}(h(v_k,v_l)\overline{Y_{kl}})$.
By (b), $Q(v)$ is a complex Hermitian matrix, so it is the projection. By (b) again,
$\sum_{k,l}\bar b_k\,h(v_k,v_l)\,a_l=h\bigl(\sum_k\bar b_kv_k,\sum_l\bar a_lv_l\bigr)=h(\beta,\alpha)$.

(d) On $H_3(\C_i)$ the trace form is $\ip XY=\operatorname{Re}\Tr(XY)$, and for $\kappa\in\C_i$ the
Hermitian part $H$ of $\kappa ab^\dagger$ satisfies $\operatorname{Re}\Tr(Q(v)H)=
\operatorname{Re}(\kappa\,b^\dagger Q(v)a)$. By (c) this is $\operatorname{Re}(\kappa\,h(\beta,\alpha))
=\operatorname{Re}(\kappa\beta\bar\alpha)=\operatorname{Re}(\bar\alpha\kappa\beta)$, since
$\operatorname{Re}(\kappa z)$ depends only on the $\C_i$-component of $z$. In complex matrices
$p_ap_b=\lambda_{ab}\,ab^\dagger$ and $(p_ap_b)^\dagger=p_bp_a$, so $p_a$, $p_a\jp p_b$ and
$(p_a\jp p_b)\jp p_c=\frac14(p_ap_bp_c+p_bp_ap_c+p_cp_bp_a+p_cp_ap_b)$ are the Hermitian parts of
$aa^\dagger$, $\lambda_{ab}ab^\dagger$ and
$\frac12(\lambda_{ab}\lambda_{bc}ac^\dagger+\lambda_{ba}\lambda_{ac}bc^\dagger)$; also
$h(\alpha,\alpha)=|\alpha|^2$.
\end{proof}

\leannote{route}{(a), (b): \leandecl{sparseFourConfigOct_traces}, \leandecl{sparseFourConfigOct_signedGram}. (c), (d): \leandecl{ComplexDyad.invariant_eq_delta}, \leandecl{ComplexDyad.delta_eq_associator}, \leandecl{ComplexDyad.projected_normal_form}. Lean proves the second associator identity by coordinates.}
\begin{lemma}[The normal-form identity]\label{lem:A:Aform}
Let $B_0,B_1,C_0,C_1,C_2,C_3,D_0\in\R$ and $X,Y\in\Oct$ be arbitrary, let $v_A,\dots,v_D$ be the
vectors \eqref{eq:fp:normal} (not necessarily of unit length), $p_i=v_iv_i^\dagger$, and let
$o,R,t$ be the thirteen traces of Definition~\ref{def:traces} computed with the Jordan product of
$\J$. Put $z=C_1+C_2i$,
\[
g_1=B_0C_0+B_1z,\qquad g_2=B_0D_0+B_1X,\qquad g_3=C_0D_0+\bar zX+C_3Y,
\]
the \emph{edge amplitudes} of $BC$, $BD$ and $CD$ in this order, and $u_k=\operatorname{Im}g_k$. Write $X=X_c+X_\perp$, $Y=Y_c+Y_\perp$ with $X_c,Y_c\in\C_i$ and
$X_\perp,Y_\perp\in\C_i^\perp$, let $h$ be the Hermitian form of Lemma~\ref{lem:A:pairing}, and put
$\delta=|X_\perp|^2|Y_\perp|^2-|h(X_\perp,Y_\perp)|^2$.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item The traces are
\begin{equation}\label{eq:fp:traceids}
\begin{gathered}
o_{AB}=B_0^2,\quad o_{AC}=C_0^2,\quad o_{AD}=D_0^2,\\
o_{BC}=|g_1|^2,\quad o_{BD}=|g_2|^2,\quad o_{CD}=|g_3|^2,\\
R_{ABC}=B_0C_0\operatorname{Re}g_1,\quad R_{ABD}=B_0D_0\operatorname{Re}g_2,\\
R_{ACD}=C_0D_0\operatorname{Re}g_3,\\
R_{BCD}=\operatorname{Re}\bigl((g_1g_3)\bar g_2\bigr),\\
\omega_1=C_0D_0\operatorname{Re}(g_1\bar g_2),\quad
\omega_2=B_0D_0\operatorname{Re}(g_1g_3),\\
\omega_3=B_0C_0\operatorname{Re}(g_2\bar g_3).
\end{gathered}
\end{equation}
\item Where $B_0,C_0,D_0>0$, the matrix $G$ and the number $s$ of \eqref{eq:fp:Acal} are
$G=(\ip{u_k}{u_l})$ and $s=\ip{u_1\times u_3}{u_2}$.
\item $\Acal(o,R,t)=B_0^2B_1^4\,C_0^2C_2^2C_3^2\,D_0^2\,\delta$, an identity of polynomials over $\Q$
in $23$ real variables, and $\delta=\frac14|[i,X,Y]|^2$ for all $X,Y\in\Oct$. If $X,Y\in\Ha$, then $\delta=0$; if $X,Y$ have the shape of
\eqref{eq:fp:normal}, then $\delta=x_2^2y_4^2=\frac14|[i,X,Y]|^2$.
\item The trace-orthogonal projection of $p_D$ onto $H_3(\C_i)$ is
\[
\sigma=uu^\dagger+\begin{pmatrix}0&0&0\\0&|X_\perp|^2&h(X_\perp,Y_\perp)\\
0&h(Y_\perp,X_\perp)&|Y_\perp|^2\end{pmatrix},\qquad u=(D_0,X_c,Y_c),
\]
and $N(\sigma)=D_0^2\,\delta$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The vectors $v_A,v_B,v_C$ have entries in $\C_i$, with $v_A^\dagger v_B=B_0$,
$v_A^\dagger v_C=C_0$ and $v_B^\dagger v_C=g_1$, so Lemma~\ref{lem:A:pairing}(d) with $v=v_B$ and
$v=v_C$ gives $o_{AB}$, $o_{AC}$, $o_{BC}$ and $R_{ABC}=\operatorname{Re}(C_0B_0g_1)$. By
associativity of the trace form the other nine traces pair $p_D$ with elements of $H_3(\C_i)$:
$o_{xD}=\ip{p_D}{p_x}$, $R_{xyD}=\ip{p_D}{p_x\jp p_y}$, and $t_1$, $t_2$, $t_3$ are the pairings of
$p_D$ with $(p_A\jp p_B)\jp p_C$, $(p_A\jp p_C)\jp p_B$, $(p_B\jp p_C)\jp p_A$.
Lemma~\ref{lem:A:pairing}(d) with $v=v_D$, $v_A^\dagger v_D=D_0$, $v_B^\dagger v_D=g_2$ and
$v_C^\dagger v_D=g_3$ gives the remaining transition probabilities and shape invariants, with
$R_{BCD}=\operatorname{Re}(\bar g_2g_1g_3)$, and
\begin{align*}
2t_1&=B_0D_0\operatorname{Re}(g_1g_3)+B_0C_0\operatorname{Re}(\bar g_2g_3),\qquad
2t_2=C_0D_0\operatorname{Re}(\bar g_1g_2)+B_0C_0\operatorname{Re}(\bar g_3g_2),\\
2t_3&=C_0D_0\operatorname{Re}(\bar g_2g_1)+B_0D_0\operatorname{Re}(\bar g_3\bar g_1).
\end{align*}
Since $\operatorname{Re}(\bar pq)=\operatorname{Re}(p\bar q)$ and
$\operatorname{Re}(\bar p\bar q)=\operatorname{Re}(qp)$, the combinations
$\omega_1=t_2+t_3-t_1$, $\omega_2=t_1+t_3-t_2$, $\omega_3=t_1+t_2-t_3$ are as stated.

(b) Write $g_k=r_k+u_k$ with $r_k$ real. Here $(a,b,c)=(B_0,C_0,D_0)$, so
by (a) the numbers $R_{ABC}/ab$, $R_{ABD}/ac$, $R_{ACD}/bc$ in
\eqref{eq:A:G} below (Appendix~\ref{app:A:Acal}) are $r_1,r_2,r_3$. Since $uv=-\ip uv+u\times v$ for imaginary $u,v$,
$\operatorname{Re}(g_k\bar g_l)=r_kr_l+\ip{u_k}{u_l}$ and $\operatorname{Re}(g_kg_l)=r_kr_l-\ip{u_k}{u_l}$,
so the entries of $G$ are $\ip{u_k}{u_l}$. Expanding in real and imaginary parts,
$R_{BCD}=\operatorname{Re}((g_1g_3)\bar g_2)=r_1r_2r_3+r_1G_{23}+r_3G_{12}-r_2G_{13}+\ip{u_1\times u_3}{u_2}$,
and the formula for $s$ in \eqref{eq:A:G} leaves $s=\ip{u_1\times u_3}{u_2}$.

(c) On the open set $B_0,C_0,D_0>0$, apply the Harvey--Lawson identity
\eqref{eq:A:HL} to $(u_1,u_3,u_2)$. By (b) its Gram determinant is $\det G$ and
its alternating three-form is $s$. Real parts drop out of an associator, and $z,X$ generate an
associative subalgebra containing $\bar zX$ by (F5). So \eqref{eq:fp:Acal} gives
\[
\begin{aligned}
4\Acal&=B_0^2C_0^2D_0^2\,|[g_1,g_3,g_2]|^2,\\
[g_1,g_3,g_2]&=B_1^2\bigl([z,\bar z X,X]+C_3[z,Y,X]\bigr)
             =-B_1^2C_2C_3[i,X,Y].
\end{aligned}
\]
The resulting equality for $\Acal$ is polynomial in the seven real coordinates and the
sixteen components of $X,Y$, so it extends to all their values.

Put $x=X_\perp$, $y=Y_\perp$. Lemma~\ref{lem:A:pairing}(a) gives $[i,X,Y]=[i,x,y]$.
Since $x,y\perp i$, the first row of the Gram matrix of $(i,x,y)$ is $(1,0,0)$
and $i\times x=ix$. Thus \eqref{eq:A:HL} gives
\[
\tfrac14|[i,x,y]|^2=|x|^2|y|^2-\ip xy^2-\ip{ix}y^2
                    =|x|^2|y|^2-|h(x,y)|^2=\delta .
\]
The associator vanishes when $X,Y\in\Ha$. In the normal form \eqref{eq:fp:normal},
$[i,X,Y]=x_2y_4[i,j,\ell]=2x_2y_4(ij)\ell$, which gives the stated square.

(d) By Lemma~\ref{lem:A:pairing}(c), $\sigma=\bigl(h(v_k,v_l)\bigr)$ for $v=v_D$. As
$\C_i\C_i^\perp+\C_i^\perp\C_i\subseteq\C_i^\perp$, $h(c+x,c'+y)=c\bar c'+h(x,y)$ for
$c,c'\in\C_i$ and $x,y\in\C_i^\perp$, which gives the displayed form of $\sigma$. On $H_3(\C_i)$,
$N$ is the determinant. The first row of $\sigma$ is $D_0u^\dagger$, and subtracting multiples of it from the
other rows leaves the lower block, of determinant $\delta$; so $N(\sigma)=D_0^2\delta$ for $D_0\ne0$,
and for all $D_0$ by continuity.
\end{proof}

\leannote{formal}{\leandecl{lemma_A_degenerate}.}
\begin{lemma}[Degenerate pairs]\label{lem:A:degenerate}
If two of four atoms coincide or are orthogonal, the four atoms lie in a common quaternionic
subalgebra of $\J$.
\end{lemma}

\begin{proof}
\emph{Coincident pair.} At most three distinct atoms remain; by Lemma~\ref{lem:A:three} they lie
in $g^{-1}H_3(\C_i)\subset g^{-1}H_3(\Ha)$.

\emph{Orthogonal pair.} Call the pair $p_A,p_B$. By (F1) take $p_A=E_{11}$. Then
$p_B\in\J_0(E_{11})$ (Lemma~\ref{lem:set:support}), so $p_B=\frac12(E_{22}+E_{33})+y$ with $y$
traceless in the $23$ block and $\ip yy=\frac12$; by (F1) rotate $y$ to $\frac12(E_{22}-E_{33})$, so
$p_B=E_{22}$. The frame stabilizer fixes both.

Now make $p_C$ real. If $(p_C)_{11}\ne0$: by (F2) make its slot $12$ real, by (F3) its slot $31$,
and then $(p_C^\#)_1=0$ makes slot $23$ real. If $(p_C)_{11}=0\ne(p_C)_{22}$: the first row and
column vanish, and (F2) makes slot $23$ real. If both vanish, $p_C=E_{33}$.

Finally, $p_D=vv^\dagger$ for the analogue of \eqref{eq:A:dyadvec} built from a nonzero
diagonal entry of $p_D$; this $v$ has one real entry and at most two octonion entries. By (F5)
they lie in a quaternion subalgebra $\Ha'$, so $p_A,\dots,p_D$ lie in the quaternionic
subalgebra $H_3(\Ha')$ (Section~\ref{app:A:F4}).
\end{proof}

\leannote{formal}{\leandecl{lemma_A_zero_quaternionic_normal_form}, \leandecl{lemma_A_zero_of_factor}, \leandecl{lemma_A_zero_of_quat}; the last, a converse, assumes a trace-preserving identification of the quaternionic subalgebra.}
\begin{lemma}[The zero set]\label{lem:A:zero}
\leavevmode
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item Any four atoms of the standard $H_3(\Ha)\subset\J$ are mapped by a trace-preserving Jordan
automorphism of $H_3(\Ha)$ to the dyads of $v_A=(1,0,0)$, $v_B=(B_0,B_1,0)$,
$v_C=(C_0,C_1+C_2i,C_3)$ and $v_D=(D_0,X,Y)$ with $B_0,B_1,C_0,C_3,D_0\ge0$ real, $C_1,C_2$ real and
$X,Y\in\Ha$ arbitrary.
\item In the situation of Lemma~\ref{lem:A:normal}, if $C_2C_3x_2y_4=0$, the four atoms lie in a
common quaternionic subalgebra.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Unitaries $U$ of $\Ha^3$ act on $H_3(\Ha)$ by $x\mapsto UxU^*$, a trace-preserving Jordan
automorphism, and a dyad $ww^*$ does not change under $w\mapsto wq$ for a unit quaternion $q$.
Let $w_A,\dots,w_D$ be unit vectors. A unitary maps $w_A$ to $(1,0,0)$. After a right phase the
first entry of $w_B$ is real and nonnegative, and a unitary of the last two coordinates makes
$w_B=(B_0,B_1,0)$. A right phase makes the first entry of $w_C$ real and nonnegative, and
$\mathrm{diag}(1,1,r)$ with $|r|=1$ its third entry. The unitary $qI$ acts by $x\mapsto qx\bar q$
entrywise, fixes real entries and rotates the imaginary part of the second entry of $w_C$ into
$\R i$. A right phase makes the first entry of $w_D$ real and nonnegative.

(b) If $x_2=0$, then $X\in\C_i$ and all entries lie in the subalgebra generated by $i$ and $Y$;
if $y_4=0$, they lie in $\Ha$; if $C_2=0$, the first three vectors are real and the entries lie
in the subalgebra generated by $X$ and $Y$. In each case (F5) gives a quaternion subalgebra
$\Ha'$ with all four atoms in $H_3(\Ha')$.

Let $C_3=0$, and let $c$ be the support of $p_A+p_B$, the spectral projection onto its nonzero
eigenvalues; automorphisms map supports to supports. In the normal form $gp_A+gp_B=E_{11}+
v_Bv_B^\dagger$ with $B_1>0$ is a positive element of rank two in the $12$ block, so
$gc=E_{11}+E_{22}$, and $gp_C\le gc$ because the third entry of $v_C$ vanishes; hence $p_C\le c$.
The hypotheses of Lemma~\ref{lem:A:normal} are symmetric in $C,D$.
Apply it to $(A,B,D,C)$, giving $g'$. Then $g'p_A=E_{11}$,
$g'p_B=v_B'v_B'^\dagger$ with $v'_B=(B_0',B_1',0)$, $B_1'>0$, and $g'p_D\in H_3(\C_i)$. As before
$g'c=E_{11}+E_{22}$.

Therefore $g'p_C\le E_{11}+E_{22}$, and its dyad vector \eqref{eq:A:dyadvec} has the form
$(C_0',X',0)$. All entries of the four new vectors lie in the subalgebra generated by $i$ and
$X'$, and (F5) concludes.
\end{proof}

\leannote{formal}{\leandecl{lemma_A_generate_three}, \leandecl{lemma_A_generate_four}.}
\begin{lemma}[Generation]\label{lem:A:generate}
In the situation of Lemma~\ref{lem:A:normal}:
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item if $C_2C_3\ne0$, then $gp_A,gp_B,gp_C$ generate $H_3(\C_i)$,
where $g$ is the normalizing automorphism of Lemma~\ref{lem:A:normal};
\item if moreover $x_2y_4\ne0$, then $p_A,\dots,p_D$ generate $\J$.
\end{enumerate}
\end{lemma}

\begin{proof}
Apply $g$ and write $p_r$ for the normalized atoms. Let $B$ be the unital subalgebra
they generate. For an idempotent $c\in B$ the Peirce projections
$U_c$, $U_{e-c}$ and $4L_c(\id-L_c)$ are polynomials in $L_c$, so $B$ contains the Peirce
components of its elements with respect to $c$; once $E_{11},E_{22},E_{33}\in B$, it contains
by Lemma~\ref{lem:A:slots}(b) their diagonal and slot components.

(a) $B\ni E_{11}$, and $p_B$ has diagonal $(B_0^2,B_1^2,0)$ and slot $12$ equal to $B_0B_1$.
Its Peirce components with respect to $E_{11}$ are $B_0^2E_{11}$, $F_3(B_0B_1)$ and
$U_{e-E_{11}}p_B=B_1^2E_{22}$. So $E_{22}\in B$, $E_{33}=e-E_{11}-E_{22}\in B$ and $F_3(1)\in B$.
The slots of $p_C$ give $F_2(C_0C_3)$, hence $F_2(1)$, and $F_3(C_0(C_1-C_2i))$, hence $F_3(i)$.
Now $F_1(1)=2F_2(1)\jp F_3(1)$ supplies the last real slot unit. By
Lemma~\ref{lem:A:slots}(c) the coefficient $i$ in slot $12$ transfers to every slot.
Hence the coefficient algebra $S$ contains $\C_i$, so $H_3(\C_i)\subseteq B$.
Equality holds as all three atoms lie in $H_3(\C_i)$.

(b) The slot $12$ of $p_D$ is $D_0\bar X$; subtracting its $\C_i$-part gives
$F_3(-D_0x_2j)\in B$, and $D_0x_2\ne0$, so $j\in S$ and $\Ha\subseteq S$. The slot $31$ of $p_D$ is $D_0Y$; subtracting its
$\Ha$-part gives $F_2(D_0y_4\ell)\in B$, so $\ell\in S$. Since $i,j,\ell$ generate $\Oct$,
$S=\Oct$ and $B=\J$.
\end{proof}

\leannote{formal}{\leandecl{paperWindowTriangle_a}, \leandecl{paperWindowTriangle_b}, \leandecl{paperWindowTriangle_c}.}
\begin{lemma}[Triangles in the normal form]\label{lem:A:window}
Let $p_1,p_2,p_3,p_4$ be atoms of $\J$ and $\Delta_W=\Delta_W(p_1,p_2,p_3)$ as in
Section~\ref{sec:fp:inv}.
\begin{enumerate}[label=(\alph*),leftmargin=2em]
\item If no two of $p_1,p_2,p_3$ coincide or are orthogonal and $p_4$ is not orthogonal to all
of them, then after relabelling $p_1,p_2,p_3$ so that $\ip{p_1}{p_4}>0$,
Lemma~\ref{lem:A:normal} applies to $(p_1,p_2,p_3,p_4)$ in the roles of $(A,B,C,D)$, and in that
normal form $\Delta_W=B_0^2B_1^4C_0^2C_2^2C_3^2$.
\item If $\Delta_W\ne0$, the hypotheses of (a) hold, so $0<o_{ij}<1$ for distinct $i,j\le3$; moreover
$W=\Jord\langle e,p_1,p_2,p_3\rangle$ satisfies $gW=H_3(\C_i)$ for the element $g\in\Ffour$ of
Lemma~\ref{lem:A:normal} in (a), so $W$ is a complex subalgebra, and $P_{gW}g=gP_W$.
\item If $\Delta_W=0$, then $\Acal(p_1,p_2,p_3,p_4)=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
(b), first part. If two atoms coincide, say $p_1=p_2$, then $R_{123}=o_{13}$, so the first
factor of $\Delta_W$ is $N(p_1+p_2+p_3)=1-1-2o_{13}+2o_{13}=0$.
If two are orthogonal, their Jordan product vanishes (Lemma~\ref{lem:set:support}),
so $R_{123}=0$ and the second factor $o_{12}o_{23}o_{31}-R_{123}^2$ vanishes. So
$\Delta_W\ne0$ forces $0<o_{ij}<1$ for distinct $i,j\le3$. Moreover $p_1+p_2+p_3\ge0$ has $N\ne0$, hence is invertible,
so $p_4$ is not orthogonal to all three.

(a) $\Delta_W$ and $W$ are symmetric in
$p_1,p_2,p_3$, so it may be assumed that $\ip{p_1}{p_4}>0$. Lemma~\ref{lem:A:normal} applies to
$(p_1,p_2,p_3,p_4)$ in the roles of $(A,B,C,D)$. The first three vectors have entries in $\C_i$,
so the traces of the triple are those of complex unit vectors: $N(p_1+p_2+p_3)=
|\det(v_1,v_2,v_3)|^2=B_1^2C_3^2$, and $o_{12}o_{23}o_{31}-R_{123}^2$ is the squared imaginary
part of $\langle v_1|v_2\rangle\langle v_2|v_3\rangle\langle v_3|v_1\rangle=B_0C_0(B_0C_0+B_1C_1
+B_1C_2i)$. Hence
\[
\Delta_W=B_0^2B_1^4\,C_0^2C_2^2C_3^2 .
\]

(b), second part. As $\Delta_W\ne0$, the formula of (a) gives $C_2C_3\ne0$, and
Lemma~\ref{lem:A:generate}(a) shows that $gp_1,gp_2,gp_3$ generate
$H_3(\C_i)$, so $gW=H_3(\C_i)$. The automorphism $g$ is orthogonal, so $P_{gW}g=gP_W$, and $g$
preserves $N$.

(c) If two of $p_1,p_2,p_3$ coincide or are orthogonal, or $p_4$ is
orthogonal to all three, Lemma~\ref{lem:A:degenerate} and Theorem~\ref{thm:fourpoint}(ii) give
$\Acal=0$. Otherwise, since $\Acal$ is symmetric (Appendix~\ref{app:A:Acal}), relabel so that $\ip{p_1}{p_4}>0$; then the formula of (a) holds in the
normal form, so $C_2C_3=0$ and $\Acal=0$ by Lemma~\ref{lem:A:Aform}(c).
\end{proof}
\subsection{The trace relation}\label{app:A:tracerel}

In the identity $24e_4=s_1^4-6s_1^2s_2+3s_2^2+8s_1s_3-6s_4=0$ of the proof of
Proposition~\ref{prop:fp:tracerel}, with $x=\sum_i\lambda_ip_i$ and $s_k=\tr(x^k)$,
compare the coefficients of $\lambda_A\lambda_B\lambda_C\lambda_D$; terms containing a
square $\lambda_i^2$ do not contribute. Since $\tr p_i=1$, $s_1=\sum\lambda_i$ and
$s_2=\sum\lambda_i^2+2\sum_{i<j}\lambda_i\lambda_jo_{ij}$. In $s_3=\tr(x\jp x^2)$ the
coefficient of $\lambda_i\lambda_j\lambda_k$, for distinct labels, is $6R_{ijk}$ by
associativity of the trace form. In $s_4=\ip{x^2}{x^2}$ only the cross terms
$2\lambda_i\lambda_jp_i\jp p_j$ of $x^2$ contribute, each pairing of $\{A,B,C,D\}$ twice, giving
$8(t_1+t_2+t_3)$. The coefficients of the other products are $24$ ($s_1^4$),
$4\sum_{i<j}o_{ij}$ ($s_1^2s_2$), $8(o_{AB}o_{CD}+o_{AC}o_{BD}+o_{AD}o_{BC})$ ($s_2^2$) and
$6\sum R$ ($s_1s_3$). So
$0=24-24\sum o_{ij}+24\sum_\pi o\,o+48\sum R-48\sum t$, which is \eqref{eq:fp:tracerel}.

\subsection{The four-point invariant in full}\label{app:A:Acal}

\paragraph{The compact form.} For $o_{AB}o_{AC}o_{AD}>0$ put
$(a,b,c)=(\sqrt{o_{AB}},\sqrt{o_{AC}},\sqrt{o_{AD}})$ and
$(r_1,r_2,r_3)=(R_{ABC}/ab,R_{ABD}/ac,R_{ACD}/bc)$.
The formula $\Acal=a^2b^2c^2(\det G-s^2)$ of \eqref{eq:fp:Acal} uses
\begin{equation}\label{eq:A:G}
\begin{gathered}
G=\begin{pmatrix}o_{BC}-r_1^2& \omega_1/bc-r_1r_2& r_1r_3-\omega_2/ac\\
\omega_1/bc-r_1r_2& o_{BD}-r_2^2& \omega_3/ab-r_2r_3\\
r_1r_3-\omega_2/ac&\omega_3/ab-r_2r_3& o_{CD}-r_3^2\end{pmatrix},\\
s=R_{BCD}-r_1r_2r_3+r_2G_{13}-r_1G_{23}-r_3G_{12}.
\end{gathered}
\end{equation}

\paragraph{Proof of \eqref{eq:fp:Acal}.}
First take all six overlaps positive. The sixteen terms of \eqref{eq:A:Acal52}
are the Fricke polynomial in Section~\ref{sec:fp:tetra} with its denominators
cleared. To see the coefficients, put $P=\prod_e o_e$, where $e$ runs over
the six edges. A face $F$ has weight $u_F=(\prod_{e\subset F}o_e)^{1/2}$, and
a pair $q=\{e,e'\}$ of opposite edges has weight $v_q=(\prod_{f\notin q}o_f)^{1/2}$.
The normalized face variables are $c_F=R_F/u_F$. The variable for $q$ is
$K_q=\omega_q/v_q$, with $\omega_q=t_1+t_2+t_3-2t_q$ and the pairs numbered
$AB|CD,AC|BD,AD|BC$.

In this notation the Fricke expression for $\Dtet$ in Section~\ref{sec:fp:tetra} is
\[
 1-\sum_Fc_F^2-\sum_q K_q^2-4\prod_Fc_F-2\prod_q K_q
 +2\sum_e c_Fc_{F'}K_q ,
\]
where in the last sum $F,F'$ meet along $e$ and $q$ contains $e$.
Multiplying by $P$, the constant gives $P$. The face and crossing
squares give $-R_F^2\prod_{e\not\subset F}o_e$ and $-o_eo_{e'}\omega_q^2$.
Since $\prod_Fu_F=\prod_qv_q=P$, the two products of all faces and all
crossings give $-4\prod_FR_F$ and $-2\prod_q\omega_q$. The faces $F,F'$ through
$e$ satisfy $u_Fu_{F'}=o_ev_q$, so their mixed term is
$2o_{e'}\omega_qR_FR_{F'}$. These are all the monomials of \eqref{eq:A:Acal52}.
Their incidence description proves invariance under all $24$ relabellings and
gives $P\Dtet=\Acal$ for independent trace variables.

For the determinant in \eqref{eq:fp:Acal} take base $A$ and order $B,C,D$.
The edges in cyclic order are $BC,CD,DB$. Write
$(d_1,d_2,d_3)=(\sqrt{o_{BC}},\sqrt{o_{CD}},\sqrt{o_{BD}})$.
Cancelling these factors in the face and crossing variables gives
\[
\begin{aligned}
 (d_1c_1,d_2c_2,d_3c_3,d_1d_2d_3c_4)&=(r_1,r_3,r_2,R_{BCD}),\\
 (d_1d_2 K_{12},d_2d_3 K_{23},d_3d_1 K_{31})
 &=(\omega_2/ac,\omega_3/ab,\omega_1/bc).
\end{aligned}
\]
Since $M_{ii}=1-c_i^2$ and $M_{ij}=c_ic_j-K_{ij}$ for $i\ne j$,
the scaled entries $d_id_jM_{ij}$ are those of $G$ in the order $(1,3,2)$
with its last row and column negated. For example,
$d_2d_3M_{23}=r_3r_2-\omega_3/ab=-G_{23}$.
Thus $M=TG'T$ for $G'$ in that order and
$T=\operatorname{diag}(d_1^{-1},d_2^{-1},-d_3^{-1})$.
With $S=c_1c_2c_3-c_1M_{23}-c_2M_{13}-c_3M_{12}$ from \eqref{eq:fp:D},
these entries give
\[
 d_1d_2d_3(c_4-S)
 = R_{BCD}-r_1r_2r_3-r_1G_{23}-r_3G_{12}+r_2G_{13}=s .
\]
It follows that $P\Dtet=a^2b^2c^2(\det G-s^2)$. With $a,b,c>0$ this last
expression and $\Acal$ are polynomials in the other three overlaps, so their
equality on the positive octant proves \eqref{eq:fp:Acal} for all their values.
$\Ffour$-invariance holds because the traces are
invariant, and each monomial contains each atom three times.
\section{Proofs for Sections~\ref{sec:set} and~\ref{sec:bri}}\label{app:bri}

\subsection{Theorem~\ref{thm:ideal}(b): ideal tests on a Hilbert space}
\label{app:bri:ideal}

Let $\mathcal S_1$ be the real space of
self-adjoint trace-class operators on $\Hil$ (over $\mathbb K=\R$, $\C$ or $\Ha$) and $(T_1,T_0)$ positive real-linear maps on
$\mathcal S_1$ with $\Tr(T_1X+T_0X)=\Tr X$ ($\Tr$ the real trace of Section~\ref{sec:set:ideal}).
For $X\ge0$, $0\le\Tr T_1X\le\Tr X$; writing $X=X_+-X_-$ gives
$\|T_1X\|_1\le\Tr T_1X_++\Tr T_1X_-\le\|X\|_1$. So for each bounded self-adjoint $G$ the
functional $X\mapsto\Tr(G\,T_1X)$ is bounded in trace norm, and by the duality between
self-adjoint trace-class and bounded self-adjoint operators there is a unique bounded
self-adjoint $T_1^*(G)$ with $\Tr(T_1^*(G)X)=\Tr(G\,T_1X)$ for all $X\in\mathcal S_1$. (Over $\R$
and $\Ha$ as over $\C$: the bounded symmetric real bilinear form
$(\xi,\eta)\mapsto\tfrac12\Tr\bigl(G\,T_1(|\xi\rangle\langle\eta|+|\eta\rangle\langle\xi|)\bigr)$
has the form $\operatorname{Re}\langle\xi,Y\eta\rangle$ for a bounded self-adjoint
real-linear $Y$. Simultaneous right multiplication of $\xi,\eta$ by a unit scalar
leaves the form unchanged, so $Y$ commutes with that multiplication and is
$\mathbb K$-linear. Finite-rank operators are trace-norm dense.) The map $T_1^*$ is positive: for $G\ge0$ and a
unit vector $\xi$, $\operatorname{Re}\langle\xi,T_1^*(G)\xi\rangle=\Tr\bigl(G\,T_1(|\xi\rangle
\langle\xi|)\bigr)\ge0$. Put $A=T_1^*(1)$; the same construction for $T_0$ gives
$1-A=T_0^*(1)\ge0$, so $0\le A\le1$.

\emph{Step 1: $A$ is a projection.} Let $P,Q,R$ be the spectral projections of $A$ for
$\{1\}$, $\{0\}$ and $(0,1)$. For a density operator $\varrho$,
$\Tr(\varrho(1-A))=\|(1-A)^{1/2}\varrho^{1/2}\|_2^2$ vanishes iff
$\operatorname{ran}\varrho\subseteq\ker(1-A)=\operatorname{ran}P$. So $F_1$ is the set of
density operators supported in $P$, and $F_0$ those supported in $Q$. If $R\neq0$, a unit
vector $\xi\in\operatorname{ran}R$ gives the state $|\xi\rangle\langle\xi|$ and the effect
$R$. This effect has value one in that state and zero on both faces, violating (Sh).
So $R=0$ and $A=P$.

\emph{Step 2: $T_1$ factors through the compression by $P$.} Write $P^\perp=1-P$. Let $G$ be
bounded self-adjoint with $0\le G\le t1$, and $Y=T_1^*(G)$. Then $0\le Y\le tA=tP$. For
$\xi\in\operatorname{ran}P^\perp$, $0\le\operatorname{Re}\langle\xi,Y\xi\rangle\le
t\operatorname{Re}\langle\xi,P\xi\rangle=0$, and the Cauchy--Schwarz inequality for the
positive semidefinite real form $(\eta,\zeta)\mapsto\operatorname{Re}\langle\eta,Y\zeta\rangle$
gives $\operatorname{Re}\langle\eta,Y\xi\rangle=0$ for every $\eta$.
Taking $\eta=Y\xi$ gives $Y\xi=0$. Hence
$YP^\perp=0=P^\perp Y$ and $Y=PYP$. Every bounded self-adjoint $G$ is $(G+\|G\|1)-\|G\|1$, so
$T_1^*(G)=PT_1^*(G)P$ for all $G$, and for $X\in\mathcal S_1$
\[
\Tr(G\,T_1X)=\Tr\bigl(PT_1^*(G)P\,X\bigr)=\Tr\bigl(T_1^*(G)\,PXP\bigr)=\Tr\bigl(G\,T_1(PXP)\bigr).
\]
Taking $G=T_1X-T_1(PXP)$ gives $\Tr(G^2)=0$, so $T_1X=T_1(PXP)$.

\emph{Step 3: $T_1$ on the range of the compression.} If $X\ge0$, then $PXP\ge0$ is supported
in $P$, so it is $0$ or $\Tr(PXP)$ times a density operator in $F_1$, which $T_1$ fixes by
(Id). Writing $X=X_+-X_-$ gives $T_1X=T_1(PXP)=PXP$.

The instrument $(T_0,T_1)$ has measured effect $1-P$, so $T_0X=(1-P)X(1-P)$.
Conversely, these maps are positive, sum to a trace-preserving map, and fix $F_1$ and
$F_0$; an effect $f$ vanishing on all states supported in $P$ and in $P^\perp$ has
$PfP=P^\perp fP^\perp=0$, and then $f\ge0$ forces $f=0$ (a positive operator with zero
diagonal blocks is zero). So (Id) and (Sh) hold. \qed

\leannote{formal}{\leandecl{UnsharpQutrit.not_projective_luders}, \leandecl{UnsharpQutrit.certainty_face}, \leandecl{UnsharpQutrit.repeatable}, \leandecl{UnsharpQutrit.middle_distinguishes}, for diagonal $P,R,Q$; any other choice is a unitary conjugate.}
\begin{example}[Repeatable and satisfying (Id), but not sharp]\label{ex:set:c3}
Let $P,R,Q$ be rank-one projections on $\C^3$ with sum $1$, and
$T_1\rho=P\rho P+\tfrac12\Tr(R\rho)P$, $T_0\rho=Q\rho Q+\tfrac12\Tr(R\rho)Q$. These are
completely positive with $\Tr(T_1\rho+T_0\rho)=\Tr\rho$, and the measured effect is
$P+\tfrac12R$. The faces are the single states $P$ and $Q$, which are fixed, so (Id)
holds, and the instrument is repeatable. Sharpness fails: the state $R$ is perfectly
distinguished from both faces by the effect $R$. And $T_1$ is not a L\"uders map.
\end{example}

\subsection{Lemma~\ref{lem:bri:gns}: the real cyclic representation}\label{app:bri:gns}

Since $\varphi$ is real-linear on self-adjoint
operators, $\varphi_s$ is real-linear on $A_0$ with $\varphi_s(X^*)=\varphi_s(X)$ and
$\varphi_s(X^*X)=\varphi(X^*X)\ge0$; so $\ip XY_\varphi=\varphi_s(X^*Y)$ is symmetric and
positive semidefinite. For $X,Y\in A_0$, $Y^*(\|X\|^2-X^*X)Y\ge0$, so
$\ip{XY}{XY}_\varphi\le\|X\|^2\ip YY_\varphi$ (operator norm on $\Hil$). By
Cauchy--Schwarz, left multiplication by $X$ preserves the null space and descends to a
bounded operator $\pi(X)$ on the completion, with $\|\pi(X)\|\le\|X\|$ and
$\pi(X^*)=\pi(X)^*$, since $\ip{X^*Y}{Y'}_\varphi=\varphi_s(Y^*XY')=\ip Y{XY'}_\varphi$.
Each $\pi(P_i)$ is a symmetric idempotent. If $\dim_{\mathbb K}\Hil<\infty$, then $A_0$
and hence $\Hil_\varphi$ are finite-dimensional. \qed

\subsection{Lemma~\ref{lem:bri:lift}: the formal word calculus}\label{app:bri:lifts}

Write $C_qX=q\cdot X$ for prefixing one letter to a formal combination
and $F_i=2(C_{p_i}+C_{e-p_i})-I$. By \eqref{eq:bri:prefix} and
\eqref{eq:bri:refl}, $C_q$ acts under the two evaluations by compression
and $U_q$, and $F_i$ by conjugation with $\Sigma_i$ and $U_{r_i}$.

For the orbit label $\alpha=(g,i)$ the point $q_\alpha$ is the image of $p_i$
under the reflections indexed by $g$ (Section~\ref{sec:bri:recon}).
Let $F_g=F_{g_1}\cdots F_{g_k}$ and let $\bar g$ be the reversed index sequence. The combinations
\[
 C_\alpha=F_g C_{p_i}F_{\bar g},\qquad F_\alpha=F_g F_iF_{\bar g}
\]
give the compression to the corner at the orbit point and the reflection there. The evaluated
reflections are involutions, so $F_{\bar g}$ acts there by the inverse of
$F_g$. So $C_\alpha$ acts by compression with $P_\alpha$
and by $U_{q_\alpha}$, respectively, and $F_\alpha$ by
conjugation with $\Sigma_\alpha$ and by $U_{r_\alpha}$.
Applying $C_{\alpha_1}\cdots C_{\alpha_s}$ to the empty word now gives the first
pair of evaluations in Lemma~\ref{lem:bri:lift}. Applying $F_\alpha$ to any
formal combination gives the second. \qed

\subsection{Lemma~\ref{lem:bri:orbit}: the orbit spans \texorpdfstring{$B$}{B}}\label{app:bri:orbit}

For $\alpha=(g,i)$ and $\beta=(h,k)$ the reflection $U_{r_\alpha}$ fixes $e$
and sends $q_\beta$ to the point labelled $((g,i,\bar g,h),k)$.
The orbit span is thus closed under these reflections. Primitivity makes
$U_{q_\alpha}x$ a multiple of $q_\alpha$, so \eqref{eq:bri:peirceid}
closes the span under multiplication by every orbit point. By bilinearity
it is a unital subalgebra containing the tests. \qed

\subsection{Proposition~\ref{prop:bri:eta}: details}\label{app:bri:eta}

The label $((g,i,\bar g,h),k)$ of Appendix~\ref{app:bri:orbit} has operator
$\Sigma_\alpha P_\beta\Sigma_\alpha$. Hence the map on the orbit span
intertwines $U_{r_\alpha}$ with conjugation by $\pi(\Sigma_\alpha)$.
For its expectation, $X=C_\alpha[\varnothing]$ has evaluations
$P_\alpha,q_\alpha$, so matching gives
$\ip\Omega{\pi(P_\alpha)\Omega}=\varphi(E(X))=\ip\rho{q_\alpha}$.
Both sides have value one on the unit. \qed

\subsection{Faithful representations for Section~\ref{sec:bri:converse}}\label{app:bri:extend}

The special simple Euclidean Jordan algebras have faithful unital representations: $H_n(\R)\subset
H_n(\C)$; the symplectic $*$-embedding $M_n(\Ha)\to M_{2n}(\C)$ restricted to $H_n(\Ha)$; for a
spin factor $\R\oplus\R^m$, $(t,v)\mapsto t\,1+\sum_kv_k\Psi_k$ with Hermitian matrices
$\Psi_1,\dots,\Psi_m$ satisfying $\Psi_k\Psi_l+\Psi_l\Psi_k=2\delta_{kl}$ (tensor products of
Pauli matrices); and $\R\subset\C$. If $W=\bigoplus_kA_k$ is a direct sum of such ideals, with
representations $\iota_k:A_k\to H_{d_k}(\C)$, then $\sum_kx_k\mapsto\bigoplus_k\iota_k(x_k)$
is an injective unital Jordan homomorphism $W\to H_d(\C)$, $d=\sum_kd_k$, since products in
$W$ are taken componentwise and each $\iota_k$ is injective: its kernel is an ideal of the simple
algebra $A_k$ and does not contain the unit.

\subsection{Simple ideals}\label{app:bri:ideals}

Let $I$ be an ideal of a Euclidean Jordan algebra $V$. Its orthogonal complement $I^\perp$ for
$\ip\cdot\cdot$ is an ideal, since $\ip{x\jp y}z=\ip y{x\jp z}=0$ for $y\in I^\perp$, $z\in I$ and any
$x$. Then $I\jp I^\perp\subseteq I\cap I^\perp=0$, so $V=I\oplus I^\perp$ as algebras, and each
summand is a Euclidean Jordan algebra whose unit is the corresponding component of $e$; an ideal of
$I$ is an ideal of $V$, since $I^\perp\jp I=0$. By induction on the dimension, every Euclidean
Jordan algebra is a direct sum of simple ideals.

 \section{Models for words of length six, for all generating quadruples}\label{app:cert}\label{app:cert:universalsix}

Fix a generating quadruple and the initial state $e/3$. The two quaternionic blocks come from
the ends of a chord, a maximal segment of states of the other three atoms' complex subalgebra, through the shadow of $p_D$. One
mixing weight matches every word of length at most six, because those probabilities are affine
in the three double-pair traces.

\leannote{formal}{\leandecl{MatchingModels.prop_cer_quatpair_c}. The mixture on $\C^{12}$ is \leandecl{MatchingModels.prop_cer_universalsix_witness}.}
\begin{proposition}[Two quaternionic quadruples through the shadow of the fourth atom]\label{prop:cer:quatpair}
Let $p_A,p_B,p_C,p_D$ be atoms of $\J$ with $\Acal>0$ and double-pair traces $t=(t_1,t_2,t_3)$. There
are two quadruples $p^+=(p_A^+,\dots,p_D^+)$ and $p^-$ of atoms of the standard quaternionic
subalgebra $\HH\subset\J$, and $\lambda\in(0,1)$, such that $p^+$ and $p^-$ have the transition
probabilities and shape invariants of $p_A,\dots,p_D$ and $t=\lambda t(p^+)+(1-\lambda)t(p^-)$.
\end{proposition}

\begin{proof}
Since $\Acal>0$, Proposition~\ref{prop:windowdet} and Corollary~\ref{cor:fp:rank}
give a complex subalgebra $W=\Jord\langle e,p_A,p_B,p_C\rangle$ in which
$P_Wp_D$ has rank three. Identify $W$ with the standard $H_3(\C_i)\subset\HH$
by a unital Jordan isomorphism $\psi$. By Lemma~\ref{lem:A:restrict} it preserves
the trace form. The shadow $\sigma=\psi(P_Wp_D)$ is therefore a positive definite
density matrix, and $\ip{p_D}m=\Tr(\sigma\psi(m))$ for $m\in W$.
The choices $m=p_x,\ p_x\jp p_y$ and $(p_x\jp p_y)\jp p_z$ give the three
overlaps with $D$, the three shape invariants with $D$ and the three double-pair traces.

\emph{The chord.} Choose a nonzero complex Hermitian $3\times3$ matrix $H$ with
$\Tr H=0$ and $\Tr(H\psi(m))=0$ for
$m=p_A,p_B,p_C,p_A\jp p_B,p_A\jp p_C,p_B\jp p_C$. These are seven
linear conditions on a real space of dimension nine. Since $\Tr H=0$, $H$ has eigenvalues of both signs, and since $\sigma\succ0$ the
$s$ with $\sigma+sH\succeq0$ form an interval $[s_-,s_+]$ with $s_-<0<s_+$. The endpoints
$\sigma_\pm=\sigma+s_\pm H$ have trace one and rank at most two, and
$\sigma=\lambda\sigma_++(1-\lambda)\sigma_-$ with $\lambda=-s_-/(s_+-s_-)\in(0,1)$.

By the construction of a quaternionic atom with given shadow after Corollary~\ref{cor:fp:rank}, a decomposition
$\sigma_\pm=\xi_\pm\xi_\pm^*+\eta_\pm\eta_\pm^*$, with $\eta_\pm=0$ allowed, gives a unit column
$v_\pm=\xi_\pm+\eta_\pm j$ and the atom $v_\pm v_\pm^\dagger$ with complex
part $\sigma_\pm$, its shadow in $H_3(\C_i)$. Take these as the fourth atoms and
$\psi(p_A),\psi(p_B),\psi(p_C)$ as the first three in both blocks. For every $m\in W$,
\[
 \ip{v_\pm v_\pm^\dagger}{\psi(m)}
 =\Tr(\sigma_\pm\psi(m))=\ip{p_D}m+s_\pm\Tr(H\psi(m)).
\]
The six chord constraints preserve the overlaps and shape invariants. For the three
elements $(p_x\jp p_y)\jp p_z$, mixing with weights $\lambda,1-\lambda$ gives the required
double-pair traces because $\lambda s_++(1-\lambda)s_-=0$.
\end{proof}

\paragraph{Traces of Jordan monomials.}
If an atom $x$ occurs exactly once in a Jordan monomial, associativity of the trace form,
$\tr(u\jp v)=\ip uv$ and $\ip{u_1\jp u_2}v=\ip{u_1}{u_2\jp v}$, moves that occurrence to the
outside, so the trace of the monomial is $\ip x\Phi$ for a Jordan monomial $\Phi$ in $e$ and the
other atoms ($\Phi=e$ if the monomial is $x$).

Let $y,z,u$ be atoms of $\J$ and $A'$ the subalgebra they generate without the unit. The Peirce
projections of $y$ are polynomials in $L_y$, so $A'$ is the direct sum of its intersections with the
Peirce spaces of $y$, and the Peirce rules of Section~\ref{sec:set:eja} hold in $A'$. Since
$V_1(y)=\R y$, the component of $v\in A'$ in $\R y$ is $\ip yv\,y$ by \eqref{eq:set:pure}. So $y,z,u$ are
primitive axes of Jordan type $\frac12$ generating $A'$ in the sense of Gorshkov and
Staroletov~\cite[Defs.~5, 6, 8, pp.~4--5]{GorshkovStaroletov2020}, the trace form restricted to $A'$ is a
Frobenius form with $\ip yv=\varphi_y(v)$ as in their Lemma~2, and their parameters are
$\alpha=o_{yz}$, $\beta=o_{zu}$, $\gamma=o_{uy}$ and $\psi=R_{yzu}$. By their Proposition~2 and
Table~1, proved in their \S3 (Lemmas~6, 8 and~9), $A'$ is spanned by the nine monomials
\[
 y,z,u,\quad y\jp z,z\jp u,y\jp u,\quad y\jp(z\jp u),z\jp(y\jp u),u\jp(y\jp z),
\]
and the product of any two of them is a linear combination of the nine whose coefficients are
polynomials in $o_{yz},o_{zu},o_{uy},R_{yzu}$, the same for all such triples. By induction on the degree,
every Jordan monomial in $y,z,u$ is such a combination, with coefficients depending only on the
monomial and the four parameters, and so is every Jordan monomial in $e,y,z,u$ other than $e$, since
$e$ is the unit. Only this forward use of the table is needed, not the linear independence of the
nine monomials.

The nine monomials have traces $1$, $o_{yz}$ and $R_{yzu}$ (and their relabellings). Hence the trace
of a Jordan monomial in at most three atoms is a fixed polynomial in their transition probabilities
and shape invariant. For a fourth atom $x$, the pairings of $x$ with the nine are three transition
probabilities, three shape invariants and, since $\ip x{y\jp(z\jp u)}=\ip{x\jp y}{z\jp u}$, the three
double-pair traces of $x,y,z,u$. Consequently, for quadruples of atoms with given transition
probabilities and shape invariants, the trace of a Jordan monomial that contains all four atoms and
one of them exactly once is a fixed affine function of $t$, and the trace of a Jordan monomial in at
most three of the atoms is a fixed function of the transition probabilities and shape invariants.

\paragraph{The two blocks differ.} In Proposition~\ref{prop:cer:quatpair}, $t(p^+)\ne t(p^-)$. Indeed
$W$ is spanned by Jordan monomials in $e,p_A,p_B,p_C$, hence by $e$ and the nine monomials of the
preceding paragraph for $(y,z,u)=(p_A,p_B,p_C)$. The proof uses an isomorphism
$\psi:W\to H_3(\C_i)$ and a nonzero matrix $H$ trace-orthogonal to $\psi(e)=I$ and
the images of the first six monomials. Orthogonality to all nine images would
force $H=0$ since $\psi(W)=H_3(\C_i)$. Thus for some $m$ among the last three
monomials the corresponding double-pair traces differ by $(s_+-s_-)\Tr(H\psi(m))\ne0$.

\paragraph{Expansion and counting.}
For a word $w=(q_1,\ldots,q_m)$, expand $\Pr_{e/3}(w)=\frac13\tr(U_{q_m}\cdots U_{q_1}e)$ using
\[
 U_p x=\ip px\,p,\qquad U_{e-p}=\id-2L_p+U_p.
\]
For a ``no'', the identity omits the press, $-2L_p$ inserts the atom in the current
factor with coefficient $-2$, and $U_p$ splits the term as for a ``yes''.
Each chosen $U_p$ ends one factor with the pairing $\ip px$ and starts the next
with the same atom $p$. Thus splits at $s_1<\cdots<s_r$ give factors on the intervals
$[1,s_1],[s_1,s_2],\ldots,[s_r,m]$, with just the split press shared by neighbours.
Let $a,b$ be the atoms tested at two consecutive splits and $c_1,\ldots,c_k$
the intervening atoms that supply $-2L_p$, in chronological order. The corresponding
factor, with its coefficient, is
\[
 (-2)^k\ip b{L_{c_k}\cdots L_{c_1}a}.
\]
The end factors use $e$ and the trace, and without a
split there is just one trace factor.
Thus each factor is the trace of a Jordan monomial using each position of its interval at most once,
and the formal expansion and its rational coefficients are the same for every quadruple of atoms
of $\J$.

Let $m\le6$. A factor that contains all four atoms has at most six positions, so some atom occurs
in it only once (two occurrences of each would need eight positions), and by the paragraph on traces
of Jordan monomials it is affine in $t$. Two such factors need four positions each and share at
most one, so they need at least $4+4-1=7$ presses, as on $[1,4]$ and $[4,7]$. Hence every term has at
most one factor depending on $t$, and that dependence is affine, while all other factors depend
only on the transition probabilities and shape invariants. So for quadruples with the transition
probabilities and shape invariants of $p_A,\dots,p_D$, every word probability of length at most
six from $e/3$ is one affine function of $t$. In particular, for the quadruples of
Proposition~\ref{prop:cer:quatpair},
\[
 \Pr\nolimits_{e/3}(w)=\lambda\Pr\nolimits^+_{e/3}(w)+(1-\lambda)\Pr\nolimits^-_{e/3}(w)
 \qquad(|w|\le6).
\]

\paragraph{The representation.}
The standard embedding $\iota_{\Ha}:\HH\to H_6(\C)$ replaces each quaternion by its $2\times2$
complex matrix. It is the restriction of a $*$-homomorphism, so $\iota_{\Ha}(U_ab)=\iota_{\Ha}(a)
\iota_{\Ha}(b)\iota_{\Ha}(a)$, and $\Tr\circ\iota_{\Ha}=2\tr$; atoms go to projections of rank two.
For a word $w$ in tests of atoms of $\HH$, the effect $\theta(w)$ of \eqref{eq:set:prob} lies in
$\HH$, and $\Pr_{e/3}(w)=\frac13\tr\theta(w)=\Tr\bigl(\tfrac16I_6\,E_w\bigr)$, where $E_w$ is formed
from the projections $\iota_{\Ha}(q_t)$. So the projections $P_i=\iota_{\Ha}(p_i^+)\oplus
\iota_{\Ha}(p_i^-)$ and the density matrix $\lambda I_6/6\oplus(1-\lambda)I_6/6$ on $\C^{12}$ have
table $\lambda\Pr^+_{e/3}+(1-\lambda)\Pr^-_{e/3}$ on every word, and by the counting this equals
the octonionic table on words of length at most six. This proves
Proposition~\ref{prop:cer:universalsix}.

Fix also a sequence of seven tests, as in version~2~\cite[Prop.~6.13(a)]{MacGregorSeq2026v2}.
A factor containing all four atoms in at most seven positions still has some
atom occurring just once. Thus each term is affine in $t$ unless two factors
each contain all four atoms.
Two such factors must occupy $[1,4]$ and $[4,7]$, with the only interior split
at $4$ and $-2L_p$ at $2,3,5,6$. At either endpoint $U_p$ and $-2L_p$ both
supply the endpoint atom up to a scalar. By associativity of the trace form,
the two factors are therefore multiples of $t_a$ and $t_b$, the pairings of
the first two atoms with the last two in each interval. The sequence fixes
$a,b$ independently of the answers.

If such a term occurs, write $t_a=\ip{p_D}{m_a}$ with $m_a=(p_x\jp p_y)\jp p_z$
for some ordering $(x,y,z)$ of $A,B,C$. Impose $\Tr(H\psi(m_a))=0$ on the chord above.
Eight real linear conditions in dimension nine still leave a nonzero $H$.
Now $t_a(p^+)=t_a(p^-)=t_a$, so the mixture matches $t_a t_b$ as well as
every affine term. Thus one choice of blocks matches all $2^7$ patterns of
answers on the chosen sequence and all words through length six.
\Needspace{6\baselineskip}
\section{Formalization}\label{app:lean-plan}

The \href{https://github.com/macgregor-sudo/albert-sequential-measurements}{Lean development} for this version uses Lean~\cite{Lean4} 4.36.0 and
Mathlib~\cite{Mathlib2020} at commit \texttt{fc4f59e}, unmodified. The coverage table in
\texttt{docs/CORE-V3-COVERAGE.md} lists the full Lean declaration names for all 45
numbered statements, comprising 40 theorems, propositions, lemmas and corollaries,
four definitions and one example. Each formalization note names the declarations for the
adjacent statement by as many final components as identify them. It records when the
formal proof uses a different route, when the conclusion is stronger, and any restriction of scope,
such as a bound on the universe of the Hilbert space (Lean sorts types into levels, called universes). The proofs widen the comparison class to
algebraic models: a unital associative real $*$-algebra, self-adjoint idempotents and a real-linear
functional $\varphi$ with $\varphi(1)=1$, $\varphi(X^*)=\varphi(X)$ and $\varphi(X^*X)\ge0$.
Every sequential projective representation over $\R$, $\C$ or $\Ha$ induces such a model.
Declarations named \texttt{\dots Contract} specify interfaces whose instances are proved in the
development. For a complex or quaternionic subalgebra, Lean assumes that the identification $\psi$ with $\HC$ or $\HH$ preserves trace, $\tr x=\Tr\psi(x)$. Lemma~\ref{lem:A:restrict} proves this for every unital complex identification, and the proof of Theorem~\ref{thm:fourpoint} gives the quaternionic argument. This assumption applies to the converses in Theorem~\ref{thm:fourpoint}(ii) and Corollary~\ref{cor:fp:rank}(ii) and to the implication from quaternionic containment to $\Acal=0$ noted beside Lemma~\ref{lem:A:zero}.

The fifteen compared statements are stated in \texttt{Challenge.lean}, using definitions that
depend only on Mathlib, and proved with exactly those statements in \texttt{Solution.lean}. The
proofs use only Lean's standard axioms \texttt{propext}, \texttt{Classical.choice} and
\texttt{Quot.sound}. Ten compared statements carry over from version~2. The finite separating
inequality and the sharp maximum of $\Acal$ remain in version~2~\cite{MacGregorSeq2026v2}. The compared criterion
\texttt{albert\_criterion} and the minimum \texttt{least\_separating\_length} use the
lowest universe. This restricts the type level of the Hilbert space and places
no finite bound on its dimension. The exclusion theorems \texttt{no\_representation\_of\_generates} and
\texttt{seven\_steps\_exclude} hold in every universe. The names \texttt{three\_atoms},
\texttt{fourPoint\_criterion} and \texttt{zero\_invariant\_model} give the results of
Section~\ref{sec:four} on three atoms, on generation and on a vanishing four-point invariant, and
\texttt{six\_step\_model} gives the six-press model in dimension twelve. The two remaining version~2
statements identify atoms with primitive idempotents and verify that the rational quadruple in
the proof of Corollary~\ref{thm:tet:albert} consists of atoms and has $\Acal=1/5832$.
Declarations listed with the main statements in the coverage table give the full printed scope,
including the statements for all universes.

The five additions give the vanishing of the tetrahedron statistic under the operator corner
relations with positive numbers $o_{ab}$ and a nonzero base
(\texttt{tetrahedron\_identity}, Theorem~\ref{thm:tetra}), its identity with the four-point
invariant after multiplication by $\prod_{i<j}o_{ij}$
(\texttt{tetrahedron\_trace\_identity}, Proposition~\ref{prop:Dacal}), the nonunital form of
Albert's theorem (\texttt{albert\_jordan\_hom\_eq\_zero}, Corollary~\ref{thm:tet:albert}), a
positive seven-press margin uniform over class~(I) (Theorem~\ref{thm:cer:uniform}(b),
\texttt{positive\_seven\_step\_margin}), and exclusion from every state using the words through seven
presses that start with yes (\texttt{seven\_steps\_every\_state},
Corollary~\ref{cor:cer:everystate}). The first test may vary across those words.

Several printed proofs take routes different from the formal proofs of the same statements. For the four-point invariant, the printed and formal proofs both apply the
Harvey--Lawson identity to the three imaginary edge amplitudes in Lemma~\ref{lem:A:Aform}. For
the second identity of Lemma~\ref{lem:A:Aform}(c), $\delta=\tfrac14|[i,X,Y]|^2$, Lean computes in
coordinates. For Proposition~\ref{prop:Dacal} the formal proof expands the cleared polynomial,
where Appendix~\ref{app:A:Acal} groups its monomials by the faces and opposite edges of a tetrahedron. For Theorem~\ref{thm:cer:uniform}(b) the formal proof uses compactness of the set of values of states on products of projections, the printed proof compactness in one fixed dimension.

For Lemma~\ref{lem:cer:reduce} the Lean proof derives the two scalar evaluations it
uses, $L(x)=o_{Ax}$ and the value of $L(xyAzyx)$, from the three short-history
relations on a symmetric bilinear form, without positivity. The development constructs
the comparison form on $\Oct^4$ for every generating quadruple and proves the
short-history and Gram identities of Lemmas~\ref{lem:cer:tablemodel} and~\ref{lem:cer:gram28}.
For the triangle on $BCD$ it checks the allowed components individually, where the
printed proof transports the triangle around its three vertices. For Lemma~\ref{lem:cer:negative}
the formal proof transports coefficients from a Clifford-algebra construction to the
same octonionic history span. The printed proof constructs the three vectors there using
the characteristic identity of Dray, Manogue and Okubo. Both give the stated Gram
entries and negative determinant.

Unnumbered passages use the smooth structure of the set of generating quadruples modulo
$\Ffour$ (Section~\ref{sec:fp:traces}) and Lie-group facts about $\Ffour$
(Appendix~\ref{app:A:F4}). The formal proofs construct explicit normalizing automorphisms
and check dimension $12$ for the linearized quotient. The smooth orbit-quotient claim and the
Lie-group facts use the cited literature.

The development draws on earlier Lean code under the Apache License~2.0. Fifteen modules on
the octonions and the Albert algebra descend from one entry in the Lean registry Palomar,
PALOMAR-2026-10-16-000013~\cite{MacGregorPhi2026}: fourteen have counterparts in that entry, and
the fifteenth, \texttt{Glennie/Native/LinearMaps.lean}, has none there. The fundamental
formula, power associativity and the Jordan operators draw on Physlib~\cite{Physlib}. Ten
files on composition algebras, including Hurwitz's classification, draw on Palomar entry
PALOMAR-2026-08-29-000018~\cite{Ehrlich2026ca}. The repository's \texttt{docs/ATTRIBUTION.md}
and \texttt{THIRD\_PARTY\_NOTICES} give the file-level credits and source revisions.\par

\Needspace{9\baselineskip}

\Needspace{10\baselineskip}
\section*{Changelog}
\addcontentsline{toc}{section}{Changelog}
\begingroup
\small
\setlength{\parindent}{0pt}
\setlength{\parskip}{3pt plus 1pt minus .5pt}
\clubpenalty=10000\widowpenalty=10000
\newcommand{\PFcurrent}{\noindent\textbf{This revision.}\enspace\ignorespaces}
\newcommand{\PFversion}[2]{\par\Needspace{3\baselineskip}\addvspace{2pt}\noindent\textbf{Version~#1 (#2).}\enspace\ignorespaces}
\PFversion{4}{24 December 2026} Section~\ref{sec:fp:tetra} credits Et-Taoui and Fruchard for the seven holonomies in the common-angle case.
The caveat before Corollary~\ref{cor:cer:everystate} concerns only a first yes at $A$, since $p_A$ can have weight zero.
The application of (H) in Lemma~\ref{lem:cer:gram28} takes $\mathcal S$ to be all words of length at most six.
Lemma~\ref{lem:cer:negative} now isolates products by their missing edges.
The proof of Lemma~\ref{lem:A:slots}(c) supplies the missing transfer to $F_3(\bar a)$.
Appendix~\ref{app:cert:universalsix} proves the match for any one sequence of seven tests.
Appendix~\ref{app:lean-plan} had referred both trace identities to Lemma~\ref{lem:A:restrict}, which proves the complex case. The proof of Theorem~\ref{thm:fourpoint} gives the quaternionic argument. Lean assumes trace preservation in both cases.

\PFversion{3}{6 December 2026} Retained the all-length criterion for the Albert algebra,
the four-point invariant, the tetrahedron statistic and the six- and seven-press results.
The general criterion, finite separating inequality, maximum of $\Acal$ and other omitted
results remain in version~2~\cite{MacGregorSeq2026v2}. No proof here depends on them.
Page~64 of version~3 lists them by number.
\par
Corrected four passages in version~2. After Lemma~6.6, the value of $L(xyAzyx)$
is half the stated polarization $2\ip{P_AY}{P_AP_zY}$, as in part~(a).
Lemma~\ref{lem:cer:reduce} derives both values in that part from the vector relations
instead of assuming them. In Lemma~A.8(a) the three atoms generate the standard copy
$H_3(\C_i)$ after applying the normalizing automorphism
(Lemma~\ref{lem:A:generate}(a) here). Removed the unproved square-root estimate
for the margin after Theorem~6.1. The missing step in Proposition~8.6(d) is that
for $A_i\ne0,1$ each branch has nonzero output on some positive input. The support
condition therefore makes both the eigenvalue-one space and the kernel of $A_i$ nonzero.
\par
The margin notes to Theorem~5.5, Corollary~5.7 and Lemmas~A.2 and~A.7 of version~2
omitted a hypothesis. Lean assumes $\tr x=\Tr\psi(x)$ for identifications of complex
and quaternionic subalgebras. The notes and Appendix~\ref{app:lean-plan} record this
restriction on the converses in Theorem~\ref{thm:fourpoint}(ii) and
Corollary~\ref{cor:fp:rank}(ii) and on the converse noted beside Lemma~\ref{lem:A:zero}.
\par
Section~\ref{sec:set:seq} includes the empty word, with operator~$1$.
Theorem~\ref{thm:bridgeJ}(3) specifies class~(I). The theorem omits the last clause
of Theorem~4.1 of version~2, a finite linear inequality violated from every state.
Lemma~\ref{lem:bri:orbit} states the primitivity assumption.
Lemma~\ref{lem:A:clifford} extends Lemma~A.10 of version~2 to real unital alternative
algebras and adds parts~(b) and~(d). Theorem~\ref{thm:tetra} states the trace symmetries
and yields Theorem~F.5 of version~2 as Corollary~\ref{thm:tet:albert}.
Proposition~\ref{prop:Dacal} now uses the Fricke polynomial.
\par
Theorem~\ref{thm:cer:uniform}(a) uses Proposition~\ref{prop:cer:universalsix}
for $L_{\min}=7$. The proof of part~(b) replaces Lemma~6.4 of version~2 with
compactness in bounded dimension. The Gram equalities in
Lemmas~\ref{lem:cer:reduce}--\ref{lem:cer:gram28} concern yes histories.
Lemma~\ref{lem:cer:tablemodel} replaces the Clifford algebra by four copies of
the octonions and, like Theorem~\ref{thm:tetra}, uses transport of the far face.
Lemma~\ref{lem:cer:negative} gives the Gram entries of normalized vectors and
uses the characteristic identity of Dray, Manogue and Okubo.
\par
Added Lemma~\ref{lem:A:pairing} and a proof of decomposition into simple ideals
(Appendix~\ref{app:bri:ideals}). Lemma~\ref{lem:A:Aform} gives Lemma~A.5 of
version~2 with $\delta=|[i,X,Y]|^2/4$ and adds the projection of $p_D$ onto $H_3(\C_i)$.
Lemma~\ref{lem:A:zero}(a) allows arbitrary $X,Y\in\Ha$.
Proposition~\ref{prop:cer:quatpair} retains the two quaternionic quadruples of
Proposition~C.2 of version~2, omitting parts~(a)--(b) and the choice of line.
Revised other proofs in Sections~\ref{sec:bri}--\ref{sec:cer} and the appendices,
updated references and credits and renumbered statements.

\PFversion{2}{20 November 2026} In the numbering of version~2, Section~5.4
(``Holonomies at a vertex'') corrects the description of double-pair traces.
For a qutrit each is the mean of the real parts of two Bargmann invariants of four pure states.
The $\omega_r$ of Definition~5.2 are single real parts, as version~1 had said
of the traces. No statement or proof used that sentence. In Section~2
(``The tetrahedron''), version~1 asserted $\Dtet=0$ in every representation.
Theorem~5.9 requires the relations and $P_j\ne0$. Without them Proposition~6.16
gives $\Dtet>0$. In Appendix~B.11, for $m\ge2$ the states with largest exceptional
weight at least $\varepsilon$ can form a convex set for some $\varepsilon$,
contrary to version~1, though they need not. The proof uses total exceptional
weight and is unchanged.
\par
Version~2 reported Lean proofs for every numbered statement. Version~1 had marked
Theorem~4.11, Propositions~6.13 and~6.21, Lemmas~6.6 and~B.2 and Corollary~4.13
as unformalized. The new notes marked Theorem~5.9, Proposition~6.21 and
Remark~6.18 as stronger in Lean and Theorem~6.1 as proved by a different route.
Page~66 of version~3 lists the earlier statements marked narrower or different
in Lean and those without notes. Appendix~G added the naming rule for declarations,
ten further adapted files on composition algebras and the cited background outside
the formalization. Revised the front matter, AI statement, prose and references.

\PFversion{1}{18 November 2026} First public version.
\par\endgroup
\end{document}